\documentclass[12pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,booktabs,array,microtype,url,needspace}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}

\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Pois}{Pois}
\title{Transport recovery and hidden dissipation\\in confined Markov processes}
\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu, China\\\small ORCID: 0009-0005-7165-0080\\\small \texttt{dairongzhen3@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a complete displacement record distinguish equilibrium from hidden dissipation? In a periodic Markov network with 25 states per cell and reflecting confinement, one complete position-path law admits every finite nonnegative entropy production rate within the family, for center starts or stationary preparation. Given the connections between cells and their jump rate, the exact probability curves from one extreme position to either extreme position determine the unconfined diffusion coefficient and fourth cumulant rate. A separate charge-chain example shows that reversible wall kinetics can reverse the inferred fourth-rate sign, while an interior-start theorem controls population bias from boundaries and preparation. An additional calibrated binary readout identifies the hidden parameters in the 25-state family. For finite detailed-balanced Markov models, a test uses a center readout that identifies one complete microstate and nonperturbing observations unchanged by time reversal. In the 25-state example, exact center position alone identifies the unique center microstate, and the test compares the order of two position-and-bit readings on paths that start there and return after a fixed interval. The probability of ever raising a false alarm is at most 5\%. For a specified driven model with 10\% independent bit errors, its certified detection probability exceeds 95.8\% within 70 million model-time units, with center checks every 0.2 model-time units between rounds. In separate simulations of the driven model, the median number of center checks was 37.5 million. These results distinguish recoverable transport from hidden dissipation and quantify the measurement information and recording cost needed to distinguish equilibrium from driving.
\end{abstract}
\noindent\textbf{Keywords:} confined transport; hidden entropy production; path identifiability; fourth cumulant; measurement design

\section{Introduction}\label{sec:intro}
A confined displacement record contains information about motion in the interior as well as interactions with the boundary. Its variance eventually saturates, and a relaxation rate measured in a finite box need not give the corresponding unbounded transport coefficient. Even exact knowledge of unbounded transport coefficients does not in general establish whether hidden degrees of freedom dissipate energy. We ask three successive questions: which transport properties can be recovered, which dissipation remains invisible to the complete observed record, and what additional measurement resolves the ambiguity at a specified recording cost.

Here $w$ is a signed flux coordinate: its increments count transfer across a link in the charge-chain example or displacement on a periodic network in the main construction. It is not the instantaneous jump current. For an unbounded displacement $X_t$, write $K_j=\lim_{t\to\infty}\kappa_j(X_t)/t$ for its cumulant rates and $\D=K_2/2$ for diffusion. The fourth cumulant measures the fourth centered moment after subtracting three times the squared variance. We use zero mean velocity throughout the transport comparisons. Thermodynamic time reversal below acts on time-even state readouts, not on an odd instantaneous current. By a degree-$j$ observation we mean an expectation of a polynomial of total degree $j$ in signed coordinates at finitely many times; the full distribution of a squared displacement retains more information than its mean.

The physical starting point is a boundary-sensitive Gauss constraint. In a two-reservoir chain the charge differences fix the relative link fluxes, but do not fix their common integer offset. Local charge motion can traverse this divergence-free coordinate. In the translation-covariant irreducible unbounded case a normalizable stationary probability on that coordinate cannot exist: translation would force equal mass in every translated cell. A finite flux box therefore changes the statistical problem rather than merely limiting the number of states used in a calculation. The earlier spectral analysis of this charge process is documented at \url{https://doi.org/10.5281/zenodo.24630459}. Here we consider the stochastic transport and observation question that arises from that construction; no Hamiltonian completion or electromagnetic field equation is inferred from the following Markov examples.

The two settings have complementary purposes. Section~\ref{sec:boundarymotivation} illustrates the first question in a charge chain with uncertain boundary kinetics: reversible walls alone can generate a misleading negative fourth-rate estimate. An interior-start theorem provides a recovery criterion, while a simpler second moment distinguishes the particular charge-chain candidates. That example motivates asking whether even perfect transport recovery can identify a hidden mechanism. To isolate the latter issue, Sections~\ref{sec:periodic}--\ref{sec:scopeR17} fix the reflecting restriction and its periodic continuation and analyze a single 25-state family. This removes unknown wall parameters as an explanation for the remaining ambiguity. The charge chain establishes the need for a recovery step when walls are uncertain; the fixed-network construction then asks what remains unidentifiable even after that step succeeds.

In the first comparison within the 25-state family, we match free diffusivity and vary the hidden rates enough to change the free fourth cumulant rate. The pair agrees in center timing under a common initial layer law and in signed moments through degree three after the first observed center. A fourth-degree moment distinguishes the two models. Ehrich~\cite{ehrich} fitted finite jump networks to all visible jump statistics and found examples with apparently unbounded hidden entropy production. The second comparison varies the circulation and compensating internal rates on the same 25-state graph while keeping one complete position law fixed. With the continuation fixed, that law determines both free transport coefficients. Hidden rates on the same graph realize every finite nonnegative entropy production rate. An internal binary flag restores population identification; candidate likelihood rules and a separate equilibrium test quantify different finite-record tasks. The latter controls false alarms for equilibrium Markov models whose center observation identifies a unique complete microstate, with time-even, noninvasive observations. Table~\ref{tab:hierarchy} summarizes the information required.

\begin{table}[htbp]
\centering\small
\caption{Three inference tasks in the 25-state family and their required information.}\label{tab:hierarchy}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}}
\toprule Task & Result & Required information\\\midrule
Transport & Exact population recovery of $\D$ and $K_4$ from endpoint kernels. & Known periodic continuation and intercell rate.\\[2pt]
Hidden dissipation & One full position law permits every finite nonnegative entropy production. & Fixed family; center or stationary preparation; arbitrarily small positive reverse rates.\\[2pt]
Additional measurement & Binary flag identifies parameters within the family; separate candidate and equilibrium tests. & Calibrated bit errors, accurate positions and center; unique center microstate for the equilibrium test.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to previous work}
Confined displacement correlations and effective boundary shifts have been used to recover diffusion \cite{bickel,liu}. Fourth cumulants reveal non-Gaussian motion near surfaces \cite{alexandre}; linear variance alone does not imply a Gaussian displacement law \cite{chubynsky,gueneau}. Counting-field methods yield long-time cumulants \cite{bagrets,touchette}, with bounded endpoint corrections and internal relaxation treated in \cite{wachtel,ferre}. Additive processes with phases and boundaries have an established theory \cite{keilson,hajek}. These results motivate, but do not establish, the joint equalities and observation budgets imposed here. The term ``free cumulants'' in Ref.~\cite{gueneau} refers to free probability, rather than unconfined transport.

Observation-preserving similarities are classical in aggregated Markov models \cite{kienker}. Kienker's rate formulas for a three-state loop imply that models with the same stationary open--closed path law can realize every finite nonnegative entropy production rate \cite[Appendix~2, Fig.~9(a)]{kienker}. Wu and Jia \cite{wujia} derived sufficient statistics for complete stationary coarse-grained records and constructed a compatible equilibrium realization for three-state systems with two observable classes that satisfy their equilibrium conditions. Wagner and Timmer studied models in which detailed balance cannot be determined from the aggregated record \cite{wagnertimmer}. Ehrich preserved complete observable jump statistics while exploring the compatible entropy-production range, including the effect of almost irreversible hidden edges \cite{ehrich}. Igoshin et al. \cite{igoshin} exhibit time-reversible position records with positive microscopic dissipation in a random walk and examine internal-state readouts at observed steps. A close recent sensor construction classifies equilibrium realizability and gives a positive dissipation floor over all finite hidden dimensions for certain time-reversible records \cite{dobrynin}. Aznagulov's updated analysis also gives an architecture-independent lower bound from observed sojourn statistics \cite{aznagulov}. Our positive minimum in one parameter region is explicitly a minimum within the specified family; it has a different quantifier from those unrestricted realization results.

Thermodynamic inference from partial transition and waiting-time records is likewise established \cite{martinez,harunari}. Gu \cite{gu2026} reconstructs boundary propagation and excursion kernels from directed transition waiting times when the detected source and target state sets agree. Here the inputs are endpoint transition probabilities in a reflecting cell and yield free transport coefficients for a specified continuation. Biddle derives a long-time entropy-production estimator from cycle counts and edge fluxes using state sequences and total elapsed time, including cases of partial observation that preserve the required cycle information \cite{biddle2026}. In contrast, the position law in Section~\ref{sec:hiddenfamily} can conceal a continuum of entropy-production rates even with arbitrarily long records; the added binary observation makes a finite-record test possible under the stated center and measurement conditions. Raux, Maier and Seifert bound entropy production in stationary nonequilibrium systems using asymmetric two-time correlations \cite{raux2026}; our paired test instead bounds the probability of false rejection in finite records regenerated at an exactly observed center, with power certified for a specified alternative. Its interpretation depends on whether the observation respects time reversal \cite{hartich,biskerreply}. We specify ordinary time-even state observations and use exact path-law identities, reciprocal correlations, and an explicit finite-record test.

Lucente et al. \cite{lucente} analyze time reversal of fixed-duration bridges and the role of resolving the complete endpoint. Fiusa et al. \cite{fiusa2026} infer thermodynamic properties from durations and time-antisymmetric counts of excursions to a resolved state. We use the same path-reversal principle for a fixed-duration return to a uniquely resolved center. The two paired position-and-bit readings exchange order under reversal. A failed return leaves the test statistic unchanged, and the resulting sequential test controls false alarms under the stated detailed-balance null. Taye \cite{taye2026} reconstructs dissipation at mechanical stall from fluctuation and response measurements, the stall load, and a calibrated mobility ratio in a reciprocal Brownian motor. In our reflecting network the input is a passive position path with no response measurement, and its law can agree across dissipation rates. The calibrated internal bit supplies the information needed by the test.

The order-based multiplier uses the pairwise betting principle of Saha and Ramdas \cite{saha2024}, with the pair symmetry here supplied by reversibility in each return round. First-passage martingales provide related tools for time-additive observables \cite{neri}. The contribution here is the combined transport-recovery, path-equivalence, entropy-range, and measurement-cost analysis in one spatial family, with executable probability certificates.

\section{Boundary kinetics and the limits of transport recovery}\label{sec:boundarymotivation}
A bounded charge chain provides a concrete reason to distinguish the free process from its reflecting restriction. For an even chain of $L$ sites with charges $q_i\in\{-1,0,1\}$, Gauss's law relates link fluxes by $q_i=y_{i+1}-y_i$; the central coordinate is $w=y_{L/2}$. Charge hops, pair creation/annihilation and endpoint exchanges have bounded integer flux increments. The free internal chain is finite and irreducible; reflection suppresses jumps outside $|y_j|\le N$. A charge $c=\pm1$ hops to an empty neighbor at rates $\kappa(1\pm\varepsilon)$ for right and left hops. Opposite charges are created on two empty sites at rate $\Gamma_c$ per orientation and annihilate at rate $\Gamma_a$; a permitted unit charge change at either reservoir site has rate $\gamma$. Each jump updates the affected link according to Gauss's law. For the four-site driven example, $(\kappa,\gamma,\Gamma_c,\Gamma_a,\varepsilon)=(1,0.5,0.6,0.4,0.35)$; the equilibrium example sets $\Gamma_c=0.4,\varepsilon=0$ and keeps the other rates. No restoring potential acts on the common flux. The complete orientation and rate rules are in Supplemental Section~S2.1; related electrostatic algorithms appear in Refs.~\cite{maggs,levrel,levrelbc}. The long-time cumulant rates equal those of reservoir transfer because their cumulative counts differ by a bounded endpoint term. The finite-time laws need not agree.

\begin{proposition}[Free fourth-rate sign and wall-induced sign reversal]\label{prop:mainwallsign}
In a reversible bulk with stationary internal probabilities $p_q$ and individually balanced reverse channels $p_q r(q,q',d_c)=p_{q'}r(q',q,-d_c)$, let $A$ be the internal backward generator, $b(q)=\sum_{q',d_c}r(q,q',d_c)d_c$, and let $\chi$ solve $A\chi=-b$ with $p\chi=0$. Then, for $\D>0$,
\[
K_4\ge\sum_{q,q',d_c}p_q r(q,q',d_c)[d_c+\chi(q')-\chi(q)]^4>0.
\]
Nevertheless, in the specified four-site equilibrium charge chain, for every sufficiently large $N$ a positive wall multiplier common to the boxes $N,2N$ gives a negative exact two-cutoff spectral estimate of $K_4$, without changing any stationary probabilities or the free dynamics. The multiplier may depend on $N$.
\end{proposition}
The first statement follows from the Rayleigh bound on the imaginary-counting-field generator and the Poisson-corrector expression for diffusion. The second follows from a reversible slow-wall construction with crossing rates of order $N^{-2}$ and a parity-resolved low-spectrum calculation. Full proofs are in Supplemental Propositions~S1 and~S2. A static width correction alone cannot enforce that sign in a confined spectral estimate. In the fixed-wall standing-wave expansion, the low decay rate contains both a bulk term $-K_4(m\pi)^4/(24W_N^4)$ and a dynamic wall term $4\D\eta_{w,2}(m\pi)^4/W_N^5$, where $W_N$ is the effective width and $m$ the mode index. Both terms have fourth-power mode dependence. Multiplying both directions of transitions incident to an extreme-height layer by the same positive wall factor leaves equilibrium probabilities and free transport unchanged, but changes $\eta_{w,2}$. For the four-site reversible example with free $K_4=+0.01504436$, a factor $0.1$ gives exact two-cutoff spectral estimates $-0.13322$ for cutoffs 10,20 and $-0.00998$ for 20,40. Moreover, allowing cutoff-dependent slow walls destroys a uniform sign guarantee (Supplemental Proposition~S2). Details of the boundary analysis and two-wall variance appear in Supplemental Sections~S3, S8 and~S9; the earlier forward-spectrum and static single-wall proofs are in the Technical Appendix, Sections A1--A2.

\subsection{Recovering free cumulant rates from interior starts}
Define $C_j(u)$ as the $j$th cumulant of $w(u)-w(0)$ under a joint starting law supported on $|w|\le a$. Use the same joint law at the two delays and set $S_j(t,a)=[C_j(2t)-C_j(t)]/t$. Suppose the confined process agrees with the translation-invariant bulk at all transitions out of $|w|<N-\ell$, including entry to the bordering layer. Beyond that region the wall dynamics may be any Markov rule preserving $|w|\le N$. Define $d_{\rm wall}=N-\ell-a>0$.
\begin{theorem}[Interior-start cumulant rates]\label{thm:maininterior}
Fix a finite irreducible internal chain, its translation-invariant bulk rates, bounded displacement jumps and zero mean velocity. If $d_{\rm wall}\ge\eta N$, $0<\eta<1$, and $0<b_1\le t/d_{\rm wall}\le b_2<\infty$, then constants $C,\xi>0$, independent of the joint starting law and allowed wall dynamics, satisfy
\[
 |S_2(t,a)-2\D|+|S_4(t,a)-K_4|\le C e^{-\xi d_{\rm wall}}.
\]
The targets are the unbounded displacement cumulant rates (equivalently the long-time reservoir count rates for the specified charge chain).
\end{theorem}
\begin{proof}[Proof mechanism]
The isolated analytic eigenvalue of the free tilted generator gives $C_j^{\rm free}(u)=uK_j+b_j(\nu)+O(e^{-\gamma u})$, uniformly over the marginal internal preparation $\nu$. The constant $b_j(\nu)$ cancels between the two delays. Couple the confined and free dynamics until entry into the uncertain region. For fixed small real $s>0$, the Perron exponential martingale bounds the entry probability through time $2t$ by $\sum_{\sigma=\pm1}C_{\sigma s}\exp[2t\theta(\sigma s)-s d_{\rm wall}]$, with positive constants $C_{\sigma s}$ and free exponent $\theta(s)=O(s^2)$ by zero drift. This is exponentially small when $t/d_{\rm wall}$ is bounded. Bounds on moments through order eight control the cumulant error on the entry event; polynomial factors are absorbed into the exponential. Supplemental Theorem~S3 gives the full proof.
\end{proof}
The estimate controls population bias. In a record, select by the initial coordinate only, without discarding future observations that leave the starting region. Statistical precision is a separate requirement.

\begin{table}[htbp]
\centering\small
\caption{Unknown-wall population comparisons for two specified equal-diffusivity charge-chain candidates ($N=20$, start radius 6, delays 10 and 20). The fourth-rate intervals assume joint sign symmetry. The rear-increment square bound also covers nonsymmetric initial mixtures and walls within the specified confinement.}\label{tab:boundarysummary}
\begin{tabular}{lcc}\toprule
 & Driven & Rate-scaled equilibrium\\\midrule
$S_4$ & $[-0.047246,-0.002832]$ & $[0.017336,0.028395]$\\
$\E[(w_{20}-w_{10})^2]$ & $[1.881915,1.894688]$ & $[1.948409,1.951965]$\\\bottomrule
\end{tabular}
\end{table}

The equal-diffusivity example clarifies why recovery and discrimination are different. Holding outgoing bulk rates fixed for $|w|\le16$ and allowing uncertain wall dynamics farther out gives the population intervals in Table~\ref{tab:boundarysummary}. The rear-increment square has disjoint intervals, so its mean already separates these candidates. In a retrospective replay of the same 256 short records, this second moment classified 243 correctly, versus 173 for the two-delay fourth-rate sign. This is a post hoc comparison, not a prospectively selected independent trial. The general fourth-order sampling bound is too conservative to certify the empirical fourth-rate signs. A targeted bound for the second-moment rule instead controls the joint event of obtaining at least 300,000 eligible nonoverlapping windows and making a wrong decision; it does not promise sufficient windows by a deadline. The full definitions, preparations, data and certificates are retained in Supplemental Sections~S5--S7.

A complementary obstruction is proved in Supplemental Proposition~S3: if the hidden state space is allowed to grow with the cutoff, the full confined path law can be identical despite opposite free fourth-rate signs. Thus the fixed-bulk assumptions above are essential to the recovery statement.

We now remove the uncertain-wall issue by specifying a periodic continuation and its actual reflecting restriction. The question becomes whether equal low-order observations, or even identical complete position laws, can mask differences in transport or hidden dissipation. This is the role of the fixed family below; its observation assumptions are not extensions of the unknown-wall theorem.

\section{The first separating signed polynomial moment can have degree four}\label{sec:periodic}
We specify a family of periodic Markov transport mechanisms and exhibit a pair with exact low-degree and center-timing matching. The reflecting restriction is fixed, so the differences cannot be attributed to unknown wall kinetics.

\subsection{A periodic physical current and its true reflected restriction}
A cell has one center microstate $o$ and states $(k,\sigma,H)$ with $k\in\{1,2,3\}$, $\sigma=\pm1$, and $H\in\{L,M_1,M_2,\mathrm U\}$. Set $h=(-1,0,0,1)^T$ and
\begin{equation}\label{eq:cellreadout}
w(o)=0,\quad w(1,\sigma,H)=\sigma,\quad
w(2,\sigma,H)=2\sigma,\quad
w(3,\sigma,H)=\sigma(2+h_H).
\end{equation}
From $o$, each state $(1,\sigma,H)$ is reached at rate $1/8$; the return rate is $1/2$. The layer transitions $1\to2$ and $2\to3$ have rate 1, and their reverses rate $1/2$, preserving $\sigma,H$. At each noncentral layer the hidden generator has row and column order $(L,M_1,M_2,\mathrm U)$ (the symbol $\mathrm U$ denotes the upper hidden label). In this order it is
\begin{equation}\label{eq:hiddenQ}
Q_H(c_1,c_2,r,a)=
\begin{pmatrix}
-2&c_1+a&c_2-a&0\\
c_1-a&-(2c_1+r)&r+2a&c_1-a\\
c_2+a&r-2a&-(2c_2+r)&c_2+a\\
0&c_1+a&c_2-a&-2
\end{pmatrix},\qquad c_1+c_2=2.
\end{equation}
Choose the equilibrium candidate $E$ and the driven candidate $D$. Write $\D$ for diffusivity.
\begin{equation}\label{eq:periodicparameters}
E:\ (c_1,c_2,r,a)=(8/5,2/5,1/50,0),\qquad
D:\ (c_1,c_2,r,a)=(19/10,1/10,r_\star,2/25),
\end{equation}
where $r_\star\simeq1.37166755$ is the unique positive solution of the exact kernel-matching condition
\begin{equation}\label{eq:rootpolynomial}
\int_0^\infty [e^{tG_R}]_{33}\{k_D(t;r)-k_E(t)\}\,dt=0.
\end{equation}
The common layer generator $G_R$ and the hidden kernels $k_j$ are defined below in Section~\ref{sec:kernelmechanism}. This condition fixes diffusion while leaving the time-weighted integral free to differ. Supplemental Section~S15 gives the exact polynomial and its root certificate. The exact root satisfies $r_\star>4/25$; all channels and their reverses have positive rates. The hidden generators have a common uniform stationary law, while the layer weights are $(1,2,4,8)/15$.

Copy the cell at every $n\in\mathbb Z$ and define the physical position $W(n,i)=7n+w_i$. Let $e_+$ and $e_-$ be the unique cell states with $w=+3$ and $w=-3$. Add $(e_+)_n\leftrightarrow (e_-)_{n+1}$ at rate 1 in both directions, identically in both candidates. This edge has actual displacement $7-3-3=1$, and its reverse has displacement $-1$. Every internal edge also has displacement 0 or $\pm1$. A path from $e_-$ to $e_+$ followed by this crossing has net displacement 7, so the free current has a genuine unbounded winding coordinate. Restricting $|W|\le3$ and removing only outward transitions retains exactly the original 25-state cell.

The model is an effective hopping network: the layer and sign describe an excursion from a resolved central configuration, while $H$ represents an internal conformation. Two conformations ($M_1,M_2$) have the same position readout but different transition channels. Opening the connection between neighboring extreme positions permits unbounded transfer, whereas removing just this connection implements reflection. This construction requires neither long-range visible jumps nor an unrelated parallel hidden process. It is a mathematical model of a possible readout architecture, not a calibrated microscopic device.

Candidate $E$ obeys detailed balance in the periodic invariant measure. Candidate $D$ has a nonzero cycle affinity, for example on $L\to M_1\to M_2\to L$. Both have zero stationary mean current by spatial reflection. Their symmetric hidden transition rates also differ; the pair is an identification construction, not an intervention changing only one driving parameter.

\begin{theorem}[Matched low-degree observations for a genuine transport pair]\label{thm:periodic}
For the periodic pair in Eqs.~\eqref{eq:cellreadout}--\eqref{eq:rootpolynomial}:
\begin{enumerate}
\item The free diffusion coefficients are exactly equal and the free fourth rates are different:
\begin{equation}\label{eq:periodicbulk}
\D_E=\D_D\simeq0.38040136,\qquad
-0.008<K_{4,D}-K_{4,E}<-0.007.
\end{equation}
Both fourth rates are positive.
\item In the reflected models, the entire center-indicator process $C_t=\one_{\{w_t=0\}}$ has the same law if the initial layer distributions are the same. Conditional sign and hidden preparations may be arbitrary and may differ between candidates.
\item Start at $o$, or retain signed readings only at and after the first observed center. Let the finite times $T_1,\ldots,T_q$ be deterministic or selected from the complete center record. For every bounded center-record function $F$ and every polynomial $p$ of total signed-readout degree at most three,
\begin{equation}\label{eq:fullmomentmatch}
\E_D[F(C)p(w_{T_1},\ldots,w_{T_q})]
=\E_E[F(C)p(w_{T_1},\ldots,w_{T_q})].
\end{equation}
If $F$ includes the earlier center record, use the common initial layer law in part 2.
\item From the center, $V=w_{41/5}-w_8$ satisfies
\begin{equation}\label{eq:periodicfourthgap}
0.01853<\E_DV^4-\E_EV^4<0.01855.
\end{equation}
Its mean vanishes and its variance is common, so the same interval is the fourth-cumulant difference.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof outline]
The layer $K$ is an autonomous common birth--death process and $w=0$ exactly at its center, proving part 2. Every center departure resets the sign symmetrically and $H$ uniformly. Both hidden generators satisfy $Q_Hh=Q_H^Th=-2h$ and $\langle h,h\rangle=1/2$. Conditional on a layer excursion, the linear hidden correlation is therefore $e^{-2t}/2$ in both candidates. Quadratic readout moments are common; odd total-degree moments vanish by simultaneous sign reversal after the center. These statements remain valid under center-record weights and selected times, proving part 3.

The periodic counting-field calculation reduces the diffusion coefficient to one resolvent value of the hidden squared mode. Equation~\eqref{eq:rootpolynomial} matches that value exactly, while its derivative and the finite-time squared-mode correlation differ. Exact root isolation and rational semigroup bounds give parts 1 and 4. Supplemental Sections~S15 and~S16 provide the formulas and arithmetic certificates, including an independent full-generator check of the free cumulants.
\end{proof}

The initialization qualification is necessary. Starting at the common noncentral state $(3,+,M_1)$ gives $w_0=2$ in both models, but the derivatives of $\E w_t^2$ at zero are $16/5$ and $91/25$. The raw pre-center moments then differ. Waiting for the center is part of the observation protocol, and its time is included in the recording budget.

\subsection{Why equal diffusion can coexist with different fourth statistics}\label{sec:kernelmechanism}
The common radial layer generator (order $0,1,2,3$) is
\[
G_{\rm lay}=\begin{pmatrix}-1&1&0&0\\1/2&-3/2&1&0\\0&1/2&-3/2&1\\0&0&1/2&-1/2\end{pmatrix}.
\]
Its subgenerator on noncentral layers is $G_R=(G_{\rm lay})_{\{1,2,3\}}$ (with the loss rate to the center retained). Write $u=h\odot h-\one/2$ for the componentwise square with its uniform mean subtracted and $v=(0,1,-1,0)^T$. The action of $Q_H$ on the span of $u,v$ is represented in that ordered basis by the matrix $\mathcal B_j$ below. Thus the normalized squared-mode correlation is $k_j(t)=[e^{t\mathcal B_j}]_{11}$:
\begin{equation}\label{eq:hiddenB}
\mathcal B_j=\begin{pmatrix}
-4&2(c_{1,j}-c_{2,j})+4a_j\\
(c_{1,j}-c_{2,j})-2a_j&-2-2r_j
\end{pmatrix}.
\end{equation}
Define $f(t)=[e^{tG_R}]_{33}\{k_D(t)-k_E(t)\}$, the difference of the two squared-mode kernels weighted by the probability of being in layer 3 at time $t$, starting there and avoiding the center. The free diffusion depends on one weighted integral of the kernel, and matching diffusion forces $\int_0^\infty f(t)\,dt=0$. The free fourth rate additionally depends on its first time-weighted integral. The algebraic parameter matches the first integral, while the second differs. This is a dynamical constraint on transport through the common intercell connection: changing the hidden dynamics changes access to that connection.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.9\textwidth]{R15_kernel_mechanism.pdf}
\caption{The hidden squared-mode mechanism in the specified periodic pair. The function $f$ defined above is plotted on the left and $tf$ on the right. An early kernel difference is compensated at later times in the integral controlling free diffusion. The additional time weight entering the fourth rate prevents the same cancellation. Curves illustrate floating-point semigroup evaluations; exact matching and strict nonzero differences are established by the rational and algebraic certificates.}\label{fig:kernel}
\end{figure}

The common diffusivity is approximately 0.3804013606432813. The free fourth rates are approximately 7.764583018273691 and 7.756809330059385; the relative difference is about 0.10\%. This proves existence and links the confined comparison to genuinely different unbounded transport. The next section gives a record budget for distinguishing the two generators using confined observations.

\subsection{A separately certified finite-record rule}\label{sec:periodicrecord}
After reaching the center, take readings at relative times 0,8,8.2. After each window, check the center at intervals $\delta=0.2$ until it is observed again. The starting reading is then known to be zero. Put
\begin{equation}\label{eq:periodicscore}
U=(w_{8.2}-w_8)^2,\qquad Z=10000U^2-30000U+4005.
\end{equation}
Here $Z$ is a score for one observed window. The population values are
\begin{center}\small
\begin{tabular}{lcc}\toprule
Quantity & Equilibrium $E$ & Driven $D$\\\midrule
$\E U$ &0.2814487460&exactly the same\\
$\E U^2$ &0.4345592936&0.4530987240\\
$\E |w_{8.2}-w_8|$ &0.2566636386&0.2535737336\\
$\Var(U^2)$ &4.03271749&4.40558885\\
$\Var(U^2-3U)$ &1.39796239&1.41281312\\\bottomrule
\end{tabular}
\end{center}
Subtracting $3U$ preserves the population difference while reducing the score variance. The unequal absolute-increment means also show why polynomial degree must not be equated with computational simplicity.

At a fixed deadline $\mathcal T$, sum $Z$ over every complete window from the first center. If at least $m=110000$ windows have completed, declare $D$ for positive total score and $E$ otherwise. Abstain when fewer windows have completed. Exact arithmetic establishes, for $\lambda=7/12500000$ and a common $\rho<0.9999719967045258$,
\begin{equation}\label{eq:scoremgf}
\E_Ee^{\lambda Z}\le\rho<1,\qquad
\E_De^{-\lambda Z}\le\rho<1.
\end{equation}
The nonnegative supermartingales generated by these bounds control a wrong crossing at \emph{any} window prefix $n\ge m$. Hence
\begin{equation}\label{eq:periodicjoint}
\Pr_j(N(\mathcal T)\ge110000,\ \text{wrong decision})<0.045941.
\end{equation}
This argument does not assume that a window's score and its subsequent waiting time are independent, or that $N(\mathcal T)$ is a stopping time for the scores alone.

The common layer hitting-time calculation separately gives
\begin{equation}\label{eq:periodicdeadline}
\begin{aligned}
\Pr_j(N(3500000)<110000)&<0.000359307,\\
\Pr_j(\text{correct decision by }3500000)&>0.953699.
\end{aligned}
\end{equation}
The last inequality holds under either candidate and arbitrary original hidden and layer states. It includes initial waiting and counts insufficient windows as failure to make a correct decision. All times are model units. This targeted certificate is established for the specified pair; it is not the general sampling bound of Corollary~S1.

\subsection{Empirical baseline and interpretation}
The original fourth-score experiment used 256 independently generated records per candidate, containing 63,284,116 complete windows. At the deadline $3.5\times10^6$, it gave 510/512 correct decisions. Its median record used 247,208 quantitative position readings and approximately 12.43 million binary center checks. The complete equal-deadline comparison, including the absolute-increment and full-$U$ controls, is retained in Supplemental Section~S17.

This baseline establishes finite-record feasibility. Section~\ref{sec:recordR17} gives stronger distribution-based rules with smaller sufficient budgets. Equality of $\E U$ does not imply equality of the sample mean's full sampling distribution; fluctuations of that mean can retain higher-order information. Theorem~\ref{thm:periodic} concerns the first separating signed polynomial population moment. A full distribution of squared increments contains higher-order information and is a legitimate competing observation summary. The specified pair also changes symmetric hidden rates as well as circulation, so distinguishing it is not yet an unrestricted test for nonequilibrium.

\section{Hidden dissipation and the value of one internal bit}\label{sec:hiddenfamily}
The degree-four example distinguishes two specified transport laws. It does not by itself establish that a record identifies nonequilibrium driving. The same 25-state network permits a sharper analysis of what the position channel determines, what it conceals, and what one additional internal measurement restores.

\subsection{Transport recovery when the continuation is specified}
Keep the layer dynamics, center reset, readout and reflecting restriction in Section~\ref{sec:periodic}, while allowing all parameters of Eq.~\eqref{eq:hiddenQ} satisfying
\begin{equation}\label{eq:familydomain}
c_1=1+d/2,\qquad c_2=1-d/2,\qquad
c_1,c_2>|a|,\qquad r>2|a|.
\end{equation}
Every allowed channel and its reverse then have strictly positive rates. All members share
$\pi_o=1/15$ and $\pi_{k,\sigma,H}=2^k/120$.
For the reflected cell let $Q$ be the 25-state backward generator, $\pi$ its stationary law, and $\nu$ any initial distribution. Since $w=3$ and $w=-3$ identify $e_+$ and $e_-$ uniquely, the population position law determines $p_{++}(t)=[e^{tQ}]_{e_+,e_+}$ and $p_{+-}(t)=[e^{tQ}]_{e_+,e_-}$, the two endpoint transition probabilities. Put
\begin{align}\label{eq:endpointobservables}
R_0&=2\int_0^\infty[p_{++}(t)-p_{+-}(t)]\,dt,\notag\\
R'_0&=-2\int_0^\infty t[p_{++}(t)-p_{+-}(t)]\,dt,\\
h_0&=\int_0^\infty[p_{+-}(t)-1/15]\,dt.\notag
\end{align}
For the specified periodic connection, now with a common known rate $\gamma_{\times}>0$, the free transport coefficients are
\begin{equation}\label{eq:endpointrecovery}
\D=\frac{49\gamma_{\times}/15}{1+\gamma_{\times}R_0},\qquad
K_4=98\D+\frac{24\gamma_{\times}}{1+\gamma_{\times}R_0}
\bigl(49h_0\D-R'_0\D^2\bigr).
\end{equation}
Thus these free coefficients are functionals of the confined population path law once the continuation is fixed. Equation~\eqref{eq:endpointrecovery} is an exact inverse relation; estimating the infinite-time integrals from a finite sampled record requires separate truncation and statistical error control. Couple the two common radial layer processes until both reach the same uniquely resolved center; once there, the complete state can be coupled. This gives a uniform tail bound $\|\nu e^{tQ}-\pi\|_{\rm TV}<\tfrac43e^{-t/22}$, independent of the hidden circulation. Supplemental Section~S21 bounds the three omitted integrals explicitly; finite-record statistical and quadrature errors remain separate. If the intercell rate is unknown, it remains invisible in the closed cell and this recovery no longer applies.

\subsection{Complete position records leave a continuous ambiguity}
Define
\begin{equation}\label{eq:familyinvariants}
P=2d^2-8a^2,\qquad
\mathcal B=\begin{pmatrix}-4&2d+4a\\d-2a&-2-2r\end{pmatrix}.
\end{equation}
The matrix $\mathcal B$ governs the squared hidden mode of Eq.~\eqref{eq:hiddenB}.

\begin{theorem}[Visible path classes in the fixed 25-state family]\label{thm:visibleclass}
For the reflected family in Eq.~\eqref{eq:familydomain}, start at the center, retain the process after its first observed center, or use the common stationary preparation.
Two members have identical complete position-path laws if and only if either they have the same nonzero $P$ and the same $r$, or both have $P=0$.
For these preparations the same sufficient equivalences hold for their free physical position paths under a common specified periodic continuation. On the unbounded network, stationary preparation refers to the invariant phase distribution sampled independently of a common initial cell coordinate, not to a normalizable stationary position law. More generally the common joint initial distribution must be invariant under the cellwise similarity in the proof.
Every member's stationary reflected position path is time reversible under ordinary time reversal.
\end{theorem}

For $P\ne0$, the proof uses a similarity that only mixes $M_1,M_2$, which have identical readouts. It commutes with every position projector and with the common intercell connection, so it preserves all finite-dimensional visible distributions. At $P=0$, continuity and a strong lumping show that even $r$ is invisible. Conversely, the complete fourth-increment curve from a center determines $k(t)=[e^{t\mathcal B}]_{11}$. Its derivatives satisfy
\begin{equation}\label{eq:fourthkernelidentifies}
k''(0)=16+P,\qquad k'''(0)=-64-(10+2r)P.
\end{equation}
They identify $P,r$ when $P\ne0$; for $P=0$, $k(t)=e^{-4t}$. These are population identifiability statements. The theorem does not cover an arbitrary prescribed hidden pure state before the first center. Supplemental Section~S20 gives the full proof and an independent generator audit.

In particular, the driven candidate $D$ has an equilibrium counterpart $S$ on exactly the same graph:
\begin{equation}\label{eq:equilibriumshadow}
S:\quad c_1=1+\frac{\sqrt{2009}}{50},\quad
c_2=1-\frac{\sqrt{2009}}{50},\quad r=r_\star,\quad a=0.
\end{equation}
Both $D$ and $S$ have $P=4018/625$. Their full position laws agree, including in the specified free network, and consequently their free diffusion and all free cumulant rates agree. With the model's ordinary time reversal, their entropy production rates differ:
\begin{center}\small
\begin{tabular}{lrrr}\toprule
Model & $\D$ & $K_4$ & $\Sigma$\\\midrule
$E$ & $0.3804013606$ & $7.7645830183$ & $0$\\
$D$ & $0.3804013606$ & $7.7568093301$ & $0.1878497162$\\
$S$ & $0.3804013606$ & $7.7568093301$ & $0$\\\bottomrule
\end{tabular}
\end{center}
The displayed decimals illustrate exact definitions. For equal prior probabilities of $D,S$, every position-only decision rule has correct-decision probability at most $1/2$, irrespective of record duration or the order of the statistic used.

\subsection{The full range of hidden entropy production}
Treat the hidden labels as time-even states and set $k_B=1$. The stationary Markov entropy production per model time is
\begin{equation}\label{eq:entropyfamily}
\Sigma=\sum_{i<j}(\pi_iq_{ij}-\pi_jq_{ji})
\log\frac{\pi_iq_{ij}}{\pi_jq_{ji}}
=\frac{14a}{15}\log
\frac{(b+2a)(r+2a)}{(b-2a)(r-2a)},\quad b=1-P/8.
\end{equation}
The center-reset and symmetric intercell edges contribute zero. Conversion of this model entropy production into dissipated power would require additional physical calibration.

For a fixed nonempty $(P,r)$ class, the legal absolute circulation is
\begin{equation}\label{eq:circulationrange}
x_0\le |a|<x_1,\qquad
x_0=\sqrt{\max(0,-P/8)},\qquad
x_1=\tfrac12\min(1-P/8,r),
\end{equation}
where $-8<P<8$ and $r>2x_0$. The entropy production is continuous and strictly increasing in $|a|>0$, and diverges as $|a|\uparrow x_1$. Therefore its attainable range is $[0,\infty)$ for $P\ge0$, and $[\Sigma(x_0),\infty)$ with a strictly positive minimum for $P<0$. The $P=0$ visible class, which also allows changes in $r$, has range $[0,\infty)$.
Every finite value in these ranges is attained with strictly positive reverse rates; the absence of an upper bound requires allowing some reverse rates to approach zero. For $D,S$, the admissible interval is $0\le |a|<491/5000$. One fixed position law thus permits any finite nonnegative entropy production without increasing the number of states.

The positive minimum when $P<0$ is conditional on this specified model family. It is not a theorem excluding all equilibrium hidden realizations of the observed law. Separately, the stationary position law in Theorem~\ref{thm:visibleclass} has zero time-reversal asymmetry for every $P$: time reversal sends $a$ to $-a$, leaving its visible class unchanged. This reversibility alone does not decide whether a family-external equilibrium realization exists.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{R17_hidden_dissipation.pdf}
\caption{The visible class containing $D$ and $S$, with $P=4018/625$ and $r=r_\star$. (a) The complete position law and all free transport statistics under the specified continuation remain fixed while entropy production varies from zero without a finite upper bound as a reverse rate approaches zero. (b) The added bit gives a nonzero stationary antisymmetric correlation, shown at lag $0.2$; independent 10\% bit errors reduce it by the known factor $0.8$. Curves illustrate the exact family formulas using floating-point evaluations. They do not measure finite-record accuracy.}\label{fig:hiddenR17}
\end{figure}

\subsection{One internal bit restores population identification}
Suppose each position reading is supplemented by the time-even flag
$\mathsf B=\one_{\{K>0,H=M_1\}}$. The flag is defined on every noncentral layer, not only at the outer layer. The position channel supplies $\mathsf A=\one_{\{|w|=3\}}$.
For a stationary confined record, define
\[
F(t)=\E[\mathsf A_0\mathsf B_t],\quad
F_{\rm rev}(t)=\E[\mathsf B_0\mathsf A_t],\quad
C(t)=\E[\mathsf B_0\mathsf B_t].
\]
Their right derivatives are
\begin{equation}\label{eq:bit-slopes}
F'(0+)=\frac{2(c_1+a)}{15},\quad
F_{\rm rev}'(0+)=\frac{2(c_1-a)}{15},\quad
C'(0+)=-\frac7{30}(2c_1+r)-\frac1{60}.
\end{equation}
Consequently the augmented population record identifies the full family, including its $P=0$ degeneracy:
\begin{equation}\label{eq:bit-inversion}
\begin{split}
a&=\tfrac{15}{4}(F'-F_{\rm rev}'),\qquad
c_1=\tfrac{15}{4}(F'+F_{\rm rev}'),\qquad c_2=2-c_1,\\
r&=-\tfrac{30}{7}C'-2c_1-\tfrac1{14}.
\end{split}
\end{equation}
Here all derivatives are taken at $0+$. Substitution in Eq.~\eqref{eq:entropyfamily} recovers the family's entropy production. If each bit is independently flipped with a known probability $q<1/2$, independently of the process and other readings, the cross-correlation slopes are multiplied by $1-2q$ and the bit-autocorrelation slope by $(1-2q)^2$. The inversion remains valid after these corrections. The noisy autocorrelation derivative uses the positive-lag continuation; independent readout noise creates a jump between that intercept and the square of a single reading.

The same bit also supplies a statement beyond candidate classification. Any stationary detailed-balanced process obeys reciprocal two-time correlations for time-even observables. Here
\begin{equation}\label{eq:bit-nonreciprocity}
\left.\frac{d}{dt}\{F(t)-F_{\rm rev}(t)\}\right|_{0+}=\frac{4a}{15}.
\end{equation}
A nonzero antisymmetric correlation therefore excludes an ordinary equilibrium realization of the augmented stationary observations, without restricting the alternatives to $E,D,S$. Independent symmetric bit errors scale this signal and do not create it. Stationarity and the stated time-reversal convention are essential. Equations~\eqref{eq:bit-slopes}--\eqref{eq:bit-nonreciprocity} concern population curves; they neither provide a finite-sample derivative confidence bound nor replace the separately certified finite-record rule for the three specified candidates.

\section{What an additional binary readout buys}\label{sec:recordR17}
Position records cannot distinguish $D$ from its equilibrium realization $S$ under the preparations specified above. We now quantify two observation choices: retaining more information from the same position readings, and adding a binary substate measurement. Position and center readings are accurate in this section. This assumption is separate from the position-noise protocols retained in Supplemental Section~S18.

\subsection{Stronger controls using the same two positions}
Start each window at the unique observed center, read at relative times $8$ and $41/5$, and then search for the next center on a grid of spacing $1/5$. Use exactly the first $n$ complete windows. Declare no decision if they have not completed by the prescribed deadline. For the specified pair $E,D$, compare a likelihood score based on the complete distribution of $U=(w_{41/5}-w_8)^2$ with one based on the joint distribution of the two signed positions. The latter retains the individual position levels and their order, which $U$ discards.

For candidates $i,j$, let $p_i$ be their one-window observed distributions and define
\begin{equation}\label{eq:hellingerR17}
H_{ij}=\sum_y\sqrt{p_i(y)p_j(y)}.
\end{equation}
Under $i$, the probability that the first-$n$ exact likelihood favors $j$ is at most $H_{ij}^{n}$. Summing over the other candidates and adding the probability of failing to complete $n$ windows gives a deadline guarantee. The two events may be dependent. These scores omit the likelihood of the waiting record and terminal censoring, so their sufficient budgets are not claimed to be optimal.

\subsection{A calibrated binary substate measurement}
At each of the two position readings, additionally record
\begin{equation}\label{eq:binaryflagR17}
\mathsf B=\one_{\{K>0,\ H=M_1\}}.
\end{equation}
Thus $M_1$ is detected at every noncentral layer, not only at the outer layer. The extra cost is two binary readings per complete window. For the noisy case, each bit is flipped independently with known probability $0.1$, independently of the latent process. The center search still uses the accurate position channel.

The resulting distributions distinguish the three specified candidates $E,D,S$. Integer interval semigroups cover both algebraic parameters, including the square root defining $S$. We also freeze an executable integer log-score table: every per-observation log score differs from its exact value by less than $10^{-12}$, and the resulting factor $e^{n10^{-12}}$ is included in Table~\ref{tab:recordR17}. No parameter, threshold or table entry is selected from new test records. The likelihood and binary-readout proofs are in Supplemental Section~S22.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llrrr}
\toprule
Candidates & Observation & First $n$ windows & Deadline & Total failure bound\\
\midrule
$E,D$ & Full $U$ distribution & 65,000 & $2.0\times10^6$ & $<4.636\%$\\
$E,D$ & Two-position joint law & 55,000 & $1.7\times10^6$ & $<4.193\%$\\
$E,D,S$ & Positions and exact bits & 110,000 & $3.5\times10^6$ & $<0.385\%$\\
$E,D,S$ & Positions and 10\%-error bits & 110,000 & $3.5\times10^6$ & $<3.960\%$\\
\bottomrule
\end{tabular}
\caption{Per-candidate theoretical bounds, including initial center search, insufficient windows, and integer-score rounding. Deadlines use model time. The rules use the first prescribed number of windows, whereas the original fourth-order empirical rule used all complete windows at its deadline. They share the same position-sampling protocol but are different decision rules. The last two rows additionally require substate access and calibrated bit errors.}
\label{tab:recordR17}
\end{table}

In particular, a 10\%-error binary substate flag yields a correct-decision probability above $96.04\%$ by the stated deadline for each of $E,D,S$. At a 50\% bit-error rate the flag carries no substate information, and the $D,S$ affinity is one. The result quantifies a specified measurement extension; it is not a uniform guarantee for arbitrarily weak driving, an unknown detector error rate, or an unrestricted hidden-state model class.

\subsection{New records and counted measurement costs}
We generated 128 complete records for each of $E,D,S$, with 110,000 regenerative windows per record, after freezing the rules and new random seeds. The 384 records contain 42,240,000 windows and preserve each window's dependence on its subsequent return time. The two position-only rules use their first 65,000 or 55,000 windows and are evaluated on $E,D$ only. They gave 253/256 and 256/256 correct decisions. The exact-bit rule gave 384/384, and the 10\%-error-bit rule 382/384, with one $D\to S$ and one $S\to D$ error. Every record completed its required count before its deadline. These empirical outcomes are separate from the theoretical guarantees in Table~\ref{tab:recordR17}.

The joint-position rule needs 110,000 quantitative readings; either flag rule needs 220,000 quantitative readings plus 220,000 additional binary marks. Median binary center-check counts were approximately 5.54 million and 11.07 million, respectively. The full-$U$ rule used 130,000 quantitative readings and a median 6.54 million center checks. Thus halving the sufficient window budget also reduces the observed center-search burden, although no optimum is proved. Supplemental Section~S23 specifies the simulation, complete confusion counts, raw-data encoding, and cost convention.

\subsection{A finite-record witness against a composite equilibrium null}
\label{sec:r17bridgewitness}

The additional bit also permits a test whose null hypothesis is not restricted
to the three candidate generators. Assume a time-homogeneous finite continuous-time Markov
chain, ordinary time reversal of even state variables, noninvasive readings,
and a unique full state $o$ identified exactly by $w=0$. The equilibrium null
allows any generator and any number of hidden states, provided it has a
detailed-balance measure with positive weight at $o$. Denote this null class by $H_0$.

Start each round at $o$, measure position and the noisy $M_1$ bit at $s$ and
$s+\tau$, and check for $o$ at $\ell=2s+\tau$. Put
\begin{equation}\label{eq:r17bridgescore}
 X=\mathbf1\{\Xi_\ell=o\}
   \bigl(\mathsf A_s\widetilde{\mathsf B}_{s+\tau}-\widetilde{\mathsf B}_s\mathsf A_{s+\tau}\bigr),
 \qquad \mathsf A_t=\mathbf1\{|w_t|=3\}.
\end{equation}
Here $\Xi_t$ denotes the complete Markov state; $\mathsf B_t$ is the true time-even binary mark and $\widetilde{\mathsf B}_t$ is its noisy readout. In the 25-state family the mark is the noncentral $M_1$ flag; under every null generator the same fixed binary detector is used at both times. The exact center observation tests $\Xi_\ell=o$. Both bit readings use the same error channel, with fresh noise variables independent of the path and of each other. Rounds that fail the final center
check are retained with $X=0$; the next round starts after a subsequent exact
center detection on the prescribed sampling grid.

Detailed balance makes a same-center bridge invariant under time reversal,
which exchanges the two read times and changes the sign of $X$. Consequently
$\Pr(X=1)=\Pr(X=-1)$ under every stated equilibrium null, even though each
round starts at $o$ rather than in stationarity. For a fixed $0<\lambda<1$,
\begin{equation}\label{eq:r17bridgewealth}
 \mathcal E_n=\prod_{i=1}^{n}(1+\lambda X_i)
\end{equation}
is a nonnegative martingale indexed by completed rounds. Rejecting when it
first reaches $1/\alpha$ has probability at most $\alpha$ under every null model by Ville's maximal inequality \cite{howardville}. This remains valid with a calendar deadline; no independence between a
round's score and its subsequent waiting time is required.

For the specified driven model $D$, independent bit flips of probability
$1/10$, and exact position and center readings, we freeze
$s=7$, $\tau=1/5$, $\lambda=7/480$, and $\alpha=1/20$.
A rational semigroup and return-time certificate gives, for the first
$14{,}500{,}000$ rounds and model-time deadline $505{,}000{,}000$,
\begin{equation}\label{eq:r17bridgebudget}
 \sup_{Q\in H_0}\Pr_Q(\hbox{ever reject})\le0.05,
 \qquad
 \Pr_D(\hbox{reject by the deadline})>0.9582.
\end{equation}
The latter bound includes a possibly noncentral initial state, center
acquisition, and a conservative integer implementation of the decision rule.
These are analytical and arithmetic guarantees for the ternary rule.

The equilibrium test with this ternary score has a larger sufficient budget than candidate classification:
the displayed budget uses about $132$ times as many rounds and $144$ times
as much model time as the noisy-bit three-candidate classification budget.
These are sufficient budgets, with different statistical targets and power
bounds; their ratio is not a lower bound on the cost of equilibrium testing.
Failure to reject does not establish equilibrium, and the stated power is
for $D$, not uniformly for all driven generators.

Supplemental Section~S24 gives the bridge symmetry, executable decision rule, and the separate power and calendar-time bounds.

\subsubsection*{Retaining both observed symbols}
The ternary score in Eq.~\eqref{eq:r17bridgescore} is a simple baseline. A sharper test retains the eight symbols $Y=2|w|+\widetilde{\mathsf B}\in\{0,\ldots,7\}$ in the 25-state family at the same two read times. For every null generator, use the same predeclared encoding at both times: if $w\notin\{-3,-2,-1,0,1,2,3\}$, assign an additional symbol $\star$. Set every multiplier involving $\star$ to one. The additional symbol never occurs in the specified 25-state model. For a return to $o$, use a positive rational multiplier $b_{ij}$ for the ordered pair of observed symbols $(i,j)$; on a failed return use multiplier one. Impose
\begin{equation}\label{eq:pairbetR18}
 b_{ii}=1,\qquad b_{ij}+b_{ji}=2.
\end{equation}
Every equilibrium null defined above has symmetric unnormalized returned-pair weights. Hence the product of these multipliers is a nonnegative martingale under the same composite null, and crossing 20 still has false-alarm probability at most $0.05$. No additional quantitative readings or knowledge of the equilibrium generator are required.

For $D$ and the same 10\% independent flag-error channel, a deterministic design scan selects $s=7.8$, $\tau=0.2$ and rational multipliers with denominator $10^6$. Write $\mathcal E_m$ for the product after $m$ complete rounds and $\rho$ for the expected inverse square root of one multiplier, including failed returns. Regeneration gives $\E_D[\mathcal E_m^{-1/2}]=\rho^m$. If the product never reaches 20 by round $m$, then $\mathcal E_m<20$; Markov's inequality bounds the probability by $\sqrt{20}\rho^m$. The arithmetic certificate gives $\rho<0.99999753487598019539$. Counting initial center acquisition, incomplete rounds and integer-score rounding, the specified rule with $1{,}900{,}000$ complete rounds has probability of rejecting the equilibrium null under $D$ by model time $70{,}000{,}000$ strictly greater than $0.95808$. The 5\% false-alarm bound also covers earlier rejection at complete rounds. Supplemental Section~S25 gives the construction and certificate. This deterministic power guarantee is evaluated separately from the simulations below.

The resulting sufficient deadline is 86\% shorter than that of the ternary-score test, with the same observation assumptions and two quantitative read times per round. It is still twenty times the sufficient deadline of the three-candidate classification rule. These are comparisons of specified procedures, not lower bounds on measurement cost.

\paragraph{Simulation of the paired bridge protocol.}
For each of $E,D,S$, we generated 64 independent seeded records from layer 3, applying the fixed paired-symbol rule with the same grid, read times, bit-error channel, integer thresholds and deadline. The simulation uses the joint observation skeleton and conditional return clock, rather than every unobserved microscopic jump. All 192 records either reached the rejection threshold early or completed the required 1.9 million rounds by the deadline. Table~\ref{tab:bridgeempirical} reports all outcomes; the equilibrium examples have different finite-batch rejection proportions. The six rejections under $E$ (9.375\%) have a one-sided binomial tail probability at most 0.1001 at the boundary null probability 0.05. This observation does not reject the certified false-alarm upper bound at the 5\% level and does not independently prove it. For $D$, the median completion time across all 64 records is about 13.19 million model-time units, with 37.53 million center checks and 728,090 readings of each quantitative position and binary flag. The two equilibrium examples each used a median of about 195.5 million center checks. Supplemental Section~S26 gives the record statistics and reproducibility details.
\begin{table}[htbp]
\centering\small
\caption{Paired-bridge simulations: all 64 independently seeded records per model, with 10\% independent flag flips. Rejection under $E,S$ is a false alarm; nonrejection under $D$ is a missed detection.}\label{tab:bridgeempirical}
\begin{tabular}{lrrr}\toprule Model & Rejected & Not rejected & Median rounds\\\midrule
$E$ & 6 & 58 & 1,900,000\\
$D$ & 63 & 1 & 364,045\\
$S$ & 1 & 63 & 1,900,000\\\bottomrule
\end{tabular}
\end{table}

\section{Preparation, detector calibration, and unknown continuations}\label{sec:scopeR17}
The likelihood bounds above assume accurate position and center readings and a known independent bit-error channel. The position-noise results concern different protocols. With integer current spacing one and known zero offset, rounding Gaussian position readings with standard deviation $0.075$ makes the original two-candidate fourth-score procedure agree with its noise-free version except on an explicitly bounded event; its correct-by-deadline probability exceeds $95.322\%$. This includes noisy center detection. A separate continuous-readout protocol assumes accurate center labels and uses a bounded, noise-calibrated score. Its finite-count simulations do not measure deadline completion. The complete assumptions, parameter neighborhoods, noise tables and proofs are retained in Supplemental Sections~S18 and~S19.

For the full position-path equivalences, center or stationary preparation is essential. A common noncentral hidden pure state can produce different transient position laws. The regenerative rules include the initial wait for the unique center in their time budgets. Population identification from stationary derivatives and finite-record classification from center-prepared windows are therefore separate claims with separately stated preparation conditions.

Known continuation is also essential. Changing the intercell connection changes free transport while leaving the closed-cell record unchanged. Without a fixed hidden-state class there is a stronger obstruction: Supplemental Proposition~S3 constructs equal-diffusivity models with identical complete confined paths and opposite free fourth rates. Its state count grows with the cutoff. This broader counterexample is retained as a boundary on universal recovery claims; the main entropy and measurement results use the single fixed 25-state family.

\subsection{Measurement interpretation and time scale}
Real-time charge counting in quantum dots is an example of a technique that resolves individual transport events rather than only their mean current \cite{gustavsson}. A corresponding implementation of the present model would additionally need a detector distinguishing one internal conformation from the others, a center configuration with no unresolved substate, and sufficiently weak measurement backaction. Those features and the exact transition rates have not been established for that experiment. Let $t_0$ denote the experimentally calibrated duration of one model-time unit. The 70-million-unit sufficient deadline corresponds to $7\times10^7t_0$ and the center grid requires resolution $0.2t_0$. For illustration, $t_0=10\,\mu$s gives a deadline of 700 s and a 2-$\mu$s grid; $t_0=1$ ms gives 70,000 s and a 0.2-ms grid. These examples are dimensional conversions, not measured device rates or feasibility claims. The large number of center checks is a genuine constraint even when only two quantitative positions per round enter the score. The model entropy production is in units of $k_B$ per model time; a heat-power inference would require thermodynamic and detector calibration.

\section{Discussion and conclusions}\label{sec:conclusion}
Confinement affects both the recovery of free transport statistics and the interpretation of those statistics. The boundary example shows that reversible wall kinetics can contaminate a spectral fourth-rate estimate. The interior-start result controls population recovery when a fixed bulk is known away from the walls; the simple second-moment comparison shows that a higher-order estimator need not be the best discriminator.

The fixed 25-state family then isolates the inference problem even when the reflecting restriction and periodic continuation are specified. Exact population endpoint kernels determine $\D$ and $K_4$, with a uniform bound on the tails of their time integrals. For $E$ and $D$, center timing agrees for a common initial layer law, and signed polynomial moments through degree three agree for readings starting at the observed center, yet a fourth-degree population moment distinguishes them. More strongly, the $D$ and $S$ comparison extends to a family in which one complete position-path law admits both equilibrium and arbitrarily dissipative implementations, under center or corresponding stationary preparations, with identical free transport statistics. No increase in observation duration or fluctuation order can resolve that ambiguity using positions alone.

Adding a calibrated binary flag identifies the hidden parameters from stationary correlation slopes within the family. The finite-record likelihood rules address a different task: classification of three specified candidates. The paired center-return test controls false alarms for detailed-balanced finite Markov models with a uniquely resolved complete center microstate, time-even observables, and noninvasive readout with a common independent bit-error channel. Its sufficient deadline for the specified driven model is 70 million model-time units. Simulation of that fixed rule yields 63 rejections out of 64 driven records and 6 and 1 rejections out of 64 records for the two equilibrium examples.

The endpoint identities and population derivative inversion do not by themselves give finite-sample statistical errors. The preparation, continuation, measurement parity and detector assumptions determine the scope of each result. The time units and the relation of model entropy production to heat dissipation need experimental calibration. With those distinctions, the analysis provides a sequence for measurement design: recover the transport properties allowed by the boundary information, establish the remaining complete-record ambiguities, and select an added observable with separately quantified reliability and cost.

\section*{Computational methods and verification}
The present research extension used OpenAI GPT through ChatGPT and Codex for mathematical exploration, code development, and symbolic and numerical checks (documented model: GPT-6.2, with some model identifiers unavailable). The earlier forward-spectrum and static single-wall derivations retained in the Technical Appendix belong to the previous research and retain their original provenance. AI-assisted derivations and code were used to explore candidate models, implement exact rational enclosures, perform numerical matrix-exponential cross-checks, simulate the observation skeleton and prepare figures from numerical results. The mathematical claims are supported by explicit derivations and executable arithmetic certificates, with distinct numerical implementations and frozen seeds for the simulations. Deterministic certificate outputs and empirical Monte Carlo results are distinguished throughout the article and supplement. The computational checks are documented in materials prepared for this study.

\section*{Statements and declarations}
\textbf{Competing interests and funding.} The author declares no competing interests. No funding was received for this work.

\textbf{Author contributions.} Rongzhen Dai directed the scope and interpretation of this study.

\subsection*{Data availability}
The fixed-wall forward calculation, single-wall mass correction and rigorous first-gap enclosure are documented at \url{https://doi.org/10.5281/zenodo.24630459}; related earlier results and software are archived at \url{https://doi.org/10.5281/zenodo.22955855} and \url{https://doi.org/10.5281/zenodo.23246514}. This preprint consists of the article, Supplement and Technical Appendix. The reproduction materials are held separately and include manuscript and supplementary sources, provenance of the retrospective second-moment comparison, periodic-model definitions, certificates, per-record scores, observation-cost data, figure code, and independent arithmetic and record checks. The three-candidate experiments comprise 384 records with 42,240,000 complete windows; the paired-bridge simulations comprise 192 records with 263,773,872 complete rounds. The Supplement describes their observation protocols. The reproduction materials retain the individual seeds. The new simulation records have not yet been deposited in a public repository.

\subsection*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
OpenAI ChatGPT and OpenAI Codex assisted with mathematical exploration, manuscript drafting and language editing, code development, and symbolic and numerical checks; Google Gemini assisted with language editing and symbolic checks. The author has verified the main conclusions, analytical methods, and computational procedures and takes responsibility for the manuscript and its scientific interpretation.

\begingroup\footnotesize
\raggedright

\endgroup

\clearpage
\begingroup
\section*{Supplementary Material}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{S.\arabic{section}}\fi
\setcounter{subsection}{0}
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{S.\arabic{section}.\arabic{subsection}}\fi
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{S.\arabic{equation}}\fi
\setcounter{figure}{0}
\renewcommand{\thefigure}{S\arabic{figure}}
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{S.\arabic{figure}}\fi
\setcounter{table}{0}
\renewcommand{\thetable}{S\arabic{table}}
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{S.\arabic{table}}\fi
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{S\arabic{theorem}}
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{S.\arabic{theorem}}\fi
\setcounter{proposition}{0}
\renewcommand{\theproposition}{S\arabic{proposition}}
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{S.\arabic{proposition}}\fi
\setcounter{corollary}{0}
\renewcommand{\thecorollary}{S\arabic{corollary}}
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{S.\arabic{corollary}}\fi

\section{Supporting spectral results and scope}
The supplement contains the detailed charge-chain model, boundary and interior-start results, statistical comparisons, and proofs for the periodic transport family. The experiments are identified by their observation protocols. In the charge-chain sections symbols are local to that model. For the periodic proofs, the established computational notation uses $c$ for the center state and also (only in seam formulas) for the intercell rate; these mean $o$ and $\gamma_{\times}$ in the main article, respectively. Endpoint states $A,B$ are the main-text $e_+,e_-$; the squared-mode matrix $B$ is $\mathcal B$, the layer generator $G$ is $G_{\rm lay}$, and the article and the periodic proofs both use $Z$ for the quartic score. The single-mode kernel $f$ in the path-law proof is $k$ in the article; the weighted difference $f$ in the figure caption is a separate function. In the periodic proofs, $R_1$ is the main-text $R_0\prime$ and $d_H$ is $d=c_1-c_2$. The reverse cross-correlation is $F_{\rm rev}$ throughout. Other locally reused letters (including $H$, $B$, $Z$, and $\lambda$) have their meaning specified in the section where used. This dictionary also specifies how the archived computational symbols map to the article. Equation and section references prefixed in the text by ``main'' belong to the accompanying article. The forward and static results originate in the earlier spectral study (\url{https://doi.org/10.5281/zenodo.24630459}); their reuse does not constitute a new result of the present observation hierarchy.
\begin{theorem}[Forward spectral limit]\label{thm:forward}
Fix even chain length $L=2k$, zero restoring strength, rates $\kappa,\gamma,\Gamma_c,\Gamma_a>0$, and $|\varepsilon|<1$. Use the charge-sign-symmetric transport, pair and endpoint exchange rules of Section~\ref{sec:orientation}, with exchange only at the two endpoints, suppressing precisely those jumps leaving the flux bounds. For the confined negative backward generator, the scaled low decay eigenvalues converge with algebraic multiplicity on contours avoiding the limiting spectrum to $\mathcal D(j\pi/2)^2$, $j=0,1,2,\ldots$, where $\mathcal D=\theta''(0)/2>0$. In particular, the actual relaxation gap $\Delta_N$ satisfies
\begin{equation}\label{eq:forward}
 N^2\Delta_N\longrightarrow\pi^2\theta''(0)/8.
\end{equation}
The ratio of the second nonzero decay rate to the gap tends to four. Constants in the proof may depend on the fixed length and rates.
\end{theorem}
\begin{theorem}[Static wall shift]\label{thm:wall}
In the setting of Theorem~\ref{thm:forward}, normalize the one-wall stationary measure to bulk mass one per layer. The measure exists and is unique with this normalization, and its signed excess $s_w$ is absolutely summable. Then
\begin{equation}\label{eq:width}
 \Delta_N=\frac{\mathcal D\pi^2}{(2N+1+2s_w)^2}+O(N^{-4}).
\end{equation}
\end{theorem}
The complete proofs of these previously established ingredients are supplied separately in the Technical Appendix, Sections~A1 and A2. The current Supplement retains the additional boundary and observation results. The static proof uses the same $\beta_{\rm spec}=\mathcal D\pi^2/4$ as Section~\ref{sec:coarse}. The inward coordinate at the upper wall is $j=N-w$; thus its signed increments are opposite to those in the central coordinate $w$. The dynamic wall term and cutoff-dependent slow-wall construction are developed below and proved in Section~\ref{sec:spectraldetails}.

\section{The observed current and the information being compared}\label{sec:model}
\subsection{Charge chain and free current statistics}\label{sec:orientation}
Let $L=2k$ sites carry charges $q_i\in\{-1,0,1\}$, $i=0,\ldots,L-1$. Denote the signed link fluxes by $\mathbf y=(y_0,\ldots,y_L)$, increasing from the left reservoir to the right reservoir. The first component is the left reservoir flux (oriented into the chain); the last is the negative of the right reservoir flux oriented into the chain. Gauss's law gives
\begin{equation}\label{eq:gauss}
 q_i=y_{i+1}-y_i,\qquad w=y_k.
\end{equation}
Fixing the charges leaves one common integer translation of all link heights. The central height $w$ specifies this coordinate. In the confined chain every $|y_j|\le N$; a jump that violates any of these bounds is suppressed. In the unbounded chain there is no height restriction. The charge vector evolves by a finite irreducible Markov chain in the unbounded case, with transition rates independent of $w$. In the confined model the allowed charge shapes can depend on the distance from a wall. The path and irreducibility proofs are in the Technical Appendix, Section A1.1.

The continuous-time moves are as follows.
\begin{enumerate}
\item Transport: a charge $c=\pm1$ moves to an empty neighboring site. A rightward hop changes its link flux by $-c$ at rate $\kappa(1+\eps)$; the reverse direction changes the flux by $+c$ at rate $\kappa(1-\eps)$.
\item Pair creation and annihilation: from two empty neighbors, each pair $(e,-e)$ with $e=\pm1$ is created at rate $\Gamma_c$ with link increment $e$; the reverse occurs at rate $\Gamma_a$ with increment $-e$.
\item Exchange: a permitted change $q_x\mapsto q_x+\delta$, $\delta=\pm1$, at an endpoint occurs at rate $\gamma$, changing the exterior-to-site flux by $-\delta$ and its reservoir count by $\delta$.
\end{enumerate}
The rates satisfy $\kappa,\gamma,\Gamma_c,\Gamma_a>0$ and $|\eps|<1$. There is no restoring potential for the common flux coordinate. For the driven example,
\begin{equation}\label{eq:rates}
 L=4,\quad\kappa=1,\quad\gamma=0.5,\quad\Gamma_c=0.6,\quad\Gamma_a=0.4,\quad\eps=0.35.
\end{equation}
The equilibrium example instead takes $\Gamma_c=0.4$ and $\eps=0$; the other rates are unchanged. Each of its forward and reverse channels has the same rate. Time is measured in units of the inverse driven hopping rate. Simultaneous sign reversal of charges and flux preserves the rates even in the driven example: the hopping preference is directional and independent of the charge sign. Consequently the unbounded signed current has zero mean velocity.

The charge rules and working-point rates in Eq.~\eqref{eq:rates} are shared with the stochastic supplement of the related unpublished manuscript by R. Dai, \emph{Dispersion errors from finite bases in compact U(1) lattice gauge calculations} (2026). Earlier related code and data are archived at \url{https://doi.org/10.5281/zenodo.23246514}. Its main results concern complete-integer-flux Hamiltonian dispersion bounds. Its principal stochastic reference uses one reservoir and counts transport-channel charge, whereas the present model uses two endpoint reservoirs, zero restoring strength, and the full central-flux displacement; their cumulant values cannot be interchanged. We treat the common process definitions, standard counting-field and symmetry tools, and earlier cutoff diagnostics as prior or shared material. The periodic construction, matched center-timing and low-degree moment laws, and finite-record identification results in main-text Sections~3--6 are distinct from the dispersion results and stochastic benchmarks of that companion manuscript. 

Let $J(u)$ count signed charge entering through the right reservoir of the unbounded chain. Conservation gives
\begin{equation}\label{eq:chargeendpoint}
 w(u)-w(0)=J(u)+H_{\rm end}(q(u))-H_{\rm end}(q(0)),\qquad H_{\rm end}(q)=-\sum_{i=k}^{L-1}q_i.
\end{equation}
The finite internal state makes $H_{\rm end}$ bounded. We use the backward generator $M(s)$ weighted by a counting field $s$ for the displacement $X_u=w(u)-w(0)$. An allowed bulk channel with increment $d_c$ contributes $r_c e^{sd_c}$ to the transition term while the exit term is unchanged. The cumulant exponent $\theta(s)$ is the analytic principal eigenvalue branch that equals zero at $s=0$, with
\begin{equation}\label{eq:rate}
 K_r=\theta^{(r)}(0),\qquad \D=\tfrac12K_2,\qquad \theta'(0)=0.
\end{equation}
Equation~\eqref{eq:chargeendpoint} gives a diagonal similarity between tilted operators for displacement and reservoir count, so their long-time cumulant rates agree. The finite-time generating functions still include endpoint factors and depend on the initial charge distribution. This difference motivates the common-start measurement.

\subsection{Population moments, timing, and complete paths}\label{sec:observationclass}
For readings $w_{T_1},\ldots,w_{T_q}$, polynomial degree means total degree in these signed coordinates. For example, $(w_{T_2}-w_{T_1})^2$ has degree two and its square degree four. Equality of the expectation of a squared increment does not imply equality of its full distribution or of the sampling fluctuations of its mean. Absolute increments and nonlinear functions of squared increments lie outside a claim restricted to low-degree polynomial expectations. We separately compare the complete center-indicator process, when the protocol uses it, and finally the entire visible path law.

The charge-chain results below allow unknown continuation outside a prescribed bulk region. The periodic construction in main-text Section~3 instead specifies the continuation and its reflecting restriction. Its center-prepared moment theorem is not a uniform result over the charge-chain wall class. The broader obstruction with hidden dimension growing with cutoff is retained in Section~\ref{sec:ident}. The main path-law and entropy analysis in main-text Section~4 stays within the fixed 25-state periodic family.

\subsection{Two operations on the measured time series}\label{sec:protocol}
For a starting region $|w|\le a$, select all starts with both delayed readings available. Use precisely those starts at both delays. Define $C_r(u)$ as the cumulant of the pooled displacement $X_u$ from the selected starting law. For any distribution, $C_2(u)=\Var X_u$ and $C_4(u)=\E[(X_u-\E X_u)^4]-3C_2(u)^2$. The two-delay rates are
\begin{equation}\label{eq:measurement}
 S_r(t,a)=\frac{C_r(2t)-C_r(t)}{t},\qquad \D_{\rm int}=\tfrac12 S_2,\quad K_{4,\rm int}=S_4.
\end{equation}
Both cumulants are formed from pooled displacement distributions for the same joint starting law of charge and flux. Each selected start contributes both delayed readings, including paths that enter the wall region or leave the starting region between readings. The recorded data thus require only three positions per window and preserve the full evolution from each selected start. The next section bounds the effects of residual internal relaxation and wall encounters.

\section{Wall kinetics can reverse an inferred fourth-rate sign}\label{sec:spectrum}
\subsection{The physical sign test and its observation problem}\label{sec:db}
Write $K_4$ for the fourth cumulant rate of the unbounded current. Negative $K_4$ rules out detailed balance of every forward channel with its reverse under the following conditions. Positive $K_4$ alone does not prove equilibrium.
\begin{proposition}[A long-time sign test]\label{prop:db}
Suppose the bulk has stationary internal law $p$, a reverse channel for every channel $(q,q',d_c)$, and individual stationary channel balance
\begin{equation}\label{eq:balance}
 p_qr(q,q',d_c)=p_{q'}r(q',q,-d_c).
\end{equation}
For $A=M(0)$ and $b(q)=\sum_{q',d}r(q,q',d)d$, let $A\chi=-b$ and $p\chi=0$. With $\zeta_c=d_c+\chi(q')-\chi(q)$,
\begin{equation}\label{eq:positive}
 K_4\ge\sum_{q,q',d_c}p_qr(q,q',d_c)\zeta_c^4>0
\end{equation}
if $\D>0$.
\end{proposition}
\begin{proof}
The tilted generator at imaginary field $i\xi$ is Hermitian in $L^2(p)$. Its eigenvalue continuing zero is the largest for small $\xi$. The unit-modulus trial vector $e^{i\xi\chi(q)}$ gives
\begin{equation}\label{eq:rayleigh}
 -\theta(i\xi)\le\sum_{q,q',d_c}p_qr(q,q',d_c)\{1-\cos(\xi\zeta_c)\}.
\end{equation}
The second-order coefficients agree by the Poisson-corrector identity $2\D=\sum p_qr\zeta_c^2$. Comparison of the fourth-order coefficients proves the inequality. At least one positive-weight corrected increment is nonzero when $\D>0$.
\end{proof}

This is a test of the true unbounded rate. To see why exact confined relaxation can misrepresent it, write $x_N,y_N$ for the leading nonconstant rates in the stationary autocovariances of $w$ and $w^2$. The fixed-wall theory gives an effective width $W_N=2N+1+2s_w$, where $s_w$ is the one-wall mass excess. The two-wall stationary calculation in Section~\ref{sec:twowallvariance} gives
\begin{equation}\label{eq:variancewidth}
12\Var_{\mu_N}w=W_N^2+O(1).
\end{equation}
The normalized first odd and even autocovariance coefficients tend to $96/\pi^4$ and $90/\pi^4$, respectively. These are normalized spectral weights, not unnormalized covariance amplitudes.

\subsection{Static width does not determine the dynamic wall correction}\label{sec:wall}
For a fixed wall rule, matching bulk standing waves to a decaying wall correction gives a frequency-dependent reflection position $\eta_w(\xi^2)=\eta_{w,0}+\eta_{w,2}\xi^2+O(\xi^4)$, with $\eta_{w,0}=-1/2-s_w$. The low decay rates obey
\begin{equation}\label{eq:wallbulk}
\lambda_m(N)=\frac{\D z^2}{W_N^2}-\frac{K_4z^4}{24W_N^4}
+\frac{4\D\eta_{w,2}z^4}{W_N^5}
+\frac{K_6z^6}{720W_N^6}+O(W_N^{-7}),\quad z=m\pi.
\end{equation}
The bulk fourth cumulant and the kinetic wall correction have the same fourth-power dependence on mode index. Their inverse-width powers differ by one. Section~\ref{sec:spectraldetails} derives the expansion, its compatibility condition, and the two-cutoff reconstruction.

In the equilibrium charge chain, multiplying both directions of selected wall edges by positive factors preserves detailed balance and every stationary probability. The free dynamics are unchanged. For the four-site example the sum of the charge-shape spans is 146, giving $W_N=2N+1-146/81$ independently of these factors. The coefficient $\eta_{w,2}$ nevertheless changes. Here $Q_+$ is the backward generator of the upper-wall half-space in the inward coordinate. If $F$ solves the one-wall Poisson equation $Q_+F=\D\one$, and $C_{uv}$ are the undirected wall conductances, then along a smooth multiplier family $c$,
\begin{equation}\label{eq:wallvariation}
\D\frac{d\eta_{w,2}}{dc}
=\sum_{\{u,v\}}\frac{dC_{uv}}{dc}(F_v-F_u)^2.
\end{equation}
At least one term is nonzero for modifications incident to a flat extreme state. Thus neither the stationary distribution nor the static width calibrates the dynamic contribution.

For the fixed reversible control, multiply both directions of every edge incident to an extreme-height state by $c$; numerical coefficients at $c=0.1,1,10$ are $-2.86853,-0.04818,+0.26051$, while the free fourth rate remains $+0.01504436$. At $c=0.1$, the exact leading-rate reconstruction from cutoffs 10,20 and 20,40 gives $-0.13322$ and $-0.00998$. The wrong sign is therefore present before finite-record fitting errors are introduced.

\begin{proposition}[No uniform protection against slow reversible walls]\label{prop:slow}
For every sufficiently large cutoff $N$ in the four-site equilibrium example, a positive wall multiplier common to cutoffs $N$ and $2N$ makes the exact two-cutoff spectral estimate $\widehat K_4$ negative although the true free $K_4$ is positive. All stationary probabilities are preserved. The multiplier may depend on the cutoff pair.
\end{proposition}
\begin{proof}[Proof outline]
Slow the crossings between the outermost central-height layer and its neighbor by a multiplier of order $N^{-2}$. Each extreme layer develops a slow constant mode, while its other modes remain fast. A resolvent comparison in each parity sector yields
\[
N^2(x_N,y_N,x_{2N},y_{2N})
\longrightarrow(\beta,2\beta,\beta/4,\beta),\qquad\beta=\D\pi^2/4.
\]
The added even mode has nonzero projection on $w^2$. Substitution into the reconstruction in Supplemental Eq.~\eqref{eq:coarse} makes its fourth-rate estimate negative. The full projection, visibility and residual estimates are preserved in Section~\ref{sec:slow}.
\end{proof}
For each fixed positive wall multiplier the fixed-wall asymptotics remain valid. The proposition excludes uniform sign protection over wall rules with no common positive lower bound. It motivates using interior displacements whose wall-entry probability can be controlled directly.

\section{A general interior-start error theorem}\label{sec:theory}
For a translation-invariant bulk, write the internal state as $q$ in a fixed finite irreducible chain. Assume bounded jumps and zero mean velocity. The confined process agrees with the unbounded process at all outgoing transitions from $|w|<N-\ell$, including entry to the bordering layer. In the charge chain $\ell=k$ suffices for ordinary reflection, and $\ell=k+1$ suffices for modifications incident to an extreme height. Beyond the agreement region allow any Markov rule that keeps $|w|\le N$. For starts with $|w|\le a<N-\ell$, let $d=N-\ell-a$ be their minimum distance to the uncertain region.

\begin{theorem}[Interior-start cumulant rates]\label{thm:interior}
Fix the bulk rates and internal chain. If $d\ge\eta N$, $0<\eta<1$, and $0<c_1\le t/d\le c_2<\infty$, then constants $C,c>0$ independent of the joint initial law and the boundary rates satisfy
\begin{equation}\label{eq:expbound}
 |S_2(t,a)-2\D|+|S_4(t,a)-K_4|\le Ce^{-cd}.
\end{equation}
The assertion holds for a fixed finite irreducible internal-state Markov additive bulk with bounded jumps and zero mean velocity. The two targets are derivatives of its unbounded displacement exponent; in the charge chain they equal the reservoir cumulant rates by Eq.~\eqref{eq:chargeendpoint}.
\end{theorem}
\begin{proof}
Let $\nu$ denote the marginal internal starting law. For the unbounded process,
\begin{equation}\label{eq:tilted}
 Z_\nu(s,u)=\nu e^{uM(s)}\one=e^{u\theta(s)}\{A_\nu(s)+O(e^{-\gamma_{\rm gap}u})\},\qquad A_\nu(s)=\nu\Pi(s)\one,
\end{equation}
where $\Pi(s)$ projects onto the eigenvalue continuing zero. The finite internal gap separates this eigenvalue on a complex disk around $s=0$. On a smaller disk the remaining spectrum of $M(s)-\theta(s)I$ is separated to the left of the imaginary axis, and $A_\nu(0)=1$. Compactness of the simplex of starting laws gives a uniform disk on which the logarithm of the factor in braces is defined for sufficiently large $u$. Cauchy's differentiation formula then yields, for each fixed cumulant order,
\begin{equation}\label{eq:offset}
 C_r^{\rm free}(u)=uK_r+\left.\partial_s^r\log A_\nu(s)\right|_{s=0}+O(e^{-\gamma_{\rm gap}u}).
\end{equation}
The constant term cancels exactly in Eq.~\eqref{eq:measurement} because the two delays use the same starting law. Internal transients produce an exponentially small residual, rather than an additional constant divided by $t$.

Couple the free and confined processes until first entry into the wall region. The displacement must reach magnitude at least $d$ for entry by time $2t$. For real $s$, let $v_s$ be a positive right Perron eigenvector of $M(s)$. The exponential martingale
\begin{equation}\label{eq:martingale}
 e^{sX_u-u\theta(s)}\frac{v_s(q_u)}{v_s(q_0)}
\end{equation}
allows stopping at first entry or $2t$ \cite{S-neri}. Convexity and zero drift imply $\theta(s)\ge0$. Using both signs, the entry probability is at most
\begin{equation}\label{eq:entry}
 p_{\rm hit}=\min\left\{1,\sum_{\sigma=\pm1}\frac{\max v_{\sigma s}}{\min v_{\sigma s}}e^{2t\theta(\sigma s)-sd}\right\},\qquad s>0.
\end{equation}
Because $\theta(\pm s)=O(s^2)$ and $t/d\le c_2$, a fixed sufficiently small $s$ makes this exponentially small in $d$.

For $u=t,2t$ and $1\le j\le4$, the free moments satisfy $\E|X_u/\sqrt{t}|^{2j}\le B_j$ uniformly for $t\ge1$. To see this, expand the raw moments in cumulants through order eight using Eq.~\eqref{eq:offset}; the first cumulant stays bounded because the mean velocity is zero. On entry, the confined displacement has magnitude at most $N+a$. On paths not entering, the coupled displacements coincide. Hence the difference of the two normalized moments of order $j$ is bounded by
\begin{equation}\label{eq:coupling}
 \left(\frac{N+a}{\sqrt t}\right)^j p_{\rm hit}+\sqrt{B_jp_{\rm hit}}.
\end{equation}
Cumulants are polynomials in the normalized moments. The moment differences tend to zero exponentially and the normalized moments stay bounded. Restoring the displacement scale and dividing by $t$ costs a factor $t^{r/2-1}$ for order $r$. Since $N$ and $t$ are at most constant multiples of $d$, every polynomial factor is absorbed into an exponential with a possibly smaller exponent. Together with Eq.~\eqref{eq:offset}, this gives Eq.~\eqref{eq:expbound}.
\end{proof}

The two time scales in the theorem play different roles. Internal relaxation is governed by the gap of the fixed charge generator, while the probability of reaching a distant wall is bounded through the displacement exponent. Taking a delay proportional to the distance from the wall makes the internal relaxation term small while remaining well below the diffusive time scale $N^2$.

\section{Finite-cutoff mechanism discrimination}\label{sec:finite}
The asymptotic theorem identifies the correct scale. For a specified box and specified candidate bulk rates, we now determine a finite-cutoff interval that is valid uniformly over allowed wall rates. Impose simultaneous charge and flux sign reversal, $(w,q)\mapsto(-w,-q)$, as a symmetry of the joint starting distribution and the full dynamics. The ensemble displacement means then vanish, although conditional means for individual starting states can differ from zero.

For each possible start $i=(w_i,q_i)$, construct a generator $G$ that follows the prescribed bulk dynamics until entry into the uncertain region and sends every such entry to an absorbing state. At time $u$, let $p_i(u)$ be the absorbed probability and $m_{ji}(u)$ the unconditioned moment of order $j$ on the paths that have not entered, i.e. with zero contribution from absorption. For $j=2,4$ the full confined moment lies in
\begin{equation}\label{eq:momentinterval}
 \big[m_{ji}(u),\;m_{ji}(u)+(N+|w_i|)^j p_i(u)\big].
\end{equation}
This construction bounds every continuation after entry without specifying the wall generator. The absorbed generator is a device for enclosing the unconditioned measured moments, including the contributions of trajectories after entry.

For an initial distribution with weights $\rho_i$, write $m_{2i}^{(1)},m_{4i}^{(1)}$ for the true second and fourth moments at $t$ and $m_{2i}^{(2)},m_{4i}^{(2)}$ at $2t$. Since the mixture means vanish, direct expansion gives
\begin{align}\label{eq:pairbound}
 tS_4&=\sum_{i,j}\rho_i\rho_j\Bigg[\frac{m_{4i}^{(2)}+m_{4j}^{(2)}-m_{4i}^{(1)}-m_{4j}^{(1)}}{2}\notag\\
 &\hspace{38mm}-3\big(m_{2i}^{(2)}m_{2j}^{(2)}-m_{2i}^{(1)}m_{2j}^{(1)}\big)\Bigg].
\end{align}
The product terms contain only nonnegative factors. Each bracket therefore has explicit lower and upper bounds obtained by selecting the appropriate moment endpoints of Eq.~\eqref{eq:momentinterval}. Taking the minimum of the lower bounds and the maximum of the upper bounds over all state pairs encloses every allowed mixture. The weights $\rho_i\rho_j$ sum to one. Conjugate starts have the same even moments, so only one member of each sign-reversed pair is needed. This procedure retains the squared variance of the mixture and does not interchange a mixture of cumulants with the cumulant of a mixture.

\subsection{Unknown wall rates and equal unbounded diffusivity}
For $N=20$, all rates out of $|w|\le16$ are held at their bulk values, including exits from this range. Outside this range the wall rules may vary arbitrarily subject to confinement and sign reversal. The integer moment propagation described in Section~\ref{app:integer} gives Table~\ref{tab:intervals}. All reported bounds are rounded outwards.
\begin{table}[htbp]
\centering\small
\caption{Rigorous ensemble slope bounds at $N=20$ for specified bulk rates with unknown symmetric wall kinetics and joint symmetric starting distributions.}\label{tab:intervals}
\begin{tabular}{lcccl}
\toprule
Bulk & Delays & Radius $a$ & Interval for $S_4$ & Free sign\\\midrule
Driven & 10,20 & 6 & $[-0.047246,-0.002832]$ & $-$\\
Equilibrium & 10,20 & 6 & $[+0.007844,+0.016047]$ & $+$\\
Driven & 20,40 & 3 & $[-0.022330,-0.011025]$ & $-$\\
Equilibrium & 20,40 & 3 & $[+0.014936,+0.015456]$ & $+$\\
Rate-scaled equilibrium & 10,20 & 6 & $[+0.017336,+0.028395]$ & $+$\\\bottomrule
\end{tabular}
\end{table}
Among the tested integer radii 0 through 8, 6 and 3 are the largest common radii for which this bound resolves both unscaled bulk signs at the respective delays. At $t=10$, $a=7$ the driven upper bound is about $+0.02922$, so the bound no longer resolves its sign. At this radius the larger worst-case wall contribution makes the interval cross zero; radius 6 gives the common sign guarantee at these delays.

For the sharper comparison, uniformly scale every equilibrium rate by the exact rational ratio $r_{\rm sc} = \D_{\rm driven}/\D_{\rm eq}$, whose rounded value is $1.3189168629$. Multiplying a generator by $r_{\rm sc}$ scales every long-time cumulant rate by the same factor. The two candidates now have exactly the same diffusivity, approximately $0.07348018$, but fourth rates $-0.01844973$ and $+0.01984226$. At the common radius and delays,
\begin{equation}\label{eq:matched}
 \begin{aligned}
 -0.047246&\le S_4\le-0.002832 &&\text{(driven)},\\
 +0.017336&\le S_4\le+0.028395 &&\text{(rate-scaled equilibrium)}.
 \end{aligned}
\end{equation}
The two intervals have a strictly positive separation of at least $0.020168$ using the displayed rounded endpoints. The candidate generators enter the design calculation; the recorded observable used in the estimation is only the central flux. Unknown preparations and wall rates within the stated class cannot close the ensemble separation.

\subsection{Why one central start and one delay can fail}\label{sec:prep}
Consider the strongest spatial restriction, $w_0=0$, and prepare a charge pattern or its sign reversal with equal probabilities. For the driven bulk take $q=(0,0,1,1)$; for the unscaled equilibrium bulk take $q=(1,1,-1,-1)$. Applying Eq.~\eqref{eq:momentinterval} gives the intervals in Table~\ref{tab:preparation}. These configurations were identified by enumeration of charge pairs. The two single-delay intervals have the wrong signs even though the initial flux is at the center.
\begin{table}[htbp]
\centering\small
\caption{Hidden initial charges affect the finite-time fourth cumulant even at $w_0=0$. All intervals refer to exact ensemble values, with the time measured in the common units of the corresponding example.}\label{tab:preparation}
\begin{tabular}{lcc}
\toprule
Bulk & $C_4(20)/20$ & $[C_4(20)-C_4(10)]/10$\\\midrule
Driven & $[0.004491,0.004492]$ & $[-0.006716,-0.006715]$\\
Equilibrium & $[-0.089515,-0.089514]$ & $[0.010260,0.010261]$\\\bottomrule
\end{tabular}
\end{table}
Even after matching the diffusivities, the rate-scaled equilibrium initial charge pattern $q=\pm(1,1,-1,-1)$ at zero flux gives $C_4(20)/20\in[-0.084712,-0.084711]$. The positive two-delay interval in Eq.~\eqref{eq:matched} covers this initial distribution. Spatial selection controls encounters with the boundary; the common-start difference cancels the constant internal-state contribution.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{interior_figure.pdf}
\caption{The original charge-chain recovery experiment at $N=20$. (a) Exact driven two-delay slopes for stationary starts with $|w_0|\le8$ and for zero-height preparations. (b) Rigorous fourth-rate intervals for the driven and rate-scaled equilibrium generators at matched free diffusivity, with unknown symmetric wall kinetics. Radius 6 resolves both signs. (c) On the same 128 long unscaled driven records at radius 6, all-start or all-position selection gives no correct negative sign, whereas start-only selection gives 127 correct single-delay and 125 correct two-delay signs. This figure illustrates recovery and selection effects; the post hoc second-moment classification benchmark is reported separately in Section~\ref{sec:second}.}\label{fig:main}
\end{figure}

\section{What the general sampling bound does and does not certify}\label{sec:sample}
Let the observation grid have spacing $\Delta$, with $t/\Delta$ an integer. Starts are selected from information available at their starting time, and completed windows are kept in start order. Windows may overlap.
\begin{corollary}[General sampling error]\label{cor:sampling}
Under Theorem~\ref{thm:interior}, put $B=2t/\Delta$. For $m_0\ge1$, $0<\delta<1$ and $e\le1$, with probability at least $1-\delta$, simultaneously over all initial record segments with at least $m_0$ completed windows,
\begin{equation}\label{eq:stat}
\begin{aligned}
|\widehat S_2-2\D|&\le C(e^{-cd}+e),\\
|\widehat S_4-K_4|&\le C(e^{-cd}+te),\qquad
e=\sqrt{\frac{128BB_*}{m_0\delta}}.
\end{aligned}
\end{equation}
Here $B_*$ bounds all conditional moments of orders 2,4,6 and 8 of $X_u/\sqrt t$, for $u=t,2t$, uniformly over eligible starts. For starts separated by at least $2t$, take $B=1$.
\end{corollary}
The proof in Section~\ref{sec:samplingproof} subtracts the conditional expectation of each moment at its start, partitions overlapping windows into nonoverlapping residue classes, and applies martingale maximal bounds. The starting law is an empirical random mixture shared by both delays, so the systematic theorem applies pointwise to that law. No independence of overlapping windows is assumed.

The fourth-order sampling term contains $t$ because the fourth raw moment grows as $t^2$ while the fourth cumulant grows as $t$. For a sign-symmetric model, mirror each observed displacement with its negative. A sufficient deviation allowance for this symmetrized slope is
\begin{equation}\label{eq:generalallowance}
E_{\rm samp}=2te(1+6\sqrt{B_*}+3e).
\end{equation}
The general bound is too conservative to certify the fourth-rate signs from the original long records. Section~\ref{sec:samplingproof} gives the numerical example, and Section~\ref{sec:secondproof} checks the attainable start count without choosing an illustrative moment bound.

The empirical centered-estimator results and this symmetrized sufficient bound are therefore reported separately. The targeted second-order guarantee below and the new periodic-model fourth-order guarantee are independently proved; neither is inferred from this unsuccessful numerical sign certificate.

\section{A second moment already separates the charge-chain candidates}\label{sec:second}
The equal-diffusivity pair of Eq.~\eqref{eq:matched} demonstrates robust fourth-rate recovery, but does not require a fourth-order population observable for mechanism identification. On the same three readings define
\begin{equation}\label{eq:rearU}
U=(w_{20}-w_{10})^2.
\end{equation}
This rear-increment square includes a cross moment between the later readings. It differs from subtracting the two displacement variances referenced to $w_0$. Equal long-time diffusivities constrain the asymptotic variance slopes, not every finite-time second moment.

\subsection{Uniform population separation with unknown wall dynamics}
Keep the same cutoff $N=20$, start selection $|w_0|\le6$, and prescribed outgoing bulk rates throughout $|w|\le16$. After first entry outside this region, allow any dynamics that keeps $|w|\le20$. Two successive killed semigroups of duration 10 give the following outward-rounded enclosures:
\begin{equation}\label{eq:secondinterval}
\begin{aligned}
1.881915&\le\E_DU\le1.894688,\\
1.948409&\le\E_EU\le1.951965.
\end{aligned}
\end{equation}
The calculation encloses all $13\times81=1053$ individual eligible starting states before taking extrema. Thus it covers arbitrary mixtures and does not require initial sign symmetry or symmetric wall rates. No future-position filtering is applied. The threshold 1.92 separates the two population intervals. Section~\ref{sec:secondproof} gives the exact propagation and the fourth-moment bounds used for statistical control.

\subsection{A disclosed post hoc comparison}\label{sec:sim}
The statistic in Eq.~\eqref{eq:rearU} was identified after examining the original fourth-order study. Its threshold comes from the theoretical enclosures and was fixed before replaying the original seeds; it is not an independently prospective comparison. Short prefixes are part of their full records. Section~\ref{sec:secondproof} reports the replay of the archived rows and the deterministic check.

\begin{table}[htbp]
\centering\small
\caption{Post hoc classification on the original equal-diffusivity records. Each candidate has 128 stationary trajectories. Short prefixes contain 65536 samples and full records 2621401, at spacing 10. All eligible starts are used in this empirical comparison, including overlapping windows.}\label{tab:secondcomparison}
\begin{tabular}{lrrrr}
\toprule
Statistic and decision & Driven short & Equilibrium short & All short & All full\\\midrule
Rear square, threshold 1.92 &120/128&123/128&243/256&256/256\\
Two-delay fourth-rate sign &84/128&89/128&173/256&256/256\\
Single-delay fourth-rate sign &91/128&97/128&188/256&256/256\\\bottomrule
\end{tabular}
\end{table}

The second-moment rule obtains 94.9\% correct short-record classifications, compared with 67.6\% and 73.4\% for the two fourth-rate sign rules. It identifies a specified candidate and thereby its precomputed free statistics; it does not estimate an unknown fourth cumulant rate. The fourth-rate sign also has a physical interpretation through Proposition~\ref{prop:db} that a model-specific second-moment threshold does not share.

The two-delay subtraction trades initial-state bias for additional sampling variation. The full-record sample standard deviations of the fourth-rate estimators, using divisor 127, are
\begin{center}\small
\begin{tabular}{lrrrr}\toprule
&\multicolumn{2}{c}{Sample standard deviation}&\multicolumn{2}{c}{Sample variance}\\
Candidate & Two delays & Single delay & Two delays & Single delay\\\midrule
Driven &0.004736&0.002607&$2.2433\times10^{-5}$&$6.7940\times10^{-6}$\\
Scaled equilibrium, slow walls &0.006860&0.003656&$4.7059\times10^{-5}$&$1.3367\times10^{-5}$\\\bottomrule
\end{tabular}
\end{center}
These variances support the comparison directly; median absolute errors alone would not establish it. Section~\ref{sec:legacy-numerics} retains the original controls, all-start and future-selection failures, and coarse-readout comparisons.

\subsection{A finite-sample guarantee with an abstention rule}
Take the first 300000 eligible nonoverlapping windows in time order, permitting the endpoint of one window to start the next. If they do not occur, abstain. At each accepted start, conditional on the complete past, the mean of $U$ lies at least $b=0.025$ from the wrong side of the threshold, $0\le U\le1600$, and its conditional variance is at most 16. The resulting bounded martingale differences satisfy the Bernstein exponential bound. Under either candidate,
\begin{equation}\label{eq:secondcertificate}
\begin{aligned}
&\Pr(\text{300000 windows occur and the decision is wrong})\\
&\qquad\le\exp\!\left[-\frac{300000b^2}{2(16+1600b/3)}\right]
=e^{-1125/352}<0.041.
\end{aligned}
\end{equation}
This is a joint probability, not an error probability conditional on sufficient windows. It contains no lower bound on the chance of obtaining 300000 windows by a fixed deadline. All 256 original long records supply enough windows and are correctly classified by this rule; the short prefixes do not supply enough. The 243/256 short-record result in Table~\ref{tab:secondcomparison} uses all overlapping eligible starts and is not covered by Eq.~\eqref{eq:secondcertificate}.

For this pair, the second moment should be the first identification benchmark. The next example addresses the distinct question left open by this success: can an actual transport pair have matched finite-time low-degree observations, rather than merely matched free diffusion?

\section{Visible spectral weights and the two-wall stationary variance}\label{sec:twowallvariance}
\subsection{Which rates are visible?}
Let \(Q_N\) be the backward generator, and write \(\lambda_m(N)\) for the decay eigenvalue of \(-Q_N\) with \(N^2\lambda_m(N)\to \mathcal D(m\pi/2)^2\). For fixed \(m\), a symmetric contour about this simple limiting eigenvalue contains one eigenvalue for large \(N\) by Section~A1.5. Reality follows from conjugation of the spectrum. The sector bound of Section~A1.5 excludes other eigenvalues of smaller real part escaping these contours at large imaginary part. Denote the corresponding spectral projection by \(\mathcal P_{m,N}\). For a centered observable \(f\), the coefficient of \(\exp[-\lambda_m(N)t]\) in its normalized stationary correlation is
\[
 A_{m,N}(f)=\frac{\langle f,\mathcal P_{m,N}f\rangle_{\mu_N}}
                  {\langle f,f\rangle_{\mu_N}} .
\]
This expression uses both left and right eigenvectors when the dynamics is irreversible.

In Section~A1.5, norm convergence of the compressed resolvent and the within-layer projection estimate transfer the contour projections as well as their ranks. The projections on the full space are uniformly bounded. For functions of \(w/N\) converging to continuous profiles, the limiting projections for \(m\ge1\) in \(L^2([-1,1],dx/2)\) are onto \(F_m(x)=\cos[m\pi(x-1)/2]\). Charge conjugation commutes with the generator. Each simple mode thus has a definite parity, which for large \(N\) agrees with the parity \((-1)^m\) of its nonzero limiting projection. The odd observable \(w/N\) and the centered even observable \(w^2/N^2-\mu_N(w^2/N^2)\) converge to \(x\) and \(x^2-1/3\). Their squared norms tend to \(1/3\) and \(4/45\). The two inner products with the unnormalized first odd and even profiles are \(4/\pi^2\) and \(+2/\pi^2\). Since \(\|F_m\|^2=1/2\) for \(m>0\), the normalized coefficients tend to \(96/\pi^4\) and \(90/\pi^4\). This identifies \(x_N=\lambda_1(N)\), \(y_N=\lambda_2(N)\) and allows faster modes at finite lags.

\subsection{The stationary variance measures the effective width}
Let \(p\) be the stationary row of the charge chain and \(\pi_j\) the one-wall measure at inward distance \(j\), normalized by \(\pi_j\to p\). Set \(\delta_j=\pi_j-p\), padding forbidden charges by zeros. Section~A2 gives \(\delta_j=O(\rho^j)\) for some \(\rho<1\). On the allowed states add the two boundary corrections to the bulk measure,
\[
 \nu_N(q,w)=p(q)+\delta_{N-w}(q)+\delta_{N+w}(-q).
\]
In homogeneous layers each term satisfies stationary balance. On a fixed band at either wall the only defect comes from the exponentially small correction from the other wall, including any omitted states. Hence \(\nu_N Q_N\) is exponentially small in total variation. Summing first over charges and then over layers gives
\[
 \nu_N\mathbf1=2N+1+2s_{\rm w}+O(e^{-bN})=W_N+O(e^{-bN})
\]
for some \(b>0\). Here and below the exponent can decrease to absorb polynomial factors. This approximation also controls moments. Indeed the inverse of \(-Q_N\) on the centered subspace has norm \(O(N^2)\) in \(L^2(\mu_N)\). To see this, restrict the resolvent of Section~A1.5 to the complement of the stationary projection. The rescaled resolvent at zero is uniformly bounded there by the same contour argument, or by factoring through the resolvent at a fixed \(z>0\) and inverting \(I-z(z-N^2 Q_N)^{-1}\) on that complement. By Eq.~(A1) converting a row residual to a density costs at most \(O(\sqrt N)\). Thus \(\nu_N/(\nu_N\mathbf1)\) and \(\mu_N\) differ by an exponentially small amount in total variation.

Charge conjugation centers \(w\). Each wall contributes \(N^2s_{\rm w}+O(N)\) to the unnormalized second moment because \(\sum j^2|\delta_j\mathbf1|<\infty\). It follows that
\[
 V_N=\frac{N(N+1)(2N+1)/3+2N^2s_{\rm w}+O(N)}{W_N}
     =\frac{W_N^2}{12}+O(1).
\]
Combining this with the leading odd-rate expansion gives $12V_Nx_N/\pi^2=\mathcal D+O(N^{-2})$, the stationary-variance estimator order used in Section~\ref{sec:coarse}. The calculation uses the mass of the true stationary boundary layer. Simply counting the charge states allowed there would in general miss its stationary weights.

\section{Dynamic wall corrections and reversible sign reversal}\label{sec:spectraldetails}
The compact physical statement is in Section~\ref{sec:spectrum}. The complete fixed-wall expansion and cutoff-dependent counterexample are preserved here.
\subsection{Spectral reconstruction for a fixed wall rule}\label{sec:coarse}
Write $x_N,y_N$ for the leading nonconstant decay rates in the stationary autocovariances of $w$ and $w^2$, and let $\mu_N$ be the stationary probability of the confined chain. Supplemental Theorem S1 for the unmodified reflecting chain at fixed length and rates gives
\begin{equation}\label{eq:oldgap}
 N^2\lambda_m(N)\longrightarrow \D(m\pi/2)^2,
\end{equation}
with algebraic multiplicity on contours avoiding the limiting spectrum. The first odd and even modes are simple, real and have nonzero limiting autocovariance coefficients $96/\pi^4$ and $90/\pi^4$. They are $x_N=\lambda_1$, $y_N=\lambda_2$ for sufficiently large $N$ with a fixed wall rule. The static wall mass excess $s_w$ defines effective width $W_N=2N+1+2s_w$. Supplemental Theorem S2 and the stationary boundary-layer calculation give $12\Var_{\mu_N} w=W_N^2+O(1)$.

For a real wavenumber $\xi$, let the inward bulk eigenvector be $\phi(i\xi)$, normalized to stationary mean one. Define a standing wave at inward distance $j$ from the upper wall with reflection location $\eta_w$,
\begin{equation}\label{eq:standing}
 \mathcal C_j(\xi,\eta_w)=\tfrac12\left[e^{i\xi(j-\eta_w)}\phi(i\xi)+e^{-i\xi(j-\eta_w)}\phi(-i\xi)\right].
\end{equation}
Seek the corrected wave $\mathcal C+\omega_\xi\mathcal U$ where $\omega_\xi=\xi^2$ and $\mathcal U$ decays in the inward coordinate. Let $Q_+$ be the upper-wall generator and $\lambda_{\rm bulk}(\xi)=-\theta(i\xi)$. The wall equation is
\begin{equation}\label{eq:wall}
 \omega_\xi^{-1}(Q_++\lambda_{\rm bulk})\mathcal C+(Q_++\lambda_{\rm bulk})\mathcal U=0.
\end{equation}
Before division by $\omega_\xi$, the residual $(Q_++\lambda_{\rm bulk})\mathcal C$ has finite support and is even and analytic with zero constant term. Its divided form therefore extends analytically to zero. The invertibility of the wall-matching linearization on the exponentially weighted space follows from the range and compatibility argument in Section~A2. At zero frequency $\eta_{w,0}=-1/2-s_w$. The implicit function theorem then gives
\begin{equation}\label{eq:wallanalytic}
 \eta_w(\omega_\xi)=\eta_{w,0}+\eta_{w,2}\omega_\xi+O(\omega_\xi^2),\qquad\mathcal U(\omega_\xi)=\mathcal U_0+\omega_\xi\mathcal U_1+O(\omega_\xi^2).
\end{equation}
Writing $U_j$ for the order-$j$ Taylor coefficient of $e^{s(n-\eta_{w,0})}\phi(s)$ at inward coordinate $n$, let $H_4=Q_+U_4-\D U_2-(K_4/24)\one$. The fourth-order compatibility condition reads
\begin{equation}\label{eq:compat}
 \eta_{w,2}=-\frac{\pi_+(H_4+\D\mathcal U_0)}{\D},
\end{equation}
where $\pi_+$ is the one-wall measure, normalized to one unit of mass per bulk layer. The bulk combination $H_4$ vanishes away from the wall, and the decaying correction makes the sum finite. This is the kinetic, rather than static, contribution to the reflection position.

Matching the two corrected standing waves gives $2\xi[N-\eta_w(\xi^2)]=m\pi=z$. The trial wave has an exponentially small residual because each local defect is canceled by its correction and the opposite-wall correction decays exponentially. The isolated-mode projection from Eq.~\eqref{eq:oldgap} has a nonzero limiting norm on this trial wave; the residual thus controls the actual low eigenvalue, including for the driven non-self-adjoint generator. Expanding the root, $\xi=z/W_N+2\eta_{w,2} z^3/W_N^4+O(W_N^{-6})$, and using the even bulk exponent gives
\begin{equation}\label{eq:dispersion}
 \lambda_m(N)=\frac{\D z^2}{W_N^2}-\frac{K_4 z^4}{24W_N^4}+\frac{4\D\eta_{w,2} z^4}{W_N^5}+\frac{K_6 z^6}{720W_N^6}+O(W_N^{-7}).
\end{equation}
The fourth cumulant and the dynamic reflection term share the fourth power of the mode index. Their powers in the inverse width differ by one.

For each cutoff, use the scalar combinations
\begin{equation}\label{eq:scalars}
 A_N=\frac{16x_N-y_N}{12},\quad \mathcal T_N=\frac{\pi}{\sqrt{A_N}},\quad R_N=-\frac{2(y_N-4x_N)}{x_N^2}.
\end{equation}
The variance-width estimate is $\widehat\D_{\rm var}=12\Var_{\mu_N}w\,x_N/\pi^2$. For two cutoffs with the same bulk and fixed wall rule set
\begin{equation}\label{eq:coarse}
 \widehat\D=\left(\frac{2N}{\mathcal T_{2N}-\mathcal T_N}\right)^2,\qquad\widehat c_0=\mathcal T_N\sqrt{\widehat\D}-2N,\qquad \widehat K_4=\widehat\D^{\,2}(2R_{2N}-R_N).
\end{equation}
Substituting Eq.~\eqref{eq:dispersion} shows that $A_N=\D\pi^2/W_N^2-K_6\pi^6/(180W_N^6)+O(W_N^{-7})$ and $R_N=K_4/\D^2-96\eta_{w,2}/(\D W_N)+O(W_N^{-2})$. Thus $\mathcal T_N=W_N/\sqrt\D+O(N^{-3})$, and
\begin{equation}\label{eq:orders}
 \widehat\D_{\rm var}-\D=O(N^{-2}),\quad\widehat\D-\D=O(N^{-4}),\quad\widehat c_0-c_0=O(N^{-3}),\quad\widehat K_4-K_4=O(N^{-2}),
\end{equation}
where $c_0=1+2s_w$. For the equilibrium control these orders also hold for the fixed positive reversible wall modifications of Section~\ref{sec:wall}. The constants may depend on the fixed wall rule. All orders concern the true leading decay rates at fixed microscopic rates and fixed wall rule. In particular, a finite-lag fit to a correlation can still contain faster modes.

The four-rate subtraction amplifies independent errors. If each rate has relative error at most $\epsilon$, the worst first-order relative coefficient for $\widehat\D$ tends to 5. For $R=8/x-2y/x^2$, the absolute derivative sum is $(6y-8x)/x^2\sim16/x$; using $x_N\sim\D\pi^2/(4N^2)$ and the two cutoffs gives the absolute first-order error coefficient $576N^2/(\D\pi^2)$ for $2R_{2N}-R_N$. The relative rate precision needed to preserve a nonzero fourth-rate sign therefore satisfies
\begin{equation}\label{eq:precision}
 \epsilon_*(N)\sim\frac{\pi^2|K_4|}{576\D N^2}.
\end{equation}
This is the precision threshold for the finite-cutoff reconstruction under the fixed wall rule.

\subsection{Changing wall kinetics while keeping the stationary law}\label{sec:wall-detail}
In the equilibrium chain multiply the rates in both directions of selected edges by positive factors, using a symmetric rule at the two walls and a fixed number of affected layers. Reversibility and the uniform stationary weights are preserved. The unbounded current statistics are unchanged because only boundary transitions are modified. The static width is also unchanged: for a charge shape of span $R_{\rm span}=\max_j y_j-\min_j y_j$, the number of translations is $(2N+1-R_{\rm span})_+$. Summing over all 81 shapes gives 146 for the sum of spans, so $W_N=2N+1-146/81$ at large cutoff, independently of the positive multipliers.

The dynamic reflection coefficient $\eta_{w,2}$ need not be constant. Put $F=U_2-\mathcal U_0$, so $Q_+F=\D\one$, and write $C_{uv}=\pi_+(u)(Q_+)_{uv}$ for the undirected wall conductances. If another wall rule (primed) has the same measure, the variation identity is
\begin{equation}\label{eq:variation}
 \D(\eta'_{w,2}-\eta_{w,2})=\sum_{\{u,v\}}(C'_{uv}-C_{uv})(F'_v-F'_u)(F_v-F_u).
\end{equation}
Indeed the generator difference $\delta Q=Q'_+-Q_+$ has finite support and preserves $\pi_+$. Equation~\eqref{eq:compat} gives $\eta'_{w,2}-\eta_{w,2}=\pi_+(F'-F)$, with $F'-F$ decaying exponentially. Pairing $Q_+F=\D\one$ with that difference, using self-adjointness and $Q_+(F'-F)=-\delta QF'$, and summing over unordered edges gives Eq.~\eqref{eq:variation}. Along a smooth family of multipliers $c$ this yields
\begin{equation}\label{eq:variationderiv}
 \D\frac{d\eta_{w,2}}{dc}=\sum_{\{u,v\}}\frac{dC_{uv}}{dc}(F_v-F_u)^2.
\end{equation}
For modifications of edges incident to a completely flat extreme state, at least one difference is nonzero since $Q_+F=\D\one$. Increasing the common conductance multiplier increases the fifth-order term of Eq.~\eqref{eq:dispersion} without changing the static width or true unbounded fourth rate. The equilibrium probabilities and static width therefore provide no calibration of the dynamic wall contribution to the fourth-power mode dependence.

\subsection{No common cutoff protects the sign against arbitrarily slow walls}\label{sec:slow}
\begin{proof}[Proof of Proposition~\ref{prop:slow}]
In each box of cutoff $M=N$ or $2N$, multiply both directions of the central-coordinate crossings between $|w|=M$ and $|w|=M-1$. The extreme layer contains 25 charge states, all of which allow an inward central step. The two neighboring heights coincide in 13 states and differ in 12 states, giving the mean inward rate $\bar r=(13\cdot0.4+12)/25=86/125$. Write $\beta_{\rm spec}=\D\pi^2/4$, choose $\lambda_{\rm wall}=2\beta_{\rm spec}$, and set the multiplier to $c_N=\lambda_{\rm wall} /(\bar r N^2)$ in both boxes.

With those crossings cut, let $H_0$ be the negative backward generator scaled by $N^2$. The middle component satisfies $|w|\le M-1$ with the other fluxes bounded by $M$. It has uniform stationary law and the same limiting reflected diffusion spectrum $j^2 \beta_{\rm spec}(N/M)^2$, since the modification is confined to a fixed number of boundary layers; the boundary paths and recovery sequences of the forward gap proof apply to the middle component with scale $M-1$. Each extreme layer has a constant mode and a fixed connected internal graph, with nonconstant scaled rates of order $N^2$.

Let $P_e$ be the projection onto the two extreme-layer constants and let $H_c$ be the positive operator restoring the cut edges at the chosen scaled rates. Its norm is bounded and $P_eH_cP_e=\lambda_{\rm wall}P_e$. Define $H_*=H_0+\lambda_{\rm wall}P_e$, $H=H_0+H_c$, $E=H_c-\lambda_{\rm wall}P_e$. With $G_*=(I+H_*)^{-1}$ and $G=(I+H)^{-1}$, $P_e E P_e=0$ and $E$ is supported on the two outermost layers at each end, denoted by $\Gamma$. The middle-component interpolation estimates bound the restriction of its resolvent to these layers by $O(N^{-1/2})$, while the nonconstant extreme-layer resolvent is $O(N^{-2})$. In particular,
\begin{equation}\label{eq:slowresolvent}
 \|\one_\Gamma(I-P_e)G_*\|=O(N^{-1/2}),\qquad G-G_*=-G_*EG_*(I-EG).
\end{equation}
Expanding with $P_e+(I-P_e)$ therefore gives norm convergence $\|G-G_*\|=O(N^{-1/2})$. The comparison holds separately in both even and odd parity sectors under simultaneous sign reversal. Each acquires a rate $\lambda_{\rm wall}$ in addition to the middle-component spectrum.

The new first even mode in the smaller box must also be visible in $w^2$. Put $p_e=50/[81(2N+1)-146]$ for the total stationary mass of the two extreme layers and $e_*=\one_{\{|w|=N\}}/\sqrt{p_e}$. The isolated scaled even eigenvalue is $\lambda_{\rm wall}+O(N^{-1/2})$, with unit eigenvector $u=e_*+O_{L^2}(N^{-1/2})$. For $f(x)=x^2-1/3$ and $q_*=\sqrt{\lambda_{\rm wall}/\D}=\pi/\sqrt2$, the even Neumann solution of $(-\D\partial_x^2-\lambda_{\rm wall})u_{\rm Neu}=f$ is
\begin{equation}\label{eq:slowg}
 u_{\rm Neu}(x)=-f(x)/\lambda_{\rm wall}+2\D/\lambda_{\rm wall}^2-\frac{2\cos(q_*x)}{\lambda_{\rm wall}q_*\sin q_*}.
\end{equation}
Lift $u_{\rm Neu}$ to the middle component using the two bulk correctors in the forward proof at scale $N-1$ and set it to zero on the extreme layers. The resulting $u_{{\rm Neu},N}$ satisfies $(H_0-\lambda_{\rm wall})u_{{\rm Neu},N}=f(w/N)+O(N^{-1})$ outside the fixed wall band, with bounded error in the band. Paired with $u$, both errors are $O(N^{-1})$ because the middle norm of $u$ and the square root of the band mass are $O(N^{-1/2})$. Using the eigenvalue equation and the values next to the extreme layers, $u_{\rm Neu}(1)+O(N^{-1})$, gives
\begin{equation}\label{eq:visibility}
 \langle u,f(w/N)\rangle=\sqrt{p_e}\frac{2(1-q_*\cot q_*)}{q_*^2}+O(N^{-1}).
\end{equation}
The coefficient is nonzero. Thus the first even mode is visible at long times, with normalized weight of order $N^{-1}$. The other three leading modes have nonzero bulk projections. Consequently
\begin{equation}\label{eq:slowspectrum}
 N^2(x_N,y_N,x_{2N},y_{2N})\longrightarrow(\beta_{\rm spec},2\beta_{\rm spec},\beta_{\rm spec}/4,\beta_{\rm spec}).
\end{equation}
Substitution in Eq.~\eqref{eq:coarse} gives $\widehat\D\to\D/(2-\sqrt{6/7})^2$ and $(2R_{2N}-R_N)/N^2\to-4/\beta_{\rm spec}$. Therefore $\widehat K_4<0$ at sufficiently large cutoff. Equation~\eqref{eq:positive} gives the opposite sign for the true free rate.
\end{proof}
For each fixed positive wall multiplier the fixed-wall asymptotics of Eq.~\eqref{eq:orders} apply. Proposition~\ref{prop:slow} rules out a uniform sign guarantee over wall rules without a common positive lower bound.

\subsection{Spectral numerical comparisons}\label{sec:specnum}
For the driven example, the 81 free charge states and 432 directed channels give
\[\D=0.0734801758170,\qquad K_4=-0.0184497261228,\qquad K_6=0.212310994054.\]
 Rational differentiation through order four agrees with the numerical values. One-wall calculations give $\eta_{w,0}=0.3006653390$, $\eta_{w,2}=-0.0418823771$. The driven finite spectrum at $N=20$ has first odd and even normalized coefficients 0.98377 and 0.91491. Including the kinetic term in Eq.~\eqref{eq:dispersion} reduces the relative gap error from $2.69\times10^{-5}$ (through fourth order) to $-1.40\times10^{-7}$. Section~\ref{sec:coarsebench} documents the scope of the rigorous first-gap enclosure at $N=128$ and the numerical spectral comparisons.
\begin{table}[htbp]
\centering\small
\caption{Two-cutoff estimates from driven spectral rates. The diffusivity and fourth-rate errors are absolute relative percentages. The last column is the rate-precision threshold for the sign (ppm), evaluated about the computed rates.}\label{tab:spec}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrr}
\toprule
Cutoffs & $\widehat\D$ error (\%) & $\widehat c_0$ & $\widehat K_4$ & $\widehat K_4$ error (\%) & ppm\\\midrule
10,20 & $7.07\times10^{-4}$ & $-0.601180$ & $-0.01836692$ & 0.449 &44.29\\
14,28 & $1.93\times10^{-4}$ & $-0.601273$ & $-0.01839092$ & 0.319 &22.41\\
20,40 & $4.83\times10^{-5}$ & $-0.601310$ & $-0.01841434$ & 0.192 &10.92\\
32,64 & $7.65\times10^{-6}$ & $-0.601325$ & $-0.01843352$ & 0.0879 &4.24\\
64,128 & $4.93\times10^{-7}$ & $-0.601330$ & $-0.01844516$ & 0.0248 &1.06\\\bottomrule
\end{tabular}
\end{table}
For the fixed reversible extreme-height control, taking $c=0.1,1,10$ gives numerical kinetic coefficients $-2.86853,-0.04818,+0.26051$. The true equilibrium $K_4=+0.01504436$ stays unchanged. For $c=1$, cutoff pairs 10,20 and 20,40 give $\widehat K_4=+0.01472$ and $+0.01497$. For $c=0.1$ the same pairs give $-0.13322$ and $-0.00998$. In the separate cutoff-dependent construction of Proposition~\ref{prop:slow}, the numerical scaled differences $\beta_{\rm spec}(2R_{2N}-R_N)/N^2$ at $N=10,20,40,80$ are $-2.462,-3.242,-3.625,-3.813$, approaching $-4$. For the unit even eigenmode $u$ and $f(w/N)=(w/N)^2-1/3$, the normalized autocovariance weight multiplied by cutoff, $N|\langle u,f\rangle_{\mu_N}|^2/\Var_{\mu_N}f$, increases from 3.54 to 4.03, consistent with the limiting 4.13 obtained from Eq.~\eqref{eq:visibility}. These exact-rate counterexamples and their numerical realizations show that boundary kinetics can reverse the inferred fourth-rate sign even with arbitrarily precise measurements of the leading relaxation rates.

\paragraph{Coarse readout.} The independent coarse ensemble consists of 128 stationary pairs at cutoffs $N=10$ and 20, each with 65,536 samples at spacing $N^2$. We use the two-lag rate in Eq.~\eqref{eq:lagfit}.

The two-odd-rate estimate replaces $A_N$ in Eq.~\eqref{eq:scalars} by $x_N$; the four-rate estimate uses both rates in both boxes as in Eq.~\eqref{eq:coarse}. For the 65,536-point driven records the median absolute relative diffusivity errors are 3.51\% (nominal width), 1.52\% (measured variance), 0.87\% (eight-lag reflected diffusion fit), 3.36\% (two odd rates) and 4.42\% (two odd and two even rates). The eight-lag displacement fit uses the reflected Brownian formula of Bickel \cite{S-bickel} with width and diffusivity fitted. Residual faster modes influence even the exact two-lag autocovariances: inserting those autocovariances into Eq.~\eqref{eq:lagfit} and the two-cutoff reconstruction yields $-1.2860$ for the fourth-rate estimate, about 70 times the magnitude of the free rate $-0.0184497$. In this independent ensemble, 69 of 128 long coarse-record pairs recover the correct negative sign. These comparisons establish the role of the spectral estimator in analyzing wall mechanisms and the advantage of more densely observed displacements for direct mechanism discrimination. Section~\ref{sec:coarsebench} gives the full coarse-record table.

\section{Proof and scale of the general sampling bound}\label{sec:samplingproof}
Let observations lie on a grid of spacing $\Delta$ with $t/\Delta$ an integer. Select starts using information available up to the starting time, and keep only completed windows in start order. The displacements may overlap; treating them as independent is not necessary.
We prove Corollary~\ref{cor:sampling}; all notation is as specified there.

\begin{proof}
Subtract from each observed normalized power its conditional expectation given the full state and history at the start. For any one of the eight normalized moment quantities denote these differences by $Z_i$. In each residue class of starts modulo $B$, the windows are nonoverlapping; their differences are martingale differences with conditional second moments at most $B_*$. Future starts that do not occur can be given zero differences on the extended time axis. Doob's inequality in each class and Cauchy--Schwarz across classes give, for integer $M$,
\begin{equation}\label{eq:doob}
 \E\max_{n\le2M}\left|\sum_{i=1}^n Z_i\right|^2\le 8BB_*M.
\end{equation}
For $M\le m\le2M$ the probability that a moment mean deviates by more than $e$ is at most $8BB_* /(Me^2)$. Summing over $M=2^j m_0$ and the eight moments gives the claimed probability. The subtracted expectations are those of the empirical mixture of starting states, a random law shared by both delays. The systematic-error theorem applies pointwise to that law. The moment-to-cumulant polynomials are Lipschitz on the bounded normalized moment region enlarged by one unit. Returning to physical moments produces the factor $t$ for the fourth rate in Eq.~\eqref{eq:stat}.
\end{proof}
The fourth power of a typical displacement grows as $t^2$, whereas the fourth cumulant grows as $t$. This explains the factor $t$ in the fourth-order sampling term. For disjoint windows at fixed confidence, choosing $d,t$ proportional to $\log m_0$ with sufficiently large proportionality constants gives a fourth-rate error of order $(\log m_0)/\sqrt{m_0}$ in a growing box. The number of eligible starts in a fixed-duration record depends on the chosen radius and the residence time near the walls.

\paragraph{A conservative sufficient sign guarantee.}
For dynamics invariant under charge and flux reversal, symmetrize the empirical displacements by assigning equal weight to $X_u$ and $-X_u$ at each delay. This enforces zero odd moments without increasing the sample size. The even conditional moments coincide with those of the symmetrized empirical starting law, so the finite-cutoff intervals apply. Expanding the squared second moment shows that on the event of Corollary~\ref{cor:sampling} the symmetrized sample slope differs from its ensemble counterpart by at most
\begin{equation}\label{eq:signallowance}
 E_{\rm samp}=2te(1+6\sqrt{B_*}+3e).
\end{equation}
A sufficient sign criterion is $E_{\rm samp}$ smaller than the distance of the exact ensemble interval from zero. The guarantee is simultaneous over completed record segments and uses conditional moment bounds and martingale inequalities, without a Gaussian sampling assumption. Its numerical scale can be very conservative: at $t=10$, $B=2$, $\delta=0.05$ and $m_0=866{,}000$, illustrative values $B_*=1$ and 5 give $E_{\rm samp}=11.12$ and 51.35, respectively, compared with the driven interval's margin $0.002832$. These same illustrative values require about $1.25\times10^{13}$ and $2.65\times10^{14}$ starts, respectively, to meet that sufficient criterion. The two values of $B_*$ illustrate the inequality's scale; a particular guarantee requires a valid conditional moment bound. The inequality therefore establishes a theoretical convergence and coverage result. Section~\ref{sec:sim} separately measures the finite-record performance of the standard centered estimator through independent simulated records. For a single stationary record, block-based uncertainty estimates can also be investigated when dependence and block-length assumptions are justified.

\section{Deterministic moment enclosures at a fixed cutoff}\label{app:integer}
For the finite example enumerate 81 charge states at each $w=-16,\ldots,16$ (2673 interior states); direct every jump leaving this interval to a single absorbing state. Every charge pattern is allowed here. Write $G$ for the resulting generator. In the two unscaled examples the rates are multiples of $1/20$, and the largest exit rates are $112/20$ and $96/20$. Thus $P=I+G/8$ is stochastic and $160P$ has nonnegative integer entries. For each $w_i=0,\ldots,8$, propagate the bounded test functions $((w-w_i)/28)^j$, $j=2,4$, with zero value at absorption, and the indicator of absorption. Each function lies in $[0,1]$, and sign reversal covers negative starts. The bound 28 also bounds the possible displacement after entry in this calculation.

The uniformization expansion at time $u$ can be enclosed using integers. Put $\Lambda_{\rm P}=8u$, $M_0=600$, $Z_j=M_0!\Lambda_{\rm P}^j/j!$ for $0\le j\le M_0$ and
\begin{equation}\label{eq:poissontail}
 R=\frac{\Lambda_{\rm P} Z_{M_0}}{M_0+1-\Lambda_{\rm P}},\qquad H_0=\sum_{j=0}^{M_0}Z_j+R,\qquad Q_0=10^{16}.
\end{equation}
The omitted positive series is bounded by the geometric sum $R$. At $u=10,20,40$ rational comparison gives $R/H_0<1/Q_0$. Compute the lower estimate for $e^{uG}f$ by the recurrence $b_{M_0+1}=0$ and
\begin{equation}\label{eq:integer}
 b_j=\left\lfloor\frac{(160P)b_{j+1}}{160}\right\rfloor+\left\lfloor\frac{Q_0 Z_j f}{H_0}\right\rfloor.
\end{equation}
Each floor is componentwise; each step loses at most two grid units in the maximum norm. The returned value $b_0/Q_0$ is a lower bound with error at most $1203/Q_0$. Matrix products are bounded by $160Q_0<2^{63}$; other products use arbitrary-precision integers. Enclose both the unabsorbed moment and the entry probability and then apply Eqs.~\eqref{eq:momentinterval} and \eqref{eq:pairbound}. For the free calculation, differentiate the tilted eigenvalue equation through fourth order over the rationals, with the right eigenvector normalized to stationary mean one. This gives the unscaled rates $-0.0184497261$ and $+0.0150443623$ to the displayed digits.

For the rate-scaled equilibrium candidate, replace the Poisson mean by $8ur_{\rm sc}$. The exact rational diffusivity ratio is used in the enclosure of the mean between consecutive multiples of $10^{-18}$. Use the lower endpoint for the weight numerators and the upper endpoint for the denominator including the geometric tail. Direct rational summation at both delays verifies that the sum of the lower weights exceeds $1-1/Q_0$. The same rounding allowance applies. The trajectory calculations use the nearest double-precision ratio. The resulting intervals are those in Table~\ref{tab:intervals} and Eq.~\eqref{eq:matched}.

\section{The post hoc rear-increment comparison}\label{sec:secondproof}
This section concerns the original charge-chain candidates and unknown-wall class, not the periodic pair. The statistic was introduced after the original fourth-order study. Its theoretical threshold was fixed before replaying the original trajectories; the replay remains a post hoc reuse of those trajectories.

\subsection{Two killed semigroups and arbitrary starting mixtures}
Let $K$ be the subprobability transition kernel for time 10, with the process killed at its first exit from $|w|\le16$. For a midpoint state $x$, define
\[
h(x)=\sum_y K(x,y)(w_y-w_x)^2.
\]
Then $(Kh)(i)$ is the unnormalized contribution to $\E_iU$ from paths surviving both intervals, where $U=(w_{20}-w_{10})^2$. The missing paths have contribution between zero and
\[
1600\{1-(K^2\one)(i)\},
\]
since $|w_{20}-w_{10}|\le40$ under any confined continuation. The same construction for $U^2$ replaces 1600 by $1600^2$. This bounds unconditioned measured expectations; no trajectory is discarded because it touches an unknown region.

The program builds 81 charge states and 432 channels, uses the exact rational free-diffusion ratio for the scaled equilibrium generator, and uniformizes the killed kernel. Its two Poisson means are 80 and 80 times that ratio. Terms through 400, a geometric tail bound, and downward integer rounding with denominator $10^{16}$ enclose the positive survival contributions. It also propagates $1-U/1600$ and $1-U^2/1600^2$ from below, so subtraction from one gives upper bounds for the complete moments. Nonnegative matrix row sums are at most 160 and $160\times10^{16}<2^{63}$; larger products use arbitrary-precision integers or quotient/remainder multiplication.

All 1053 starting states with $|w_0|\le6$ are enclosed separately. Outward rounding gives Eq.~\eqref{eq:secondinterval}, together with
\[
\E_DU^2<10.797,\qquad \E_EU^2<11.939.
\]
Arbitrary initial mixtures preserve these inequalities. Neither a sign-symmetric starting distribution nor a symmetric continuation after exit is required for this second-moment comparison.

\subsection{A conditional Bernstein calculation}
Take eligible nonoverlapping windows in chronological order. Write $Z_i=U_i-\E(U_i\mid\mathcal F_{\tau_i})$ under $D$, with the opposite sign under $E$, where $\tau_i$ is the accepted start. The selection is measurable from the past. A completed difference is known at the next accepted start; nonexistent windows may be padded by zeros. Conditional on the past, $\E Z_i=0$, $|Z_i|\le1600$ and $\E Z_i^2\le16$. For $0<\lambda<3/1600$, the exponential series and $k!\ge2\,3^{k-2}$ yield
\[
\E(e^{\lambda Z_i}\mid\mathcal F_{\tau_i})
\le\exp\!\left[\frac{16\lambda^2}{2(1-1600\lambda/3)}\right].
\]
The population intervals place the conditional mean at least $b=0.025$ from the wrong side of 1.92. Iteration and the choice $\lambda=b/(16+1600b/3)$ therefore give, for $m=300000$,
\[
\Pr(\text{$m$ windows exist and decision is wrong})
\le \exp\!\left[-\frac{mb^2}{2(16+1600b/3)}\right]
=e^{-1125/352}<0.041.
\]
There is no claim that $m$ windows occur before a fixed deadline, and no division by their occurrence probability. The overlapping-window empirical comparison uses a different sample set and does not inherit this certificate.

\subsection{Why the previous general fourth-order bound is insufficient}
Let $Y_u=X_u/\sqrt t$ and let $B_*$ be a valid common conditional bound as in Corollary~\ref{cor:sampling}. For the mirrored distribution, $\kappa_4(Y_u)$ lies in $[-2B_*,B_*]$, because $\E Y_u^4\le B_*$ and $(\E Y_u^2)^2\le\E Y_u^4$. Consequently $|S_4|\le3tB_*$. The closest-to-zero endpoints of the matched intervals force
\[
B_*\ge\frac{0.002832}{30}\quad(D),\qquad
B_*\ge\frac{0.017336}{30}\quad(E)
\]
when $t=10$. Even using every potential start, $m_0=2621399$, with $B=2$ and $\delta=0.05$, insertion into Eq.~\eqref{eq:generalallowance} gives allowances at least approximately 0.00910 and 0.02438. Both exceed the relevant margins. The old sufficient inequality therefore cannot certify the displayed signs for these records. This limits that inequality, not the empirical success counts.

\subsection{Replay and direct variance evidence}
The archived post hoc replay used the original seeds, stationary draws, wall rates and observation spacing to regenerate the same two groups of 128 paths. For every original method, length and record, that replay matched the start counts and diffusivity/fourth-rate summaries exactly: 1536 rows were compared, with maximum numerical differences zero. An independent check matched the saved seeds, lengths and accepted counts and recomputed the deterministic moment enclosure. For the new rear-square rule, 81 short records are correct only under that rule and 11 only under the two-delay fourth sign. The theoretical model information used to set a mean threshold differs from the physical sign interpretation of a fourth cumulant.

Using the original full-record CSVs and the start-only selection, direct sample variances (divisor 127) are
\begin{center}\small
\begin{tabular}{lcc}\toprule
Candidate & Two-delay fourth-rate variance & Single-delay variance\\\midrule
Driven &$2.243299132\times10^{-5}$&$6.793953415\times10^{-6}$\\
Scaled equilibrium, slow walls &$4.705945914\times10^{-5}$&$1.336742450\times10^{-5}$\\\bottomrule
\end{tabular}
\end{center}
They correspond to the standard deviations reported in Section~\ref{sec:second}. This calculation supplies direct variance evidence rather than inferring variance from median absolute error or classification accuracy.

\section{Original charge-chain controls and record comparisons}\label{sec:legacy-numerics}\label{sec:legacydense}
We compare the observation procedures at $N=20$ with the rates in Eq.~\eqref{eq:rates}, the equilibrium control, and an equilibrium control with slow but reversible transitions at the walls. The slow-wall control multiplies rates for moves into or out of an extreme height in both directions by $0.1$. It preserves the unbounded rates and stationary probabilities. Each group consists of 128 independent stationary trajectories; the recorded coordinate is $w$ only. The observation spacing is 10 in the interior tests. A full record has 2,621,401 points, and a short prefix has 65,536 points. Sampling every 400 time units over the same physical duration instead gives a coarse record with 65,536 points. At the same elapsed physical time, the interior measurement uses 40 times the readout frequency of the coarse spectrum comparison.

At each selected start we form the two displacements, center each set by its own empirical mean and use the number of eligible starts as the divisor in the empirical moments. No data from between recorded times enter this estimator. The transition law at spacing 10 is obtained from the finite generator by matrix exponential. Independent stationary initial draws and pseudorandom draws for subsequent transitions generate the replicate paths. The exact finite-state transition law and independent stationary initialization specify the trajectory ensemble.

\subsection{Exact ensemble checks and effects of selecting starts}
For the driven model with $a=8$, the exact finite-generator slope at delays 10 and 20 is $-0.01304036$ under stationary interior-start selection; taking all starts gives $+0.01434935$. At delays 20 and 40, these slopes become $-0.01740191$ and $+0.06712696$. The two computational routes use finite dense transitions and sparse propagation of powers of the final coordinate. In Fig.~\ref{fig:main}(a), the stationary and zero-height curves differ at short delays because the initial internal distribution influences the moments; at longer delays the bounded evolution changes the slope. This competition motivates an intermediate delay window. Panel (b) uses the rigorous intervals for the matched-diffusivity pair, while panel (c) compares selection procedures on the same unscaled driven records.

\begin{table}[htbp]
\centering\small
\caption{Correct fourth-rate signs out of 128 records per model. Each count pair denotes short prefix/full record. The last two columns give median absolute relative error for driven full records. Single-delay estimates use $C_4(2t)/(2t)$ on exactly the same starts.}\label{tab:sim}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccccc rr}
\toprule
$a$ & $t$ & Driven & Equilibrium & Slow wall & Two-delay & Single\\\midrule
8 & 10 & 74/127 & 96/128 & 89/128 & 32.6\% & 45.7\%\\
8 & 20 & 73/123 & 80/127 & 76/126 & 29.2\% & 27.3\%\\
6 & 10 & 80/125 & 97/128 & 87/128 & 29.8\% & 41.3\%\\
3 & 20 & 64/109 & 71/118 & 66/112 & 60.7\% & 39.1\%\\\bottomrule
\end{tabular}
\end{table}
The first two rows of Table~\ref{tab:sim} refer to the stationary ensemble at radius 8, where the shorter-delay enclosure crosses zero. All-start estimates gave no correct negative signs. For comparison, subsample the $N=20$ trajectories by a factor of 40 (spacing 400), pair them with independent $N=10$ trajectories (spacing 100), and reconstruct from the slow correlation rates of $w$ and $w^2$. For a record $f_i$ of length $n$ let $\bar f$ be its full-record mean and $\widehat C_f(h)=(n-h)^{-1}\sum_{i=1}^{n-h}(f_i-\bar f)(f_{i+h}-\bar f)$. The two-lag rate estimate is
\begin{equation}\label{eq:lagfit}
 \widehat\lambda(f,h)=\frac{\log[\widehat C_f(h)/\widehat C_f(2h)]}{hN^2}.
\end{equation}
Use $h=3$ for $w$ and $h=1$ for $w^2$; Section~\ref{sec:coarse} derives how to combine the rates at the two cutoffs. The subsampled ensemble gives 73 correct spectral signs out of 128, and a separate coarse-record ensemble gives 69/128. These comparisons distinguish coarse spectral inference from the more densely observed displacement method.

For the radii in Table~\ref{tab:intervals}, independent records yield the last two rows. At $a=6,t=10$, choosing all starts or requiring all three readings to be within the radius gives a positive estimate on every driven long record. Requiring both future readings inside preferentially removes some large displacements, changing the tail contributions to the second and fourth moments and thereby the sign of the estimated fourth rate. Selection by the starting position alone preserves the subsequent displacement law: it gives 125 negative slopes and positive slopes in all 128 records of each equilibrium group, including the slow-wall control. At fixed stationary initialization the single-delay estimator gives 127 correct driven signs on these same records, while the median absolute relative error decreases from 41.3\% to 29.8\% with the two-delay difference. For diffusivity the analogous median errors decrease from 13.99\% with $C_2(20)/40$ to 0.73\% with the difference. At $a=3,t=20$ the difference has a larger fourth-rate error than the single delay, and the correct counts are 109 and 121, respectively. Reducing the radius from 6 to 3 reduces the median number of starts from about 866,000 to 467,000. At fixed radius 8, increasing the delay reduces the median fourth-rate error in the two-delay estimates from 32.6\% to 29.2\%.

\subsection{Matched-diffusivity trajectories}
The rate-scaled equilibrium candidate and the driven candidate in Eq.~\eqref{eq:matched} were tested with 128 independent stationary paths each, using the unmodified driven wall and slow equilibrium walls. Radius 6 and delays 10 and 20 are fixed for both. All-start slopes are positive on all 256 full records. With start-only selection, the two-delay slopes recover the correct sign on all 128 driven and all 128 equilibrium full records. The single-delay estimator also recovers all full-record signs. The short prefixes give 84 and 89 correct two-delay signs and 91 and 97 correct single-delay signs in the two groups. The median absolute relative fourth-rate errors on full records are 20.8\% and 38.7\% (two-delay and single delay) for the driven group, and 25.3\% and 22.5\% for the equilibrium group.
\begin{table}[htbp]
\centering\small
\caption{Matched-diffusivity comparison: empirical counts at fixed stationary initialization, 128 trajectories per group.}\label{tab:matchedsim}
\begin{tabular}{llrr}
\toprule
Bulk & Estimator & Short prefix & Full record\\\midrule
Driven & Start only, two delays & 84 & 128\\
Driven & Start only, single delay & 91 & 128\\
Rate-scaled equilibrium & Start only, two delays & 89 & 128\\
Rate-scaled equilibrium & Start only, single delay & 97 & 128\\\bottomrule
\end{tabular}
\end{table}
The empirical results quantify the distinction between the two operations. Start-only selection recovers the driven sign lost under all-start or future-position selection. The two-delay difference is designed to cancel the initial-state offset, as the zero-flux counterexamples in Table~\ref{tab:preparation} show. The finite-record comparison at fixed stationary initialization quantifies the associated bias and variance tradeoff. At matched diffusivity the start-only two-delay estimator changes the driven full-record count from 0/128 to 128/128, while retaining 128/128 correct equilibrium signs.

\section{Coarse-record comparison and numerical scope}\label{sec:coarsebench}

The coarse ensemble uses 128 independent stationary pairs at cutoffs 10 and 20. The spacing is $N^2$ in each confined chain and the full record contains 65,536 points. The short record consists of the first 8,192 points of each of those paths. The two-lag rate is defined in Eq.~\eqref{eq:lagfit} in this supplement, using lag index 3 for $w$ and 1 for $w^2$. The eight-lag reflected displacement fit uses the larger box and fits both width and diffusivity. The pseudorandom seed is $72121300+N$. The independently subsampled dense-record comparison in Section~\ref{sec:legacydense} of this supplement uses a different ensemble, with 73/128 correct spectral signs rather than 69/128 in the separate coarse ensemble.
\begin{center}\small
\begin{tabular}{llrrr}\toprule
Samples & Estimator & Median (\%) & 90th pct. (\%) & Within 5\%\\\midrule
8,192 & Nominal width & 5.08 & 14.22 & 64\\
 & Measured variance & 5.06 & 11.70 & 63\\
 & Eight-lag displacement fit & 2.36 & 4.84 & 116\\
 & Two odd rates & 11.63 & 28.48 & 34\\
 & Two odd and two even rates & 14.14 & 41.64 & 23\\\midrule
65,536 & Nominal width & 3.51 & 6.42 & 96\\
 & Measured variance & 1.52 & 3.70 & 124\\
 & Eight-lag displacement fit & 0.87 & 2.14 & 128\\
 & Two odd rates & 3.36 & 9.02 & 90\\
 & Two odd and two even rates & 4.42 & 10.81 & 69\\\bottomrule
\end{tabular}
\end{center}
Absolute relative errors in the unbounded diffusivity; 128 records or pairs per group. The table compares estimators of the unbounded diffusivity at the stated record lengths. The dense-record comparisons and strict finite-cutoff moment intervals are given in this supplement.

The earlier certified first driven gap at $L=4,N=128$ is reported in the archival study (\url{https://doi.org/10.5281/zenodo.24630459}) as $[1.111817015328033,1.111817015328441]\times10^{-5}$. Its scope is the first driven gap alone. Other spectral comparisons reported in the article are numerical. The associated reproducibility materials retain the trajectory-generation scripts, per-record summary data, one example sampled trajectory, and independent cumulant, moment-enclosure and parity-spectrum calculations. The new materials are identified in the main article's data-availability statement.

\section{Proof of the periodic transport and moment-separation theorem}\label{sec:periodicproof}
This section proves main Theorem~2. The model is the specified periodic network, not an unknown continuation inferred from a closed cell. Its rates are those of main Eq.~(3), with the driven parameter defined by main Eq.~(4).

\subsection{Physical lift, invariant measure, and preparation}
Each internal transition has displacement 0 or $\pm1$. The intercell transition $A_n\to B_{n+1}$ has displacement $7+w_B-w_A=1$, and its reverse has displacement $-1$. A path from $B_n$ through the cell to $A_n$ followed by this transition has displacement 7. Thus the physical current is not the increment of a bounded state function. Other cells have no state in $[-3,3]$, so retaining this interval and deleting outgoing transitions gives precisely the original cell.

The hidden generator has uniform stationary law. The layer invariant weights are $p=(1,2,4,8)/15$, giving cell measure $\pi_c=p_0$ and $\pi_{(k,\sigma,H)}=p_k/8$. In particular $\pi_A=\pi_B=1/15$, and the symmetric intercell edges preserve the periodic extension of this measure. The equilibrium candidate balances every channel. The driven hidden triangle has rate-product ratio
\[
\frac{(c_1+a)(r+2a)(c_2+a)}{(c_1-a)(r-2a)(c_2-a)}>1.
\]
Reflection $(n,\sigma)\mapsto(-n,-\sigma)$ preserves the generator and reverses displacement. The stationary phase current vanishes. The finite phase quotient is irreducible, so the same long-time rates apply from every fixed phase initialization.

The layer process has generator
\begin{equation}\label{eq:layerG}
G=\begin{pmatrix}
-1&1&0&0\\
1/2&-3/2&1&0\\
0&1/2&-3/2&1\\
0&0&1/2&-1/2
\end{pmatrix}.
\end{equation}
Since its rates are independent of $H,\sigma$, the complete center record has the same law for any common initial distribution of $K$. The conditional initial hidden and sign laws do not enter this claim.

At a center departure, $H$ is uniform and $\sigma$ symmetric, independently of the past. After a center, condition on the complete signed layer path. Each noncentral excursion then carries an independent stationary hidden process. Direct multiplication gives
\begin{equation}\label{eq:hiddenlinear}
Q_Hh=Q_H^Th=-2h,\qquad \langle h,h\rangle_{\rm unif}=1/2.
\end{equation}
The hidden two-time correlation within an excursion is $e^{-2(t-s)}/2$ and is zero across a center reset. Write
\[
w_t=\sigma_t\{a(K_t)+b(K_t)h_t\},\qquad
a=(0,1,2,2),\quad b=\one_{\{K=3\}}.
\]
All quadratic readout moments conditional on the signed layer path are common. Odd total degrees vanish under reversal of all signs after the selected center. That reversal leaves the complete center record, its selected times, and its weights unchanged. Averaging proves main Eq.~(6), including arbitrary cross-window quadratic moments. Waiting for the first center removes the unknown original hidden preparation by the strong Markov property. It does not make the raw pre-center moments equal: the common state $(3,+,M_1)$ gives initial derivatives $2(c_1-a)=16/5$ and $91/25$ for $\E w_t^2$.

\subsection{Resolvent reduction of the free cumulants}
Let $Q_0$ be the cell generator and $d=e_A-e_B$. Define
\begin{equation}\label{eq:cellR}
R(\lambda)=d^T(\lambda I-Q_0)^{-1}d.
\end{equation}
Its pole at zero cancels because $\pi_A=\pi_B$. The cell-crossing current, with marks $\pm7$, differs from the physical displacement by $w(i_t)-w(i_0)$. Their tilted finite phase generators are diagonally similar by $\exp(\theta w_i)$, so their analytic leading eigenvalue and all asymptotic cumulant rates agree.

Put $G_R=G_{\{1,2,3\}}$, $A_0=-G_R$, $u=h^2-1/2$, and $v=(0,1,-1,0)^T$. The $u,v$ restriction is the matrix $B$ in main Eq.~(8). If $d_H=c_1-c_2$ and $P=2d_H^2-8a^2$, then the antisymmetric branch sector and the decomposition $e_U=\one/4+h/2+u/2$ give
\begin{align}\label{eq:Rdecomposition}
R(\lambda)&=\tfrac12F_0(\lambda)+F_2(\lambda)+\tfrac12F_u(\lambda;r,P),\\
F_b(\lambda)&=e_3^T(A_0+(\lambda+b)I)^{-1}e_3,\quad b=0,2,\notag\\
F_u(\lambda;r,P)&=e_3^T\big[(A_0+(\lambda+4)I)
(A_0+(\lambda+2+2r)I)-PI\big]^{-1}\notag\\
&\hspace{32mm}\cdot(A_0+(\lambda+2+2r)I)e_3.\notag
\end{align}
Equivalently,
\begin{equation}\label{eq:Fukernel}
F_u(\lambda;r,P)=\int_0^\infty e^{-\lambda t}
[e^{-tA_0}]_{33}[e^{tB}]_{11}\,dt.
\end{equation}
The common part of $R$ is independent of the squared hidden dynamics.

For a common intercell rate $c$, the seam adds a rank-one update to the tilted quotient. Reflection identifies its diagonal and off-diagonal endpoint Green functions. The eigenvalue equation near $\theta=0$ becomes
\begin{equation}\label{eq:seamdeterminant}
\lambda[1+cR(\lambda)]
-2c\{\lambda G_{AB}(\lambda)\}\,[\cosh(7\theta)-1]=0,
\end{equation}
where $G_{AB}(\lambda)=[(\lambda I-Q_0)^{-1}]_{AB}$. Between opposite branches a path must pass through the resetting center. Its cross-branch Green function is therefore one quarter of the corresponding Green function of the seven-state signed layer chain. Exact finite linear algebra yields
\begin{equation}\label{eq:crossGreen}
G_{AB}(\lambda)=\frac{\pi_A}{\lambda}+h_0+O(\lambda),
\qquad \pi_A=\frac1{15},\quad h_0=-\frac{376}{225}.
\end{equation}
Expand Eq.~\eqref{eq:seamdeterminant} with $\lambda=\D\theta^2+K_4\theta^4/24+O(\theta^6)$. This gives
\begin{align}\label{eq:freeformulas}
\D&=\frac{49\pi_Ac}{1+cR(0)},\\
K_4&=98\D+\frac{24c}{1+cR(0)}
\{49h_0\D-R'(0)\D^2\}.\notag
\end{align}
These formulas show why matching one weighted relaxation integral can fix diffusion without fixing the fourth rate.

\subsection{Exact root, matching identity, and fourth-rate bounds}
The parameters give $P_E=72/25$ and $P_D=4018/625$. Exact reduction gives
\[
F_{u,E}(0)=\frac{593329042}{1830339143},
\]
and
\begin{equation}\label{eq:FuRational}
F_{u,D}(0;r)=\frac{8750(425000000r^3+1513630000r^2+1663972748r+550004685)}
{16390625000000r^3+46213718750000r^2+34915553947500r+5788598052877}.
\end{equation}
The numerator and denominator degrees in the matrix cofactor expression are at most three. The executable certificate checks the rational identity at seven distinct points $r=0,\ldots,6$ with nonzero denominators. The cross-multiplied difference has degree at most six, so these seven exact evaluations prove an identity rather than a numerical fit.

Setting Eq.~\eqref{eq:FuRational} equal to $F_{u,E}(0)$ implements main Eq.~(4) and gives the polynomial
\begin{equation}\label{eq:rootpolynomialexact}
\begin{split}
0={}&182403758812500000000r^3
+198653087454868750000r^2\\
&-370805580874385165000r
-335877426307260475151.
\end{split}
\end{equation}
Its constant and linear coefficients are negative and its quadratic and cubic coefficients positive. The derivative is strictly increasing on the nonnegative axis, initially negative, so the polynomial first decreases below zero and then increases to infinity. It has a unique positive root. Opposite signs at $1.37,1.38$ and 180 rational bisections isolate it in an interval of width below $7\times10^{-57}$. All rates are positive throughout this interval.

Thus $R_D(0)=R_E(0)$ exactly. With $c=1$, Eq.~\eqref{eq:freeformulas} gives the common diffusion coefficient $\mathcal D_E=\mathcal D_D=19820742579547/52104815151105$ in main Eq.~(5). To enclose $R_D'(0)$, observe that
\[
B_D(r)=\begin{pmatrix}-4&98/25\\41/25&-2-2r\end{pmatrix}
\]
is Metzler and decreases entrywise with $r$. Its positive semigroup decreases. Differentiating Eq.~\eqref{eq:Fukernel} at zero therefore shows that
\[
F_u'(0;r)=-\int_0^\infty t[e^{-tA_0}]_{33}[e^{tB_D(r)}]_{11}\,dt
\]
increases with $r$. Rational linear solves at both root endpoints enclose $R_D'(0)$ and hence $K_{4,D}$. The resulting rates are approximately
\[
K_{4,E}=7.764583018273691,\qquad K_{4,D}=7.756809330059385,
\]
with their difference strictly in $(-0.008,-0.007)$; both are positive. An independent audit differentiates the full 25-state tilted generator with the actual 0/$\pm1$ jump marks through fourth order in the algebraic number field defined by the root polynomial. It agrees with Eq.~\eqref{eq:freeformulas}.

\subsection{Confined fourth-order separation and arithmetic control}
Only the $u$--$u$ correlation can differ in the mixed fourth readout moment; all terms involving a linear hidden mode are common. For a center start, $V=w_{s+\tau}-w_s$ therefore satisfies
\begin{equation}\label{eq:wallfourthformula}
\E_DV^4-\E_EV^4
=\frac32[e^{sG}]_{03}[e^{\tau G_R}]_{33}
\{[e^{\tau B_D}]_{11}-[e^{\tau B_E}]_{11}\}.
\end{equation}
The term in $G_R$ counts propagation within the same excursion; a center reset removes hidden correlations. At $s=8,\tau=1/5$, rational uniformization and the root enclosure put the gap strictly in $(0.01853,0.01855)$. The same calculation at $\tau=2/5$ gives $(0.025,0.026)$; that latter structural illustration is not the frozen statistical protocol used in the main article.

Every matrix in these small-kernel bounds is Metzler and can be uniformized with nonnegative terms. Truncated positive series give lower bounds, and geometric exponential-tail bounds give upper bounds. Root uncertainty enters by entrywise monotonicity of $B_D$ or a separately bounded Duhamel remainder. All displayed strict acceptance inequalities are evaluated over rational numbers; floating-point exponentials are used only for design, figures and simulation.

Finally, the specified continuation is essential. Keeping $Q_0$ fixed and changing $c$ preserves every closed-cell path law while
\[
\frac{d\D}{dc}=\frac{49\pi_A}{[1+cR(0)]^2}>0.
\]
The theorem compares two specified free mechanisms and their actual reflected restrictions; it cannot identify arbitrary unknown intercell dynamics from closed-cell data.

\section{Finite-record certificate for the periodic pair}\label{sec:recordproof}
The parameters, observation times, score, thresholds and seeds in this section are those frozen before the new records were generated. The protocol always uses relative times $0,8,8.2$, not the separate $8.4$ structural illustration. The observation is noiseless here and the center flag is exact.

\subsection{Regeneration and exact score bounds}
Check the unique center on a grid of spacing $\delta=1/5$. At its first observation, begin a window; after its two quantitative readings, wait for the next center on the same grid. Each pair consisting of a window and its subsequent wait is an independent identically distributed regeneration cycle. The score and wait within a cycle can be dependent. The original preparation affects only the first wait, not the subsequent cycle law.

Let $V=w_{8.2}-w_8$, $U=V^2$, and $Z=10000U^2-30000U+4005$. The finite support of $U$ is contained in $\{0,1,4,9,16,25,36\}$. The joint readout kernel, rather than two independent marginal draws, is used in the certificate. With $\lambda=7/12500000$, integer and rational uniformization and Taylor remainder bounds give
\begin{equation}\label{eq:exactrho}
\E_E e^{\lambda Z}\le\rho,\qquad
\E_D e^{-\lambda Z}\le\rho,\qquad
\rho=\frac{9999719967045257624867479604514398143197}{10^{40}}<1.
\end{equation}
The root interval for $r_\star$ is propagated through the generator by a Duhamel bound. Neither floating-point exponentials nor a normal approximation is used in the pass/fail calculation. The finite-readout certificate also gives
\[
0.01853<\E_DU^2-\E_EU^2<0.01855,
\qquad -0.00310<\E_D|V|-\E_E|V|<-0.00308.
\]
The equality of $\E U$ is structural, proved in Section~\ref{sec:periodicproof}.

\subsection{Control of every sufficiently long prefix}
Under $E$, set $S_n=\sum_{i=1}^nZ_i$. Then
\[
M_n=\exp(\lambda S_n)/\rho^n
\]
is a nonnegative supermartingale with initial value 1. If $S_n\ge0$ at any $n\ge m$, then $M_n\ge\rho^{-m}$. The maximal inequality gives
\begin{equation}\label{eq:prefixscore}
\Pr_E(\exists n\ge m:S_n\ge0)\le\rho^m.
\end{equation}
Under $D$, use $-S_n$ and obtain the same bound, including an erroneous tie. With $m=110000$, exact rational comparison gives $\rho^m<0.045941$.

At any fixed physical deadline $\mathcal T$, the event ``at least $m$ complete windows and a wrong decision'' is contained in the corresponding event in Eq.~\eqref{eq:prefixscore}. The count $N(\mathcal T)$ need not be independent of the scores, or a stopping time for the filtration of scores alone. This is why a prefix-uniform bound is used instead of inserting a random sample size into a fixed-size tail bound. It yields the joint probability in main Eq.~(11), not an unnormalized conditional error probability given sufficient windows.

\subsection{A deadline including the first wait}
Let $P=e^{\delta G}$ for Eq.~\eqref{eq:layerG}, and $T_R$ be its restriction to noncentral layers. If $H$ is the number of grid steps needed to hit zero, its first two moment vectors on these layers solve
\begin{equation}\label{eq:waitingmoments}
b=(I-T_R)^{-1}\one,\qquad
d=(I-T_R)^{-1}(2b-\one).
\end{equation}
Use zero waiting at the center. The layer distribution at the end of a center-started window is the first row of $e^{8.2G}$. The complete cycle length $C=8.2+\delta H$ therefore has certified bounds
\begin{align}\label{eq:cyclemoments}
28.3219977310&<\E C<28.3219977311,\\
483.2705645933&<\Var C<483.2705645934.\notag
\end{align}
The original hidden state is arbitrary. Let $J_0$ be the number of grid steps in the first search and $H_0=\delta J_0$ its physical waiting time. Maximizing the first two hitting moments over the initial layer controls $H_0$ uniformly. The time when window $m$ completes is
\[
T_m=H_0+\sum_{i=1}^{m-1}C_i+8.2.
\]
The strong Markov property at the first center makes its later cycles independent of the initial wait. At $m=110000$, the certified bounds are
\[
\E T_m<3115423.178318,\qquad
\Var T_m<53160322.425134.
\]
The one-sided second-moment inequality gives
\begin{equation}\label{eq:deadlinebound}
\Pr(T_m>3500000)<0.000359306705.
\end{equation}
Adding this failure probability to the score crossing bound gives a strict probability of correct decision above $0.953699$ for either candidate, uniformly over its initial state. An abstention is included as failure to make a correct decision in this probability statement. The finer certified lower endpoint is approximately $0.953700075425$.

\subsection{Record generation, comparisons and cost}
The experiment uses 256 independent records per candidate and seed base 2026121500000, disjoint from the earlier tests. The generator samples the joint law of $(w_8,w_{8.2},K_{8.2})$ and the subsequent center wait conditional on $K_{8.2}$. This preserves within-cycle score--wait dependence. The saved records contain 31641465 complete equilibrium windows and 31642651 complete driven windows, for 63284116 windows in total. A separate audit checks the observation kernel against high-precision exponentials, waiting-time laws, replay seeds, and every one of the 2048 record/deadline prefixes.

All methods use the same complete windows at the same deadline. Raw fourth moments and the variance-controlled fourth score are compared with the second-moment mean, mean absolute increment, and full-$U$ marginal product score. The last method uses all information in the marginal $U$ distribution at a fixed count. At a physical deadline it omits the waits and terminal censoring and is not the full timed-record likelihood. These distinctions also apply when one method obtains all 512 empirical decisions correctly.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{R15_benchmark.pdf}
\caption{Identical-record comparisons for the periodic pair. Intervals at each point have 95\% coverage: the pooled equal-prior accuracy combines two model-specific 97.5\% Clopper--Pearson intervals by Bonferroni. They are not simultaneous confidence bands for the complete curves. The theoretical certificate separately gives a uniform lower probability of correct decision at its specified deadline.}\label{fig:recordcomparison}
\end{figure}

Each complete window requires two quantitative readings. Binary center checks include the first check and the complete initial wait. At deadline 3500000 the median count is 123604 complete windows, requiring at least 247208 quantitative readings. The unfinished window adds at most one further reading. The median binary-check count lies between 12432196 and 12432237; at most 41 checks of uncertainty remain because the final unfinished window is not saved. These costs are reported separately from polynomial degree and model time. The data do not provide an experimental time calibration or detector model.

The archived manifest links the arithmetic certificates to the frozen parameter file and code hashes.

\section{Fourth-score benchmark and observation costs}\label{sec:earlierbenchmark}

Table~\ref{tab:periodicbenchmark} compares the models on the records from Section~\ref{sec:recordproof}, using the same observation deadlines.

\begin{table}[htbp]
\centering\small
\caption{Equal-prior empirical accuracy on the 512 records shown in Fig.~\ref{fig:recordcomparison}, at equal physical deadlines. Entries are percentages. The certified fourth-order rule abstains at the first three budgets; its final result is 510/512.}\label{tab:periodicbenchmark}
\begin{tabular}{lrrrr}\toprule
Method & $0.5\times10^6$ &$10^6$ &$2\times10^6$ &$3.5\times10^6$\\\midrule
Second-moment mean &51.37&50.78&49.22&49.80\\
Mean absolute increment &66.41&73.05&81.64&88.87\\
Raw fourth moment &75.59&81.45&88.48&93.95\\
Controlled fourth score &86.52&94.53&99.02&99.61\\
Full-$U$ marginal product score &92.19&97.07&99.80&100.00\\\bottomrule
\end{tabular}
\end{table}

The empirical 99.61\% is distinct from the uniform probability guarantee in main Eq.~(12). The center record alone has exactly the same law for common initial layer preparation, so its equal-prior optimum accuracy is $1/2$. Equality of $\E U$ does not make the sample mean's entire sampling distribution identical: its variance and other fluctuations can encode higher-order information. The full-$U$ marginal product score classified all 512 records correctly in this finite sample. Section~\ref{sec:recordproof} specifies how the score uses the observation windows and which time information it omits.

Section~\ref{sec:recordproof} gives the quantitative readings and binary center checks needed for these records, including the uncertainty from the unsaved final window.

Main Theorem~2 establishes the first separating \emph{signed polynomial population moment}. The absolute increment and the distribution of a squared increment are legitimate alternatives and are shown explicitly. The common intercell structure and rate are also specified assumptions: changing that rate leaves all closed-cell records unchanged while changing free diffusion. Confined data therefore do not recover an arbitrary unknown continuation beyond the walls.

\section{Parameter accuracy and noisy current readings}\label{sec:robustness}
The exact matching identities and the reliability of a fixed decision rule require separate checks. We keep the preceding read times and original score fixed when perturbing rates. These checks use deterministic transition kernels and rational interval bounds; the noise experiments below use separately frozen, new random seeds.

\subsection{Which rate errors preserve the moment separation?}
The identity $Q_Hh=Q_H^{\mathsf T}h=-Ch$, with $C=c_1+c_2$, explains the relevant distinction. Changing only the driven middle rate from $r_\star$ to $r_\star+\delta r$ preserves the complete center-indicator law for a common initial layer distribution. For readings at and after the first observed center, it preserves all confined signed polynomial moments through degree three. It generally changes the free diffusion coefficient, whose exact equality is asserted only at the algebraic parameter. For every $|\delta r|\le0.1$, a separate interval calculation verifies the original score's wrong-direction exponential moment below $0.9999722$. The unchanged center clock then gives a probability of correct decision above $95.26\%$ by the same deadline $3.5\times10^6$. This neighborhood concerns classification; it does not assert the same ordering of the free fourth rates throughout the interval.

In contrast, multiply only the driven $c_1,c_2$ by $1+\eta$, leaving the equilibrium candidate and the layer-transition rates fixed and resetting every diagonal to minus its total exit rate. In particular, the two outer hidden diagonal entries become $-C$ instead of $-2$. The candidates now have different $C$. Every nonzero feasible $\eta$ produces a second-moment difference for the prescribed window; at $\eta=0.01$, $\E_D U-\E_E U\simeq0.001259$. The original fourth-order rule still has the preceding $95.26\%$ deadline guarantee throughout $|\eta|\le0.005$, by a uniform interval calculation. Larger discrepancies require recalibration. At $\eta=0.20$, the unchanged fourth-order rule has driven-side error probability greater than $0.19908$ at the original deadline, whereas a candidate-calibrated second-moment threshold has error-or-insufficiency probability less than $0.000359310$ for each model. The latter comparison diagnoses use of a frozen threshold outside its calibrated model, rather than a universal ranking of optimally recalibrated procedures. The two certified neighborhoods are separate perturbation families, not a joint parameter box. Supplemental Section~\ref{sec:robustnessproof} gives the certificates and the unchanged-observation assumptions.

\subsection{Noise in both center detection and numerical readout}
For integer current levels with known unit spacing and zero offset, let a queried grid reading be $Y_j=w_{j/5}+\epsilon_j$, where each marginal error is Gaussian with standard deviation $\sigma$. Cache at most one reading per grid point and round it to the nearest integer before both center detection and quantitative use. Until $T=3.5\times10^6$ there are at most $17{,}500{,}001$ potential grid points. On the event $|\epsilon_j|<1/2$ at all these points, the entire adaptive procedure agrees with the noise-free one, including all center labels and accepted windows. Hence
\begin{equation}\label{eq:roundingbound}
 P(\text{no correct decision by }T)
 \le 0.046299924575
 +(17{,}500{,}001)\,2\Phi[-1/(2\sigma)].
\end{equation}
At $\sigma=0.075$, a rational Mills-tail bound gives a correct-decision probability greater than $0.95322$. This guarantee uses the same noisy channel for both tasks and includes the initial search for a center. Independence between different readout errors is unnecessary for this union bound. It requires the stated discrete calibration; it does not certify continuous signals with an unknown offset or scale. The same coupling combines with either one of the two separate parameter neighborhoods above to give a joint correct-decision probability greater than $0.95218$ at this noise level. It does not combine the two rate perturbations into a joint parameter box.

\subsection{Continuous readouts with accurate center labels}
A different protocol assumes accurate binary center labels and fresh independent $N(0,\sigma^2)$ errors in the two numerical readings. The noise standard deviation is a known calibrated quantity common to both candidates; uncertainty from estimating it with test records is not included in the certificate. For their difference $X=V+\xi$, put $v=2\sigma^2$. The unbiased correction of the normalized original score is
\begin{equation}\label{eq:hermite-score}
\begin{aligned}
 H_v(X)&=X^4-(3+6v)X^2+3v^2+3v+0.4005,\\
 \E H_v(X)&=\E[V^4-3V^2+0.4005].
\end{aligned}
\end{equation}
Common additive noise preserves equality of lower population moments at the specified true-center times. Nevertheless, for every $\sigma>0$ the positive exponential moment of $H_v$ diverges, so the original exponential certificate cannot be reused. We instead use the bounded score $C_v=\min(H_v,B)$, with a threshold computed from the two model distributions. Both $B$ and the threshold are frozen before the noisy experiments. The score is a calibrated bounded function, not an unbiased fourth cumulant.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$\sigma$ & $B$ & Required $m$ & Deadline $T$ & Certified $P_{\rm correct}$ & First-$m$ correct\\
\midrule
0    & 5  & 75,000    & $3.5\times10^6$ & $>0.96171$ & 253/256\\
0.05 & 5  & 78,000    & $3.5\times10^6$ & $>0.96232$ & 256/256\\
0.10 & 6  & 84,000    & $3.5\times10^6$ & $>0.96169$ & 255/256\\
0.20 & 8  & 117,000   & $3.5\times10^6$ & $>0.95983$ & 251/256\\
0.30 & 12 & 221,000   & $7.0\times10^6$ & $>0.96135$ & 255/256\\
0.50 & 64 & 1,200,000 & $3.5\times10^7$ & $>0.96069$ & 255/256\\
\bottomrule
\end{tabular}
\caption{Noise-aware bounded-score protocol with accurate center labels. The probability bound includes insufficient windows and arbitrary initial hidden state through the true-center clock. The last column is a different, fixed-first-$m$ experiment: 128 independent window records per candidate at each noise level. It does not measure deadline completion. Budgets vary with $\sigma$; no optimality of these sufficient budgets is asserted.}\label{tab:noise}
\end{table}

Integer interval integration of the Gaussian mixtures and a Bernstein--Ville bound give the finite-record guarantees in Table~\ref{tab:noise}. The new simulations comprise 1,536 records and 454,400,000 independent regenerative windows. Reusing the uncorrected original score gives 128/256 correct classifications at each of $\sigma=0.1,0.2,0.3,0.5$, because the bias moves both population means to the same side of zero. Noise correction restores the mean separation, and clipping controls the contribution of rare large readings. Accurate center labels are an additional assumption in this continuous protocol; the preceding same-channel rounding result provides a separate guarantee when center labels are also noisy. Neither protocol changes the scope of the noise-free polynomial-moment separation theorem.

\section{Robustness certificates and noisy-score validation}\label{sec:robustnessproof}
The rate and observation perturbations in this section refer only to the 25-state construction of the main article. They do not enlarge the unknown-wall class of the charge-chain example. All calibration is model based. No test-record labels enter the parameter intervals, clipping levels, thresholds or budgets.

\subsection{Separate parameter neighborhoods}
Let $C=c_1+c_2$ and $h=(-1,0,0,1)^{\mathsf T}$. Extend the hidden generator in the main article to variable $C$ by setting each diagonal to minus its row's off-diagonal sum; the two outer entries are then $-C$. This gives
\[
 Q_Hh=Q_H^{\mathsf T}h=-Ch.
\]
The middle-edge rate $r$ does not occur in this identity. Changing $r$ alone preserves the center-indicator law for a common initial layer distribution. The moment argument applies to signed polynomial moments of total degree at most three for readings at and after the first observed center. Exact matching of the free diffusivity instead uses the algebraic condition on $r_\star$ and is not asserted after this perturbation. The verification script \texttt{parameter\_certificate.py} encloses the two wrong-direction score moment-generating functions uniformly over $\delta r\in[-1/10,1/10]$. The driven upper bound is $0.9999720900851$, and the equilibrium upper bound is $0.9999719967046$. Both are below $\rho_0=0.9999722$. The completion bound is unchanged, since the layer generator is unchanged. Therefore
\[
 P(\text{wrong decision or insufficient windows by }3.5\times10^6)
 \le \rho_0^{110000}+0.000359306705<0.047341.
\]
The same cap is verified, by a partition into 100 rational intervals, when only the driven $c_1,c_2$ are multiplied by $1+\eta$ with $|\eta|\le1/200$. This second neighborhood preserves the clock but no longer exactly matches the second moment. These statements apply to one perturbation at a time.

For a positive discrepancy $\eta$, the hidden linear mode decays at a larger rate in the driven model. Conditional on the common layer path, the contribution to the two-time covariance while remaining in the same excursion is proportional to $e^{-C\Delta}$. Its coefficient is strictly positive at the specified read times. Thus any nonzero feasible discrepancy in $C$ changes $\E U$. A common change of $C$ in both models preserves low-degree matching, although the original fourth-score threshold can still lose calibration. Symmetric changes only at the physical wall need not preserve the autonomous layer process and are not covered by these neighborhoods.

An explicit failure check at driven $\eta=1/5$ gives
\[
 -24.865211807<\E_D Z<-24.865211806.
\]
With $\lambda=161/10^9$, the positive-direction moment-generating function is below $0.999997977791886$. The same exponential-supermartingale argument, now applied to a \emph{correct} positive crossing, bounds the probability of any correct frozen-score decision after 110000 windows by $0.800560544$. Subtracting the completion-failure bound yields
\[
 P_D(\text{wrong frozen-score decision at }T)>0.19908014.
\]
For the same perturbed candidates, the independently calibrated second-moment threshold $0.2935699$ gives a per-model wrong-crossing bound below $2.919297\times10^{-9}$. Its total error-or-insufficiency probability is below $0.000359310$ at the same deadline. This is a direct test of the old threshold outside its calibration, not a comparison against a newly optimized quartic rule. All these displayed bounds use outward-rounded rational arithmetic. The additional floating-point parameter scans are sensitivity diagnostics, separately labelled in the archive.

\subsection{Complete coupling for noisy center detection}
Define potential errors $\epsilon_j$ on the entire grid $j/5$, $0\le j\le17{,}500{,}000$. At a queried time use one cached numerical reading and decode the nearest integer. There are no half-integer ties with positive probability under Gaussian marginal errors. On the event
\[
 A=\bigcap_{j=0}^{17{,}500{,}000}\{|\epsilon_j|<1/2\},
\]
each decoded value equals the underlying integer current. Induction over successive queries shows that the noisy and noise-free policies choose the same next query, center label, window, end time and score. This includes the first center search and false-center errors that could otherwise change all later observation times. Hence the noisy bad event is contained in the union of the noise-free bad event and $A^{\mathsf c}$. No independence between errors, or between $A$ and the latent trajectory, is required for this containment or the ensuing union bound.

For $\sigma=3/40$, $z=(1/2)/\sigma=20/3$ and
\[
 2\Phi(-z)<\sqrt{2/\pi}\,e^{-z^2/2}/z
 <\frac{49}{60z}\left(\sum_{k=0}^{256}\frac{(z^2/2)^k}{k!}\right)^{-1}.
\]
Here $\pi>3$ and $(49/60)^2>2/3$ justify the last prefactor, and the positive Taylor sum underestimates the exponential. Exact rational calculation gives
\[
 P(A^{\mathsf c})<0.000478834767,\qquad
 P(\text{noisy bad event})<0.046778759342.
\]
Thus the probability of a correct decision by the deadline exceeds $0.95322$. The calculation is implemented in \texttt{rounding\_certificate.py}. Rounding is a nonlinear decoder; this finite-record coupling does not assert exact low-degree matching under a noisy center-selection rule.

The latent correct-decision bound is uniform throughout either the middle-rate neighborhood or the separate driven-total-rate neighborhood above. Applying the identical error event $A^{\mathsf c}$ to that uniform bound gives
\[
\inf_{\text{either separate rate family}}
P(\text{correct noisy decision by }3.5\times10^6)>0.95218
\]
when $\sigma=0.075$. The rational calculation is recorded in \path{joint_parameter_noise_certificate.py}. It permits one of the two rate discrepancies together with readout noise, not both rate discrepancies simultaneously, and does not concern the accurate-center clipped-score protocol below.

\subsection{Gaussian polynomial correction and exponential failure}
Write the true increment as $V$ and its noisy value as $X=V+\xi$, with $\xi\sim N(0,v)$, $v=2\sigma^2$, independent of the transport and fresh for each window. The common noise variance is assumed known from calibration; its estimation uncertainty is not part of these bounds. Conditional Gaussian moments yield
\[
 \E(X^2\mid V)=V^2+v,\qquad
 \E(X^4\mid V)=V^4+6vV^2+3v^2.
\]
Consequently $X^2-v$ and $X^4-6vX^2+3v^2$ are unbiased second- and fourth-moment corrections, and the polynomial $H_v$ in Section~\ref{sec:robustness} has the stated mean. Expanding any polynomial of total degree at most three in the noisy readings shows that its mean is a common linear combination of latent moments of at most the same degree. This proves preservation of lower population-moment matching when the center selection uses accurate labels and the noise law is common and independent.

The uncorrected normalized score $X^4-3X^2+0.4005$ has bias
\[
 b(v)=v(6\E V^2-3)+3v^2,
\]
which is common to both candidates but is not removed by the old zero threshold. At $\sigma=0.1$, the bias is about $-0.02502615$, larger in magnitude than either original mean margin. Both means then become negative. At $\sigma=0.5$, both become positive.

Although $H_v$ is unbiased, for every $\lambda>0$ and $v>0$,
\[
 \E\exp[\lambda H_v(X)]=\infty.
\]
Indeed, even one Gaussian component of the finite mixture has a strictly positive weight, and its density multiplied by $\exp[\lambda H_v(x)]$ has exponent $\lambda x^4+O(x^2)$ as $|x|\to\infty$. Its integral diverges. The original positive exponential certificate is therefore inapplicable; increasing numerical integration cutoffs would not repair it.

\subsection{Bounded score and an all-prefix certificate}
Let $C_v(x)=\min(H_v(x),B)$ and choose a deterministic threshold $\theta$ between its two population means. Since
\[
 L_v=3v^2+3v+0.4005-\frac{(3+6v)^2}{4}
\]
is the global minimum of $H_v$, the score lies in $[L_v,B]$. Set $R=B-L_v$, and let $a>0$ be a certified lower bound on both mean margins from $\theta$, and $s^2$ a certified upper bound on both variances. For either wrong-direction centered sum, Bernstein's conditional moment bound gives
\[
 \log\E e^{\lambda(\text{wrong-direction }(C_v-\theta))}
 \le-\lambda a+\frac{\lambda^2s^2}{2(1-\lambda R/3)}.
\]
With $\lambda=a/(s^2+Ra/3)$ the right side is
\[
 -c,\qquad c=\frac{a^2}{2(s^2+Ra/3)}>0.
\]
The exponential process normalized by $e^{-cn}$ is a nonnegative supermartingale. A wrong decision at any complete prefix $n\ge m$ requires this process to cross $e^{cm}$, so its probability is at most $e^{-cm}$. This covers a random number of completed windows at a fixed deadline without assuming independence of scores and cycle durations.

The law of the latent squared increment is supported on $\{0,1,4,9,16,25,36\}$. Since $C_v$ is even, its Gaussian mixture moments can be calculated using means $0,1,2,3,4,5,6$ and variance $v$. The cap equation has a positive root in $x^2$, so the polynomial part is integrated on a finite symmetric interval and the tails contribute the constant $B$. Gaussian interval moments follow from integration by parts. \texttt{noise\_certificate.py} encloses these integrals by integer interval arithmetic: roots are enclosed rationally; exponentials use positive Taylor series with a geometric tail; normal probabilities use a Taylor remainder or a Mills bound. The omitted latent probability and the uncertainty in the algebraic parameter are retained. The corresponding untruncated variance is computed from moments through order eight.

For $\sigma=0,0.05,0.1,0.2,0.3,0.5$, respectively, the frozen pairs $(B,\theta)$ are
\[
\begin{gathered}
 (5,-0.005979),\quad (5,-0.010219),\quad (6,-0.013366),\\
 (8,-0.021585),\quad (12,-0.028064),\quad (64,-0.018462).
\end{gathered}
\]
The wrong-crossing bounds, uniform over every prefix with at least $m$ windows, are all below $0.038740$ for the budgets in Table~\ref{tab:noise}. At $\sigma=0.2$, for example, $m=117000$ gives a score-error bound below $0.038538427$. The unchanged true-center cycle moments bound the mean completion time by $3{,}313{,}697.284444$ and its variance by $56{,}543{,}699.647853$. Cantelli's inequality at $T=3.5\times10^6$ gives insufficiency probability below $0.001626444$. Their sum is below $0.040164871$, proving the reported correct-decision bound. This argument requires accurate center labels; it is separate from the complete noisy-label coupling above.

\subsection{Fresh fixed-budget validation}
The Gaussian score rules were frozen before simulation, followed by a separate seed and replicate plan. For each of six noise levels, 128 independent records per candidate were generated using exactly the first $m$ regenerative windows. A window first draws $U$ from the frozen seven-point law, then evaluates the even scores at $\sqrt U+\sqrt v\,G$ with a fresh standard Gaussian $G$. This is the exact score-marginal construction up to the documented floating-point probability representation. It does not simulate microscopic hidden jumps, center-label errors or completion times. It produced 1,536 independent records and 454,400,000 windows, with all per-record seed, count, score, variance and stream-checksum summaries retained. The model law, rules, source, seeds and compiler are hashed in the verification record.

\begin{figure}[htbp]
\centering\includegraphics[width=\textwidth]{R16_noise_summary.pdf}
\caption{Independent fixed-first-$m$ tests of the Gaussian readout protocol with accurate center labels. Each noise level uses the budget shown on the right, calibrated from deterministic population bounds before simulation. The uncorrected score's failure at higher noise follows from its common mean shift; the corrected polynomial and bounded score use the same simulated observations. These empirical fractions do not measure the separate deadline-completion probability.}\label{fig:noisesummary}
\end{figure}

\section{Visible path classes, hidden entropy production, and one-bit inversion}\label{sec:hiddenfamilyproof}
This section proves main Theorem~3 and the recovery formulas of main Section~4. The finite graph, position map, layer rates and center reset are fixed throughout. All hidden labels are treated as even under ordinary time reversal. No assertion here requires a physical assignment of energy or temperature to the graph.

\subsection{A similarity preserving every position projection}
Write $d=c_1-c_2$, $u=h^2-1/2$, $v=(0,1,-1,0)^T$ and
\[
\alpha=2d+4a,\quad \beta=d-2a,\quad P=\alpha\beta.
\]
In the function basis $(\one,h,u,v)$ the hidden generator is
\begin{equation}\label{eq:familyblock}
\operatorname{diag}(0,-2,B),\qquad
B=\begin{pmatrix}-4&\alpha\\\beta&-2-2r\end{pmatrix}.
\end{equation}
Consider two legal parameter points with the same $P\ne0,r$. Both $\alpha,\beta$ are nonzero. For $s=\alpha'/\alpha$, set
\begin{equation}\label{eq:familysimilarity}
T_4=I+\frac{s-1}{2}vv^T.
\end{equation}
It fixes $\one,h,u$ and multiplies $v$ by $s$. Since $\alpha'=s\alpha$ and $\beta'=\beta/s$, direct multiplication gives $Q_HT_4=T_4Q_H'$. Extend this to the cell by $T=\operatorname{diag}(1,T_4,\ldots,T_4)$, with one block for each of the six noncentral layer--sign combinations. Interlayer maps are scalar multiples of the hidden identity, center departures are uniform, and the column for return to the center is constant. Hence
\begin{equation}\label{eq:fullfamilysimilarity}
QT=TQ',\qquad T\one=\one,\qquad \pi T=\pi,\qquad e_c^TT=e_c^T.
\end{equation}

Let $D_z$ be the diagonal projector onto readout value $z$. The only states mixed by $T$ are the two middle hidden states within a layer and sign, whose readouts coincide. Therefore $TD_z=D_zT$ for every $z$. For any common initial row distribution satisfying $\mu T=\mu$, the cylinder probability is
\[
\mu e^{t_1Q}D_{z_1}e^{(t_2-t_1)Q}D_{z_2}
\cdots e^{(t_m-t_{m-1})Q}D_{z_m}\one.
\]
Substitution of $e^{tQ}=Te^{tQ'}T^{-1}$ cancels all similarities and gives the corresponding probability under $Q'$. This proves equality of every finite-dimensional visible distribution, and hence of the visible path laws for these nonexplosive continuous-time chains. The matrix $T$ need not preserve positivity: it is used only for an identity between probabilities generated by the two legal Markov generators.

The required initial condition holds at the center, at either unique endpoint, under $\pi$, and whenever the initial weights of $M_1,M_2$ agree within each layer and sign. The strong Markov property gives the same conclusion for the suffix beginning at the first observed center. An arbitrary hidden pure state before this preparation need not satisfy it: from $(3,+,M_1)$, the initial derivative of $\E w_t^2$ is $2(c_1-a)$, which differs between $D$ and its reversible counterpart $S$.

Both endpoint rows and columns are fixed by $T$. A common intercell connection, including its displacement-counting factors, therefore commutes with the repeated block similarity. The diagonal physical-position gauge commutes as well, because only states at the same position are mixed. This proves equality of free physical position paths under the stated common preparations with an independent common initial cell coordinate, or more generally a common joint initial law invariant under the cellwise similarity. Equivalently, on the infinite graph the repeated $T,T^{-1}$ are bounded operators and the jump rates are uniformly bounded, so the generator intertwining extends to the nonexplosive semigroups. The invariant phase distribution is normalizable; a stationary position distribution on the unbounded graph is not being asserted.

\subsection{The exceptional class \texorpdfstring{$P=0$}{P=0} and necessity}
At any legal $P=0$ point, positivity of all allowed rates is strict. Approximate this point by legal points with $P_n>0$ and fixed $r$. Each approximating point is visibly equivalent to the reversible point $a_n'=0,d_n'=\sqrt{P_n/2}$ at the same $r$. Semigroups and cylinder probabilities are continuous in the rates, so the limiting $P=0$ point is visibly equivalent to $d=a=0$ at that $r$.
At $d=a=0$, lump $M_1,M_2$ together. The hidden quotient is
\begin{equation}\label{eq:P0quotient}
\begin{pmatrix}-2&2&0\\1&-2&1\\0&2&-2\end{pmatrix},
\end{equation}
independent of $r$. This is a strong lumping that preserves all visible readouts and the center reset. The full quotient has 19 states and the common seam is also preserved. Thus every legal $P=0$ point, including points with different $r$, belongs to one visible class.

For necessity in the reflected model, let
$M(s,t)=\E_c[(w_{s+t}-w_s)^4]$ for fixed $s>0$. The common linear hidden mode and the center reset give, for any two family members,
\begin{equation}\label{eq:familyfourthcurve}
\Delta M(s,t)=\frac32[e^{sG}]_{03}[e^{tG_R}]_{33}\Delta f(t),
\qquad f(t)=[e^{tB}]_{11},
\end{equation}
where $G$ and $G_R$ are those of Eq.~\eqref{eq:layerG}. This follows from the same decomposition as Eq.~\eqref{eq:wallfourthformula}: only the $u$--$u$ correlation differs. The common prefactor is positive for $s,t>0$. Equality of the position laws therefore implies equality of $f$. The first four derivatives are
\[
f(0)=1,\quad f'(0)=-4,\quad f''(0)=16+P,\quad
f'''(0)=-64-(10+2r)P.
\]
They determine $P$, and, for $P\ne0$, determine
\[
r=-5-\frac{f'''(0)+64}{2P}.
\]
When $P=0$, the block is triangular and $f(t)=e^{-4t}$. These observations establish the claimed exact partition. For stationary reflected records, conditioning on $w_0=0$, an event of probability $1/15$ identifying the unique center, supplies the same center-start law. No finite-record rate of estimating these derivatives is part of this identification argument.

The stationary reversed cell generator is
\begin{equation}\label{eq:familyreversal}
Q^*=\operatorname{diag}(\pi)^{-1}Q^T\operatorname{diag}(\pi)
=Q(d,-a,r).
\end{equation}
The layer edges already balance and each hidden layer has uniform weights. Reversal preserves $P,r$, so the theorem identifies the forward and reversed stationary position laws. In particular the visible path's time-reversal relative entropy is zero even in a class whose entropy production has a positive minimum within this fixed family.

\subsection{Entropy production and its exact feasible range}
For a uniform isolated hidden chain, the unordered edge currents on $L$--$M_1$, $L$--$M_2$, $M_1$--$M_2$, $M_1$--$U$, $M_2$--$U$ are respectively
\[
a/2,\quad -a/2,\quad a,\quad -a/2,\quad a/2.
\]
Their sum against the corresponding log rate ratios is
\[
a\log\frac{(c_1+a)(c_2+a)(r+2a)}
{(c_1-a)(c_2-a)(r-2a)}.
\]
The total noncentral stationary mass is $14/15$. The layer-transition edges and the common symmetric link between cells obey detailed balance. Since
\[
(c_1\pm a)(c_2\pm a)=1-P/8\pm2a,
\]
main Eq.~(19) follows. It is an even function of $a$ and does not depend on the sign of $d$.

Fix $P,r$ and put $x=|a|$, $b=1-P/8$. The real-valued relation
$d^2=P/2+4x^2$ requires $x\ge x_0=\sqrt{\max(0,-P/8)}$. Positivity of the side rates is
$x+|d|/2<1$, and positivity of the middle edge rates is $2x<r$.
These conditions are equivalent to
\begin{equation}\label{eq:fullfeasiblefamily}
-8<P<8,\qquad r>2x_0,\qquad
x_0\le x<\tfrac12\min(b,r).
\end{equation}
For $P<0$, $b=1+x_0^2$ and $b/2-x_0=(1-x_0)^2/2>0$, so the lower endpoint is legal; its parameter is $d=0$. For positive $x$ in this interval,
\begin{equation}\label{eq:entropyderivative}
\frac{15}{14}\Sigma'(x)=
\log\frac{(b+2x)(r+2x)}{(b-2x)(r-2x)}
+\frac{4bx}{b^2-4x^2}+\frac{4rx}{r^2-4x^2}>0.
\end{equation}
As $x$ approaches the upper endpoint, at least one denominator in the logarithm tends to zero and $x$ tends to a positive number; hence $\Sigma\to\infty$. Continuity proves that every finite value in $[\Sigma(x_0),\infty)$ is attained with all rates positive. At $P\ge0$, $x_0=0$ and the lower endpoint is reversible. At $P<0$, $x_0>0$ and the minimum is strictly positive. These are statements within Eq.~\eqref{eq:fullfeasiblefamily}; they do not classify hidden realizations outside the fixed graph and rate parametrization.

For the driven candidate, $P=4018/625$, so $b=491/2500$. Because $r_\star>b$, the legal interval is $0\le x<491/5000$. The point $a=0,d=\sqrt{8036/625}$ gives main Eq.~(18). It is detailed balanced and has the same visible path law as $D$, while $\Sigma_D=0.1878497162030857\ldots$ and $\Sigma_S=0$. Equality of the full specified free path laws implies equality of all free cumulants, including the values reported in the main text.

\subsection{Endpoint kernels and the group-inverse calculation}
Let $Q$ be the closed-cell generator, $\Pi=\one\pi$ and
\begin{equation}\label{eq:deviationmatrix}
Z=(\Pi-Q)^{-1}-\Pi=\int_0^\infty(e^{tQ}-\Pi)\,dt.
\end{equation}
Irreducibility of the finite cell gives exponential convergence and convergence of the time-weighted integral. For $\delta=e_A-e_B$, reflection exchanges the endpoints and $\pi_A=\pi_B$, giving
\begin{align}\label{eq:endpointdeviation}
R_0&=\delta^TZ\delta
=2\int_0^\infty[p_{AA}(t)-p_{AB}(t)]\,dt,\notag\\
R_1&=-\delta^TZ^2\delta
=-2\int_0^\infty t[p_{AA}(t)-p_{AB}(t)]\,dt,\\
h_0&=Z_{AB}=\int_0^\infty[p_{AB}(t)-\pi_A]\,dt.\notag
\end{align}
Thus $R_0=R(0)$ and $R_1=R'(0)$ in Eq.~\eqref{eq:cellR}. The cross-branch kernel requires a center reset, and its constant resolvent term is the common $h_0=-376/225$. Substitution into the rank-one seam equation~\eqref{eq:seamdeterminant} gives main Eq.~(15). The local $R_1$ is denoted $R_0\prime$ in the main text. This derivation uses population kernels and a specified physical continuation; no extrapolation to an unknown exterior network is involved.

\subsection{Stationary correlations of one internal bit}
In the reflected stationary cell let $\mathsf A=\one_{\{|w|=3\}}$ and $\mathsf B=\one_{\{K>0,H=M_1\}}$. Define $F(t)=\E[\mathsf A_0\mathsf B_t]$, $F_{\rm rev}(t)=\E[\mathsf B_0\mathsf A_t]$, and $C(t)=\E[\mathsf B_0\mathsf B_t]$. For any observables $f,g$,
$[\E_\pi f(X_0)g(X_t)]'_{0+}=\langle f,Qg\rangle_\pi$.
Only $U\to M_1$ at the two outer endpoints contributes to the first cross derivative, giving
\[
F'(0+)=\frac{2(c_1+a)}{15}.
\]
Only $M_1\to U$ in the outer layer contributes to the reverse cross derivative, giving
\[
F_{\rm rev}'(0+)=\frac{2(c_1-a)}{15}.
\]
The bit has stationary mean $7/30$. The rate for leaving the hidden state $M_1$ is $2c_1+r$, independent of $a$. Additionally, at layer 1 the bit is erased on return to the center: its two states have total stationary mass $1/30$ and exit rate $1/2$. Therefore
\begin{equation}\label{eq:bitautoderivative}
C'(0+)=-\frac7{30}(2c_1+r)-\frac1{60}.
\end{equation}
Solving these three identities yields main Eq.~(22), with no division by $P$. Thus the extra flag resolves the $P=0$ degeneracy as well as the generic classes.

Suppose each recorded bit is flipped with known probability $q<1/2$, independently at every reading and independently of the process. Write $\eta=1-2q$. Conditional on the true state, its recorded mean is $q+\eta\mathsf B$. For distinct observation times,
\begin{align}\label{eq:bitnoisecorrection}
\widetilde F(t)&=q\E\mathsf A+\eta F(t),\notag\\
\widetilde F_{\rm rev}(t)&=q\E\mathsf A+\eta F_{\rm rev}(t),\\
\widetilde C(t)&=q^2+2q\eta(7/30)+\eta^2C(t),\notag
\end{align}
where $\E\mathsf A=2/15$. Hence the cross slopes scale by $\eta$ and the autocorrelation slope by $\eta^2$. Its derivative is taken using the $t>0$ continuation in Eq.~\eqref{eq:bitnoisecorrection}. At $t=0$ a single observed bit obeys $\widetilde{\mathsf B}^{2}=\widetilde{\mathsf B}$; this different same-reading value must not be used as that continuation's intercept.

For completeness, the entire antisymmetric correlation has the form
\begin{equation}\label{eq:bitantisymmetriccurve}
F(t)-F_{\rm rev}(t)=\frac{4a}{15}[e^{tG_R}\one]_3
\left[\exp\!\left(t\begin{pmatrix}-4&1\\P&-2-2r\end{pmatrix}\right)\right]_{12}.
\end{equation}
To obtain it, decompose $e_U=\one/4+h/2+u/2$ and
$e_{M_1}=\one/4-u/2+v/2$ in the hidden basis. The two hidden transition probabilities have difference
$[e^{tQ_H}]_{U,M_1}-[e^{tQ_H}]_{M_1,U}
=2a[e^{t\widehat B}]_{12}$, with $\widehat B$ the matrix in Eq.~\eqref{eq:bitantisymmetriccurve}. A center visit removes this correlation; survival of the layer excursion gives the remaining factor. For candidate $D$ at $t=1/5$, the expression is approximately $0.001858484666699$; it vanishes for $E,S$. Independent bit error multiplies it by $1-2q$.

Any stationary detailed-balanced Markov realization has a self-adjoint semigroup in its stationary inner product. For time-even observables this implies
\[
\E[\mathsf A_0\mathsf B_t]
=\langle\mathsf A,e^{tQ}\mathsf B\rangle_\pi
=\langle\mathsf B,e^{tQ}\mathsf A\rangle_\pi
=\E[\mathsf B_0\mathsf A_t].
\]
Thus a nonzero antisymmetric correlation is an equilibrium exclusion witness for the augmented stationary observations, beyond choosing among the three listed candidates. The quantitative entropy inversion still assumes the fixed family. A transient center-start asymmetry does not have this stationary interpretation, and a finite empirical witness requires its own confidence bound.

\subsection{Independent reproducibility audit}
The independent program \texttt{pathlaw\_audit.py} constructs the full generator from symmetric edges and two oriented hidden triangles rather than importing the original diagnostic code. Exact symbolic algebra checks the stationary weights, generic similarity, all seven position projectors, endpoint and tilted-seam invariance, the 19-state $P=0$ quotient, ordinary reversal, fourth-kernel derivatives, and all three bit-slope inversion identities.
Supporting numerical checks enumerate every three-time position word for positive, negative and zero $P$, including $P=0$ examples with different $r$, from center and stationary preparations. A common hidden pure-state preparation instead produces a nonzero discrepancy, confirming the initial-state restriction. A separate recursion differentiates the full 25-state tilted generator using the actual $0,\pm1$ physical jump marks. Across 11 parameter points and three seam rates, its diffusion and fourth rates agree with the endpoint group-inverse formulas to numerical precision (maximum fourth-rate discrepancy below $7\times10^{-14}$). These floating-point comparisons support implementation correctness; they are not interval probability certificates. The exact identities and proof provide the structural claims, and separate arithmetic certificates provide finite-record error guarantees.

\section{A uniform truncation bound for the endpoint integrals}
\label{sec:endpointtailR17}

Here $R_0'$ is defined in main Eq.~(14). This section controls deterministic infinite-time tails in the common-layer
25-state family. It is separate from finite-sample estimation and numerical
quadrature on a finite interval. Let $A$ and $B$ be the unique states with
readouts $+3$ and $-3$, respectively, and write $p_{ij}(t)=[e^{tQ}]_{ij}$.
The common layer generator is
\[
G=\begin{pmatrix}
-1&1&0&0\\
1/2&-3/2&1&0\\
0&1/2&-3/2&1\\
0&0&1/2&-1/2
\end{pmatrix}.
\]
Let $S_3(t)=\Pr_3(\tau_0>t)$ be its survival probability before the first
visit to layer zero. We first establish
\begin{equation}
\sup_\nu\|\nu e^{tQ}-\pi\|_{\mathrm{TV}}
\le S_3(t)<\frac43e^{-t/22},
\label{eq:tailTVR17}
\end{equation}
where total variation is the supremum of event-probability differences.

For the coupling, use a shared rate-one birth clock with update
$k\mapsto\min(k+1,3)$ and a shared rate-$1/2$ death clock with update
$k\mapsto\max(k-1,0)$. Both maps preserve order. Couple a full chain
started from any distribution, a stationary full chain, and an auxiliary
layer chain started at layer three with these clocks. Hidden transitions
leave the layer unchanged and can be constructed separately until
coalescence. When the auxiliary upper chain first reaches zero, both full
chains are at the unique center state; sharing all subsequent randomness
makes them identical thereafter. This proves the first inequality in
\eqref{eq:tailTVR17} without assuming reversibility of the full chain.

For the exponential bound, kill the layer chain at zero and put
$M=-G_R$, where $G_R$ restricts $G$ to layers $1,2,3$. Exact inversion gives
\[
M=\begin{pmatrix}3/2&-1&0\\-1/2&3/2&-1\\0&-1/2&1/2\end{pmatrix},
\qquad
M^{-1}=\begin{pmatrix}2&4&8\\2&6&12\\2&6&14\end{pmatrix}.
\]
The mean hitting times are therefore $(14,20,22)$. The matrix $M$ is
positive and self-adjoint in the weights $w=(2,4,8)$: its weighted quadratic
form is $f_1^2+2(f_2-f_1)^2+4(f_3-f_2)^2$. Consequently,
\[
\lambda_{\min}(M)^{-1}=\rho(M^{-1})
\le\|M^{-1}\|_\infty=22.
\]
Cauchy--Schwarz in this weighted inner product now yields
\[
S_3(t)=\langle e_3/w_3,e^{-tM}\mathbf1\rangle_w
\le\sqrt{\frac{14}{8}}e^{-t/22}<\frac43e^{-t/22}.
\]
The program \texttt{tail\_audit.py} checks these identities and inequalities using rational arithmetic. No numerical estimate of a small eigenvalue is required.

Set $d(t)=p_{AA}(t)-p_{AB}(t)$. Before its first visit to the center $c$,
a chain started at $A$ cannot enter the opposite branch containing $B$.
Reflection symmetry gives $p_{cA}(u)=p_{cB}(u)$. Decomposing at the first
center hitting time by the strong Markov property therefore gives the
nonnegative identity
\begin{equation}
d(t)=\Pr_A(X_t=A,\tau_c>t)\in[0,S_3(t)].
\label{eq:endpointpositiveR17}
\end{equation}
Also, \eqref{eq:tailTVR17} implies
$|p_{AB}(t)-\pi_B|\le S_3(t)$, with $\pi_B=1/15$.

Define the truncated quantities
\[
R_0[L]=2\int_0^L d(t)\,dt,\qquad
R'_0[L]=-2\int_0^L t\,d(t)\,dt,\qquad
h_0[L]=\int_0^L[p_{AB}(t)-\pi_B]dt.
\]
Their infinite-time limits obey
\begin{align}
0\le R_0-R_0[L]&\le\frac{176}{3}e^{-L/22},\label{eq:RtailR17}\\
0\le R'_0[L]-R'_0&\le\frac{176}{3}(L+22)e^{-L/22},\label{eq:RprimetailR17}\\
|h_0-h_0[L]|&\le\frac{88}{3}e^{-L/22}.\label{eq:htailR17}
\end{align}
The sign in \eqref{eq:RprimetailR17} reflects the negative sign in the
definition of $R'_0$. These estimates follow by integrating the common
survival bound; they hold simultaneously for $E,D,S$ and for the admissible
common-layer family.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$L$ & $R_0$ tail & $R'_0$ absolute tail & $h_0$ absolute tail\\
\midrule
300 & $7.01768600637439\times10^{-5}$ & $2.25969489405256\times10^{-2}$ & $3.50884300318720\times10^{-5}$\\
400 & $7.44951683190297\times10^{-7}$ & $3.14369610306305\times10^{-4}$ & $3.72475841595149\times10^{-7}$\\
600 & $8.39453128705619\times10^{-11}$ & $5.22139846054895\times10^{-8}$ & $4.19726564352810\times10^{-11}$\\
\bottomrule
\end{tabular}
\end{center}
Every displayed number is an upper bound rounded upward. For $x=L/22$,
the certificate uses $s_N=\sum_{k=0}^{N}x^k/k!$, $N=256$, and the rational
enclosure
\[
s_N<e^x\le s_N+
\frac{x^{N+1}/(N+1)!}{1-x/(N+2)}.
\]
Reciprocation encloses $e^{-x}$; exact arithmetic verifies relative width
below $10^{-140}$ for each row. Statistical uncertainty in estimated
transition probabilities, finite-interval quadrature error, and propagation
through the nonlinear formulas for the free rates require separate bounds.

\section{First-window likelihood and binary-readout certificates}\label{sec:recordR17proof}
This section concerns the reflecting 25-state candidates $E,D,S$, with accurate position and center readings. Each retained window starts at the unique center and has readings at $8$ and $41/5$. An additional bit, when used, is one at any noncentral layer with $H=M_1$ and zero elsewhere. Its independent calibrated flip probability is applied at both reading times. All observations, including outcomes at the center or wall, are retained.

\subsection{Fixed-count likelihood and a deadline}
Let $Y_1,Y_2,\ldots$ denote the independent observations in consecutive regeneration windows. Their one-window distribution under candidate $i$ is $p_i$. For an exact maximum-likelihood rule on the first $n$ windows, selection of $j\ne i$ entails
\[
L_{ij}=\prod_{k=1}^n\frac{p_j(Y_k)}{p_i(Y_k)}\ge1.
\]
The common observable support is finite and its probabilities are positive. Since $\E_i\sqrt{L_{ij}}=H_{ij}^n$, Markov's inequality and a union over alternatives give
\begin{equation}\label{eq:fixedlikelihoodR17}
\Pr_i(\text{first-$n$ decision wrong})
\le\sum_{j\ne i}H_{ij}^n,
\qquad H_{ij}=\sum_y\sqrt{p_i(y)p_j(y)}.
\end{equation}
An erroneous tie is covered by the non-strict likelihood inequality.

Let $T_n$ be the time when window $n$ completes. A wrong decision or abstention at deadline $\mathcal T$ is contained in
\[
\{T_n>\mathcal T\}\cup
\{\text{the first-$n$ decision on the indefinitely continued record is wrong}\}.
\]
This event inclusion does not require independence of the window score and its subsequent wait. It also does not substitute a random count into Eq.~\eqref{eq:fixedlikelihoodR17}. Only the first prescribed $n$ complete windows enter this rule.

\subsection{Independent probability enclosures}
The new certificate reconstructs the full 25-state channel list. It isolates $r_\star$ and $\sqrt{2009/2500}$ by rational intervals of width at most $10^{-40}$. The latter gives the two hidden rates of $S$ as $1\pm\sqrt{2009/2500}$. All exit rates are less than the uniformization rate $\lambda=8$.

An integer substochastic matrix $R_-$ bounds $I+Q/\lambda$ entrywise from below. Off-diagonal elements use lower channel-rate bounds; diagonal elements subtract upper bounds for total exit rates. To bound $e^{-x}$ from below, use the reciprocal of
\[
E_+(x)=\sum_{k=0}^{N}\frac{x^k}{k!}
+\frac{x^{N+1}}{(N+1)!}\frac{1}{1-x/(N+2)},
\qquad 0\le x<N+2,
\]
which is an upper bound for $e^x$. Positive uniformization terms and all matrix products are rounded down with denominator $10^{40}$. The first interval keeps 256 terms; the increment interval keeps 96. Exponential bounds use $N=256$. Omitted positive terms and all rounding losses are retained through probability normalization.

The latent joint kernel is
\[
J_{ab}=[e^{8Q}]_{c,a}[e^{Q/5}]_{a,b}.
\]
After applying the deterministic position map and, where needed, the two independent bit-flip emission kernels, let $l_y$ be the lower probabilities and $g=1-\sum_y l_y$. Then
\[
l_y\le p_i(y)\le l_y+g.
\]
Structurally impossible outcomes remain exactly zero. Integer square-root ceilings applied to the coordinatewise probability upper bounds enclose $H_{ij}$, and upward binary exponentiation encloses $H_{ij}^n$.

The resulting upward-displayed affinity bounds are
\begin{center}\small
\begin{tabular}{lccc}\toprule
Observation & $H_{ED}$ & $H_{ES}$ & $H_{DS}$\\\midrule
$U$ &0.999952329607434&---&---\\
Two positions &0.999941753055610&---&---\\
Positions and exact bits &0.993653631385630&0.993734510046567&0.999948544464347\\
Positions and 10\%-error bits &0.997997462388093&0.998039035488508&0.999970562977146\\\bottomrule
\end{tabular}
\end{center}
The file \texttt{record\_pmf\_intervals.json} records the full lower-probability vectors and deficits. Nominal floating-point probabilities are used solely for simulation checks.

\subsection{Finite integer log scores}
To specify an executable decision rule, use $E$ as a common reference and write
\[
\ell_i(y)=\log[p_i(y)/p_E(y)],\qquad\ell_E(y)=0.
\]
Range reduction by powers of two and the positive series
\[
\log x=2\sum_{k\ge0}\frac{z^{2k+1}}{2k+1},
\qquad z=\frac{x-1}{x+1},\quad 1\le x<2,
\]
provide interval logarithms. With denominator $10^{60}$, 96 terms, outward integer arithmetic and a geometric tail bound, the certificate constructs integer weights $W_i(y)$ and verifies
\begin{equation}\label{eq:integerlogR17}
\left|10^{-12}W_i(y)-\ell_i(y)\right|<10^{-12}
\end{equation}
for every active outcome. Choose the candidate with the largest sum of these weights, breaking ties in the listed candidate order. The absolute sum of 110000 weights is less than $7.66\times10^{16}$, within signed 64-bit arithmetic.

If the rounded rule selects $j$ under $i$, the exact total log-likelihood ratio is at least $-2n10^{-12}$. The same square-root argument therefore gives
\begin{equation}\label{eq:roundedlikelihoodR17}
\Pr_i(\text{rounded first-$n$ decision wrong})
\le e^{n10^{-12}}\sum_{j\ne i}H_{ij}^n.
\end{equation}
A rational positive Taylor upper bound encloses the extra factor. The rules in \texttt{record\_rules.json} are frozen before any new simulation. Thus the certificate covers the delivered integer implementation and does not assume that floating-point logarithms equal exact candidate probabilities.

\subsection{Common time budget}
The clock is recomputed independently from the four-state layer generator, using uniformization rate 2. Let $T$ be the noncentral block of $e^{G/5}$. The first two grid-hitting moments satisfy
\[
b=(I-T)^{-1}\one,\qquad d=(I-T)^{-1}(2b-\one).
\]
Positive inverse monotonicity bounds these vectors from above and below using the interval transition matrices. The end-of-window layer distribution is obtained from $e^{(41/5)G}$. For the complete cycle $C=41/5+H/5$, this gives interval bounds for $\E C$ and $\Var C$. Maximizing over initial layers bounds the initial waiting time $H_0$ uniformly, including arbitrary initial hidden preparations.

The completion time is
\[
T_n=H_0+\sum_{k=1}^{n-1}C_k+41/5.
\]
Successive full cycles are independent and, by regeneration at the first center, independent of $H_0$. Using $\Var H_0\le\E H_0^2$, rational upper bounds $m_n,v_n$ yield
\[
\Pr(T_n>\mathcal T)
\le\frac{v_n}{v_n+(\mathcal T-m_n)^2},\qquad\mathcal T>m_n.
\]
The independently computed upper bounds are $0.001239977908115$ for $(n,\mathcal T)=(65000,2000000)$, $0.001311184417342$ for $(55000,1700000)$, and $0.000359306704952$ for $(110000,3500000)$.

Combining these bounds with Eq.~\eqref{eq:roundedlikelihoodR17}, the worst-candidate total failure probabilities are bounded above by
\begin{center}\small
\begin{tabular}{lc}\toprule
Rule & Total failure upper bound\\\midrule
Full $U$ likelihood &0.046350068951473\\
Two-position likelihood &0.041923854521340\\
Three candidates, exact substate bits &0.003840937628357\\
Three candidates, 10\%-error bits &0.039596896650149\\\bottomrule
\end{tabular}
\end{center}
All displayed bounds include insufficient windows and finite score rounding. They are sufficient budgets for the specified candidate set and calibrated observations, not optimal sample complexities or a guarantee of detecting every arbitrarily small drive. The probability statements do not cover position error, center misidentification, unknown bit-error probability, or correlated bit errors.

The independent program \texttt{record\_audit.py} reconstructs the observation channels, logarithm intervals and common clock from the specified model and verifies the score and deadline bounds. Its strict inequalities use only integers and rational arithmetic; optional dense floating-point exponentials are a separate diagnostic.

\section{New complete records for the frozen likelihood rules}\label{sec:empiricalR17}
The three-candidate likelihood experiment generates 128 records for each of $E,D,S$, each with the first 110,000 complete regenerative windows. There are 384 distinct records and 42,240,000 windows. Rules, parameters, requested counts, deadlines, and seeds were frozen before these records were generated. The random seed is $2026121401700000+10^6 j+\ell$, with model index $j=0,1,2$ for $E,D,S$ and replicate $\ell=0,\ldots,127$. The seed set is disjoint from the preceding fourth-score and position-noise experiments.

\subsection{The simulated observation law}
At a center start, draw the two full states and final layer from
\[
\Pr(X_8=i,X_{8.2}=j\mid X_0=c)
=[e^{8Q}]_{ci}[e^{0.2Q}]_{ij}.
\]
Only the corresponding two positions, true flags, final layer and two fresh independent bit-flip indicators are retained. The complete interval between requested readings is integrated out by the finite-state semigroup; microscopic jumps are not simulated individually. After the window ends, the sampled-grid center hitting time is drawn conditional on the ending layer. This preserves the dependence between a window's readings and its subsequent return time. An initial layer is sampled from $(1,2,4,8)/15$ and its initial wait to the center is included. The empirical initialization is thus specified; the theoretical deadline bound remains valid for arbitrary initial hidden and layer states.

For the center-search kernel $K=e^{G/5}$, put $T=K_{\{1,2,3\},\{1,2,3\}}$. From layer $k>0$, the waiting-step survival is $[T^n\one]_k$. The implementation stores 20,000 steps of this survival curve. Beyond that point it would draw the conditional layer given survival and continue the sampled-grid chain; no such fallback was needed in these records. The simulation uses double-precision semigroups and \texttt{std::mt19937\_64}, with a specified conversion to a 52-bit uniform variate. The probability certificate uses separate rational arithmetic. Agreement of each independently constructed marginal kernel with the certificate's nominal distribution was checked before simulation (maximum discrepancy below $1.2\times10^{-16}$).

\subsection{Results and observation cost}
Each decision uses the first prescribed $n$ windows and the frozen integer weights. A deadline miss counts as an abstention and a failure of correct-by-deadline; no denominator is conditioned on completion. All records met their respective deadlines. The two position-only rules are evaluated only on their specified candidates $E,D$; using them to label $S$ as equilibrium would be invalid because $S$ and $D$ have the same position law.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrr}\toprule
Rule & Correct / records & Median completion time & Position readings & Extra bits\\\midrule
Full-$U$, $E/D$ &253/256&1,841,414.0&130,000&0\\
Joint positions, $E/D$ &256/256&1,558,064.5&110,000&0\\
Exact flag, $E/D/S$ &384/384&3,116,068.8&220,000&220,000\\
10\%-error flag, $E/D/S$ &382/384&3,116,068.8&220,000&220,000\\\bottomrule
\end{tabular}
\caption{New empirical results under fixed-first-$n$ rules. The same generated records support the nested window budgets, and the exact/noisy-flag controls share true trajectories. Empirical proportions are not substituted for the strict probability bounds.}\label{tab:empiricalR17}
\end{table}

The full-$U$ rule made three $D\to E$ errors. The joint-position rule made no error in its 256 test records. Under 10\% bit error, one $D$ record was assigned to $S$ and one $S$ record to $D$; all 128 $E$ records were correctly classified. No rule was adjusted after inspecting these outcomes.

In addition to the two quantitative positions and, where used, two flags per window, the center search uses binary position checks. If the start of the $n$th window is at grid step $s_n$, the count is $1+s_n-41(n-1)$. The initial check and initial waiting are included; an ending quantitative reading already resolves the center and is not counted again. Median center-check counts are 6,542,071 for the full-$U$ rule, 5,535,323.5 for the two-position rule, and 11,070,345 for either flag rule. Half-integer medians arise from an even number of records. These costs are substantial even when a decision's arithmetic is inexpensive.

The raw files retain every start time, both true readings and flags, both noise flips, the ending layer, and the seed, using lossless integer codes. The reconstruction and score scripts verify the file hashes, monotone starts, exact correspondence between zero return waits and center endpoints, legal supports, and integer overflow bounds. The data are complete for the requested observation protocol, not a record of unobserved microscopic jumps. The earlier 510/512 experiment used all windows completed before its deadline, generally more than 110,000, so it is not described as a replay of this fixed-first-window experiment.

\section{Same-center bridge witness for detailed balance}
\label{sec:r17bridgeproof}

\subsection{Observation assumptions and the composite null}
Let $Z_t$ be a time-homogeneous finite continuous-time Markov chain with
generator $Q$. Under the null there is a detailed-balance probability vector
$\pi$ with $\pi_c>0$ on the reachable class of the exactly recognized full
state $c$. No state-count or rate bound is imposed. The observable position
and the binary internal mark are even under ordinary time reversal. Readings
do not perturb the chain. At the two read times the same bit-emission channel is applied, with fresh error variables independent of the path and of each other. The emitted bit still depends on the true state. Position and
center detection are exact. In particular, $w=0$ cannot represent several
unresolved hidden states.

Each round starts at $c$, reads at $s$ and $s+\tau$, and ends at
$\ell=2s+\tau$. Its score is main Eq.~(26), with failed
endpoint checks retained as zero scores. After the endpoint check the chain
is inspected every $\delta=1/5$ until $c$ is observed. The next round then
starts immediately. If the record starts away from $c$, the same acquisition
rule is used before the first round.

\subsection{Null symmetry and sequential validity}
Write $K_t=e^{tQ}$. The unnormalized same-center bridge weight for full states
$i,j$ at the two read times is
\begin{equation}\label{eq:r17bridgeweight}
 W_{ij}=K_s(c,i)K_\tau(i,j)K_s(j,c)=W_{ji}.
\end{equation}
The equality follows by applying
$\pi_i K_t(i,j)=\pi_j K_t(j,i)$ three times. The two independent emission
factors are unchanged when the states and the emitted bits are exchanged,
whereas the score changes sign. Thus the probabilities of $+1$ and $-1$ are
equal under the null. No conditioning on successful bridge completion, and
no stationary starting law, is needed.

The center acquisition times are stopping times. Strong Markov regeneration
at the unique full state $c$, together with fresh independent emissions,
gives zero conditional mean for every next score. Consequently
Main Eq.~(27) is a nonnegative martingale for the filtration
indexed by completed rounds and their intervening histories. Ville's
inequality yields
\begin{equation}\label{eq:r17bridgeville}
 \sup_{Q\in H_0}\Pr_Q\!\left\{\sup_{n\ge0}\mathcal E_n\ge1/\alpha\right\}
 \le\alpha.
\end{equation}
Only completed rounds are used for rejection. Rejecting before a calendar
deadline is a subset of this event, even when the elapsed times carry
information about the scores. We do not claim that a constant extension of
$\mathcal E_n$ during an unfinished round is a martingale for the finer
filtration containing intermediate readings.

\subsection{Power for the specified driven generator}
Let $p_+=\Pr_D(X=1)$ and $p_-=\Pr_D(X=-1)$, and define
\begin{equation}\label{eq:r17bridgerho}
 \rho=1-p_+-p_-+p_+(1+\lambda)^{-1/2}
                      +p_-(1-\lambda)^{-1/2}.
\end{equation}
The completed-round scores are independent and identically distributed under
$D$. Therefore $\mathbb E_D\mathcal E_m^{-1/2}=\rho^m$, and
\begin{equation}\label{eq:r17bridgepower}
 \Pr_D(\hbox{no rejection in the first $m$ completed rounds})
 \le\alpha^{-1/2}\rho^m.
\end{equation}
This is a power statement for $D$, whereas Eq.~\eqref{eq:r17bridgeville}
controls false rejection uniformly over the composite equilibrium null.
The orientation and $\lambda$ are fixed before collecting any new data.

For $s=7$, $\tau=1/5$, independent bit-flip probability $1/10$, and
$\lambda=7/480$, the strict outward intervals are
\begin{align}
 p_+&\in[0.00207437294784693399,
          0.00207437294784693400],\\
 p_-&\in[0.00198565440708135270,
          0.00198565440708135271],\\
 \rho&\in[0.99999967685594791275,
           0.99999967685594791276].
\end{align}
The code bounds the algebraic rate $r$ rationally, uniformizes $Q$ at rate
$8$, and uses $256$ terms for $e^{sQ}$ and $96$ for $e^{\tau Q}$. Every
omitted Taylor term, matrix rounding loss, and rate-enclosure error is retained
in the row deficit. Lower entries and row-deficit upper entries bound
Eq.~\eqref{eq:r17bridgeweight} componentwise, after which the two error
channels are applied exactly. Integer square roots and upward-rounded binary
powers certify Eq.~\eqref{eq:r17bridgepower}.

The executable decision rule uses integer lower bounds for
$\log(487/480)$ and $\log(473/480)$ and an integer upper bound for
$\log20$, all at scale $10^{60}$. Crossing this conservative threshold implies
crossing the exact threshold. The resulting accumulated rounding loss is
included in the reported power bounds and is less than $10^{-40}$ over each
listed budget.

\subsection{Calendar-time certificate}
For $D$, the radial layer has generator
\begin{equation}
 G=\begin{pmatrix}
 -1&1&0&0\\
 1/2&-3/2&1&0\\
 0&1/2&-3/2&1\\
 0&0&1/2&-1/2
 \end{pmatrix}.
\end{equation}
Let $H$ be the noncentral submatrix of $e^{\delta G}$, and let $p$ be the
noncentral part of the row $e_c^\mathsf T e^{\ell G}$. The first two moments
of the grid hitting time in steps, from each noncentral layer, are
\begin{equation}
 h=(I-H)^{-1}\mathbf1,\qquad
 v=(I-H)^{-1}(2h-\mathbf1).
\end{equation}
For a complete cycle $C$ consisting of a score window and the subsequent
wait to the next exact center,
\begin{equation}\label{eq:r17bridgeclock}
 \mathbb EC=\ell+\delta ph,
 \qquad
 \operatorname{Var}(C)=\delta^2[pv-(ph)^2].
\end{equation}
Its certified mean lies in
$[34.57023633863195668166,34.57023633863195668167]$.
The completion time of the first $m$ score windows is
$\ell+\sum_{i=1}^{m-1}C_i$, plus the initial acquisition time if required.
An upper bound on its mean and variance gives an incompletion bound by
Cantelli's inequality. The acquisition contribution is bounded by the largest
conditional first and second hitting-time moments, so the certificate also
covers an arbitrary initial state.

The score and the waiting time in one cycle need not be independent.
A union bound alone gives
\begin{equation}\label{eq:r17bridgedeadline}
 \Pr_D(\hbox{no rejection by $T$})
 \le \alpha^{-1/2}\rho^m+\beta_{\rm clock},
\end{equation}
with the negligible decision-rounding correction included in the first term
of the following table. The entries conservatively include initial center
acquisition.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrr}
\hline
$m$ & $T$ & Completed-round miss bound & Clock bound & Success lower bound\\
\hline
$14{,}000{,}000$ & $490{,}000{,}000$ & $0.048501948$ & $0.000187274$ & $0.951310779$\\
$14{,}500{,}000$ & $505{,}000{,}000$ & $0.041265711$ & $0.000504092$ & $0.958230197$\\
$15{,}000{,}000$ & $525{,}000{,}000$ & $0.035109083$ & $0.000174791$ & $0.964716127$\\
\hline
\end{tabular}
\end{center}

The middle row is the main-text budget. The third row supplies a higher power
bound if desired. These are sufficient budgets for this specified witness;
neither the grid search nor the probability inequalities prove optimality.
In particular, the much cheaper three-candidate classifier solves a different
problem and its budget cannot be used as a certificate against the composite
equilibrium null.

\section{Complete-pair center-bridge test}\label{sec:pairbridgeR18}
Use the exact-center and even-state assumptions of Section~\ref{sec:r17bridgeproof}. Let $p_{ij}$ denote the unconditional probability that a round returns to $c$ and its first and second symbols under the same fixed encoding (including $\star$ for positions outside the specified grid) are $i,j$. Multipliers for pairs involving $\star$ are one. Equation~\eqref{eq:r17bridgeweight} and identical independent bit emission imply $p_{ij}=p_{ji}$ for every equilibrium null, regardless of the hidden-state count. Failed return rounds remain in the sequence with multiplier one. For multipliers satisfying main Eq.~(29), the conditional mean multiplier under the null is one: each unordered pair contributes $2p_{ij}$, and each diagonal contributes $p_{ii}$. The strong Markov property at the uniquely recognized center makes the conditional identity valid at each new round. The product martingale and Ville's inequality \cite{S-howardville} therefore give the original $1/20$ uniform false-rejection bound.

Under the specified alternative, the completed-round multipliers are iid, although a multiplier and its cycle duration may be dependent. For $p=p^D$, define
\begin{equation}
 \rho=1+\sum_{i,j}p_{ij}(b_{ij}^{-1/2}-1).
\end{equation}
Then the expectation of the inverse square root of the product after $m$ rounds is $\rho^m$. If the exact product has not crossed 20, it is below 20 after $m$ rounds; Markov's inequality bounds this event by $\sqrt{20}\rho^m$. For each unordered pair, the design minimizes the pair contribution by taking the ratio $b_{ij}/b_{ji}=(p_{ij}/p_{ji})^{2/3}$ before rational rounding. The rational rounded factors, not this design approximation, enter the certificate. The reverse multiplier is set to $2-b_{ij}$ exactly. A scan over positive time lags on a $0.2$ grid selected the frozen $s=39/5$, $\tau=1/5$ and the absolute-position symbols. No simulated records were used to select the protocol.

The machine-readable pair certificate records the full $8\times8$ multiplier matrix and integer lower log weights. For reproducibility, $p_{ij}$ is enclosed by uniformization of the 25-state generator at rate 8 with the algebraic root enclosed rationally, 288 terms at $s$ and 96 at $\tau$. The three semigroup factors in Eq.~\eqref{eq:r17bridgeweight} are multiplied using outward enclosures, and the two bit channels are applied with exact probabilities $9/10,1/10$. Componentwise sign-aware products with integer square-root intervals yield
\[
0.99999753487598019538 < \rho < 0.99999753487598019539.
\]
The integer implementation accumulates lower-rounded logarithms of the multipliers at scale $10^{60}$, rejecting at the upper-rounded logarithm of 20. Its rounding loss over $m=1{,}900{,}000$ rounds is below $10^{-40}$ and is included in the no-rejection bound $0.041342044349621889$.

The clock calculation uses the same common radial generator and grid interval $1/5$ as Section~\ref{sec:r17bridgeproof}, but a window of duration $2s+\tau=79/5$. Applying the two hitting-time moment equations there bounds the mean and variance of the time to finish $m$ windows from an arbitrary initial state. Cantelli's inequality bounds failure to complete the required windows by time $70{,}000{,}000$ by $0.000576643100697562$. A union bound, without requiring independence of the scores and completion times, yields
\[
\Pr_D(\text{reject by the deadline})>0.958081312549680.
\]
All probability bounds here are exact rational outward calculations; a separate 75-digit matrix exponential implementation checked every returned-pair probability against its corresponding interval and recovered the same $\rho$. The strict certificate does not use simulation as evidence; a separate check of the frozen protocol is reported in Section~\ref{sec:bridgeempirical}. The former ternary test in Section~\ref{sec:r17bridgeproof} remains an independently reproducible baseline.

\section{Independent observation-skeleton simulation of the paired bridge}\label{sec:bridgeempirical}
The paired bridge protocol is fixed as in Section~\ref{sec:pairbridgeR18}: $s=7.8$, $\tau=0.2$, round length 15.8, grid spacing 0.2, bit-error probability 0.1, 1,900,000 rounds, and deadline 70,000,000 model-time units. No rates, multipliers, or thresholds were reselected using these records. All trials start in radial layer 3 and include initial center acquisition. For each of the three candidates, 64 independent seeds were fixed before simulation (the seed base is 20261214212100; the record files retain the individual seeds). The code rebuilds the 25-state generator in double precision, forms the joint pair and end-layer probabilities with matrix exponentials, and samples the resulting observation skeleton. A nonreturn's subsequent waiting time is sampled conditionally on its end layer, preserving the dependence between score and return clock. The waiting-tail fallback retains the residual probability beyond 6000 grid steps instead of truncating it. This is an observation-skeleton Monte Carlo calculation, not a separate exact probability proof or a simulation of each unobserved microscopic jump.

The lower-rounded integer log weights and upper-rounded $\log20$ threshold are those of the arithmetic certificate. An independent recomputation of the terminal integer sums from the outcome counts verifies all 192 decisions; no prefix was ambiguous under the conservative rounding envelope. The aggregate simulation comprises 263,773,872 completed rounds. All unrejected records completed the stipulated count within the deadline.
\begin{center}\small
\begin{tabular}{lrrrr}\toprule
Model & Records & Rejections & Rounds simulated & Median time\\\midrule
$E$ & 64 & 6 & 114,454,328 & 68,736,206.9\\
$D$ & 64 & 63 & 29,278,512 & 13,185,582.6\\
$S$ & 64 & 1 & 120,041,032 & 68,735,788.0\\\bottomrule
\end{tabular}
\end{center}
The exact two-sided 95\% binomial confidence intervals for rejection probabilities are shown rounded below.
\[
\begin{array}{ll}E:&[0.03519,0.19297],\\D:&[0.91599,0.99960],\\S:&[0.0003955,0.08401].\end{array}
\]
The probability of at least six rejections in 64 independent trials is at most $0.1001$ if the true probability is at most 0.05; the E result therefore does not contradict the bound at the 5\% test level. These intervals quantify Monte Carlo uncertainty, not the strength of the composite-null proof. The two equilibrium examples are not assumed to have identical rejection probabilities. Their 7/128 combined rejections are descriptive only. The probability guarantee in Section~\ref{sec:pairbridgeR18} is separate from the empirical results.

For $D$, the median complete-round count is 364,045; among the 63 successful records the median rejection time is 13,079,096.2. Across all 64 records the median number of center checks is 37,532,404; two quantitative positions and two flags per complete round give median counts of 728,090 each. The corresponding median center-check counts for the two equilibrium examples are about 195.5 million. The reproduction materials retain the per-record seeds, terminal scores, outcome counts, clock values and executable replay code.

\section{Identical confined paths can conceal opposite free fourth rates}\label{sec:ident}
The population separations above concern explicitly specified candidates and stated preparations. Polynomial matching is weaker than equality of the complete observed law. The complementary question is whether complete knowledge of the confined observations can determine the unbounded fourth-rate sign when the hidden state space may grow with the cutoff.
\begin{proposition}[Nonidentifiability at a single cutoff]\label{prop:ident}
For each integer $N\ge1$ there are two symmetric finite-internal-state additive processes with identical unbounded diffusivity and identical law of the complete stationary confined trajectory on $[-N,N]$, yet opposite unbounded fourth cumulant rates. Their internal state spaces grow with $N$; the fourth-rate separation is of order $N^2 2^{-2N}$. The free internal processes have a common fast reset mechanism.
\end{proposition}
\begin{proof}
Set $m=2N$. Independent resets at rate one replace the internal state without moving the coordinate. At a reset choose a persistent run with probability $p$ and choose its sign fairly; otherwise choose independent fair signs for successive jumps. Jumps have unit rate initially. Suppress attempted jumps leaving the box. After a persistent run completes $m$ steps, draw a label $H$ with probability $\omega_H=(m+2)/(2m+5)$, or $L$ otherwise. The sign and label persist until reset. Model A uses rate one after either label; model B uses $3/2$ for $H$ and $1/2$ for $L$. All rates needed for the motion are bounded. Within either model, a common reset couples free internal chains started from different states within a time whose tail is $e^{-u}$.

A persistent run completing $m$ same-sign steps inside the box must already be at the outward wall; all its subsequent attempts are suppressed. The rates after labeling therefore never affect the confined transitions on the reachable states. The independent-sign branch connects all positions; resets give a unique closed class for $0<p<1$. The full stationary observed path laws agree, when suppressed attempts are not observed.

Let $T$ be a free reset interval and $Y_{\rm run}$ the net displacement during it. Renewal theory gives $\E e^{sY_{\rm run}-\theta(s)T}=1$ near zero: the contribution before first reset has an exponentially decaying envelope at small $s$ and the renewal transform has a simple pole continuing zero. Symmetry and $\E T=1$, $\E T^2=2$ give
\begin{equation}\label{eq:renewalcum}
 K_2=\E Y_{\rm run}^2,\qquad K_4=\E Y_{\rm run}^4-6K_2\E(TY_{\rm run}^2)+6K_2^2.
\end{equation}
For model A,
\begin{equation}\label{eq:renewaltransform}
 \E e^{sY_{\rm run}-zT}=\frac p2\left[\frac{1}{2+z-e^s}+\frac{1}{2+z-e^{-s}}\right]+\frac{1-p}{2+z-\cosh s}.
\end{equation}
Hence $K_2=1+2p$ and $K_4^A=1+32p-48p^2$. The probability of drawing a label is $p2^{-m}$. Conditional on this event, time to the label is the sum of $m$ independent rate-two exponentials, and the remaining time $U$ is independent rate-one exponential. Given $U$ and the subsequent rate $\lambda$, $|Y_{\rm run}|=m+\Pois(\lambda U)$. Its second moment, after integrating over $U$, exceeds $m^2$ by $(2m+1)\lambda+2\lambda^2$. The probability $\omega_H$ matches that increment exactly between models, so $K_2$ is the same. Taking fourth moments and using $\E U^j=j!$ in Eq.~\eqref{eq:renewalcum} gives
\begin{equation}\label{eq:identdiff}
 \frac{K_4^B-K_4^A}{p2^{-m}}=\frac{4m^3+48m^2+191m+207-3(1+2p)(2m+1)}{2m+5}>0.
\end{equation}
At the positive zero of $K_4^A$, the midpoint of the two rates is positive. At $p=1$ the midpoint is negative, since $2^{-m}(4m^3+48m^2+173m+198)/(2m+5)<30$ for $m\ge2$. The latter bound follows by the decrease from $768/36$ at $m=2$. By continuity choose $p$ between these values so that the midpoint vanishes. The rates then have opposite signs with the stated order of separation.
\end{proof}
Because the complete confined data distributions coincide, any forced binary decision based on the confined record has error probability at least one half in one of the models. The construction may use a different pair for each cutoff. Theorem~\ref{thm:interior} gives a sufficient fixed-bulk structural condition for asymptotically accurate inference, whereas Proposition~\ref{prop:ident} excludes a uniform identifiability result over unrestricted growing hidden-state spaces, even with exactly matched diffusivity and complete stationary observations.

\newpage

\begingroup\small
\raggedright

\endgroup

\clearpage
\endgroup

\clearpage
\begingroup
\section*{Technical Appendix: Previously established spectral ingredients}
\setcounter{section}{0}
\renewcommand{\thesection}{A\arabic{section}}
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{A.\arabic{section}}\fi
\setcounter{subsection}{0}
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{A.\arabic{section}.\arabic{subsection}}\fi
\setcounter{equation}{0}
\renewcommand{\theequation}{A\arabic{equation}}
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{A.\arabic{equation}}\fi
\setcounter{figure}{0}
\renewcommand{\thefigure}{A\arabic{figure}}
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{A.\arabic{figure}}\fi
\setcounter{table}{0}
\renewcommand{\thetable}{A\arabic{table}}
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{A.\arabic{table}}\fi
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{A\arabic{theorem}}
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{A.\arabic{theorem}}\fi
\setcounter{proposition}{0}
\renewcommand{\theproposition}{A\arabic{proposition}}
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{A.\arabic{proposition}}\fi
\setcounter{corollary}{0}
\renewcommand{\thecorollary}{A\arabic{corollary}}
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{A.\arabic{corollary}}\fi

These two supporting derivations concern the previously established forward spectrum and static single-wall correction, not new results of the present paper. They are included as a separate technical appendix so that all premises of the new dynamic-wall analysis remain inspectable. The earlier spectral study is archived at \url{https://doi.org/10.5281/zenodo.24630459}. References with prefix S point to the accompanying Supplementary Material.

\section{Proof of the confined-spectrum limit}\label{sec:forwardproof}

We prove Theorem~S1 for the move rules of Section~S2.1 and every choice of rates satisfying that theorem. Throughout this section,
\(L=2k\) and the rates are fixed, no restoring potential is applied, and every proposed jump
leaving the flux box is suppressed. Constants may depend on \(L\) and the
rates, but not on the cutoff \(N\). We use a backward generator:
\[
 (Q_Nu)(x)=\sum_{x'}r_N(x,x')[u(x')-u(x)].
\]
It is the transpose of the forward generator used in the master equation,
so it has the same spectrum. All sums below combine physical channels
with the same endpoints when necessary.

\subsection{Height representation and paths that remain inside the box}\label{sec:proof1}

With the link orientations of Section~S2.1, put
\[
 y=(y_0,\ldots,y_L),\qquad
 q_i=y_{i+1}-y_i,\qquad w=y_k.
\]
The confined state space \(\mathcal S_N\) consists exactly of integer profiles
\(-N\le y_j\le N\) with \(|y_{j+1}-y_j|\le1\).
An allowed change of a single height by one is a transport, pair, or endpoint exchange move.
For example, decreasing an internal height changes its two adjacent charges
as \((0,0)\to(-1,1)\), \((1,-1)\to(0,0)\),
\((1,0)\to(0,1)\), or \((0,-1)\to(-1,0)\).
All these moves and their reverses have positive rates.

Fix \(w\). Lower a global maximum above \(w\), or raise a global minimum
below \(w\), one unit at a time. The chosen height is never the central
one; the move preserves the charge bound and stays inside the box.
Each step decreases \(\sum_j|y_j-w|\) by one. Thus every state in the layer
\(w\) has a path to the flat state \(\mathfrak f_w=(w,\ldots,w)\), of length at most
\[
 V_L=\sum_{j=0}^{2k}|j-k|=k(k+1).
\]
The flat states \(\mathfrak f_w\) and \(\mathfrak f_{w+1}\) are joined by
raising the heights in order from left to right. This path has \(L+1\)
steps and uses only heights \(w,w+1\). Hence \(\mathcal S_N\) is connected,
and every layer is connected. Each layer has at most \(n_L=3^L\) states,
and jumps change \(w\) by at most one. There are constants
\(r_{\min}>0\) and \(\lambda_{\max}<\infty\) bounding the positive rates below and the
total exit rates above, uniformly in \(N\).

\subsection{The actual stationary probabilities at the walls}\label{sec:proof2}

Let \(p(q)>0\) be the stationary probability of the unbounded finite charge
chain, and let \(\mu_N\) be the unique stationary probability on
\(\mathcal S_N\). Translation covariance makes \(m(q,w)=p(q)\) an
infinite invariant measure for the unbounded process. General invariant-measure
representations are developed in \cite{A-ref43}, while finite boundary sets are
treated in \cite[Section 5]{A-ref41}. For the actual suppressed-jump walls we prove
\begin{equation}\label{eq:proof1}
 \frac{a_L}{N}\le\mu_N(q,w)\le\frac{b_L}{N}
 \quad((q,w)\in\mathcal S_N),\qquad 0<a_L\le b_L<\infty, \end{equation}
for all sufficiently large \(N\). The estimate follows from the stationary equation at the actual walls.

Every height differs from \(w\) by at most \(k\). All charge configurations are
therefore present for \(|w|\le N-k\), but a noncentral height can already
touch a wall at equality. Define the strict interior and the complete wall bands by
\[
 \mathcal I_N=\{|w|<N-k\},\qquad
 \mathcal B_N^- =\{w\le-N+k\},\qquad
 \mathcal B_N^+ =\{w\ge N-k\}.
\]
Each wall band has \(k+1\) layers. The paths of Section~\ref{sec:proof1} join any two states
within one band with at most \(D_L=2V_L+k(L+1)\) steps.

Stationarity on any retained edge \(x\to x'\) gives
\[
 \lambda_{\max}\mu_N(x')\ \ge\ \mu_N(x)r_N(x,x')\ \ge\ r_{\min}\mu_N(x).
\]
This is valid even at a wall, since it uses only a retained edge.
It bounds the ratio of \(h_N=\mu_N/p\) at any two states in the same band
by a constant independent of \(N\).
Charge conjugation \(\mathcal C:y\mapsto-y\), \(q\mapsto-q\) preserves every
rate and the box. A transport move keeps its spatial direction under this map,
so its bias is unchanged; pair creation maps to a creation of the opposite
pair, not to annihilation; an endpoint exchange move stays at the same reservoir with
the opposite charge increment. Thus neither \(\varepsilon=0\) nor
\(\Gamma_c=\Gamma_a\) is needed. Uniqueness yields
\(\mu_N(\mathcal Cx)=\mu_N(x)\) and \(p(-q)=p(q)\).
The two wall bands are interchanged, so their combined maximum and minimum
of \(h_N\) have a uniformly bounded ratio.

At a state in \(\mathcal I_N\), every incoming and outgoing edge of the
unbounded process remains inside the box. Dividing the stationary equation
by \(m(x)\) gives
\[
 Q^\dagger h_N(x)=0,\qquad
 r^\dagger(x,x')=\frac{m(x')r(x',x)}{m(x)}.
\]
Here \(Q^\dagger\) is the unbounded time-reversed backward generator relative
to \(m\). Its row sums vanish by invariance of \(m\).
Every interior component reaches a wall band. The finite maximum principle
therefore bounds all interior values of \(h_N\) between its wall-band
extrema.
Finally,
\[
 2N-2k+1\le Z_N:=\sum_{(q,w)\in\mathcal S_N}p(q)\le2N+1.
\]
Normalization \(\sum p(q)h_N(q,w)=1\) and the uniform ratio bound imply
\eqref{eq:proof1}, since the finite set of values \(p(q)\) has positive minimum.

\subsection{Poisson correctors and the limiting stationary law}\label{sec:proof3}

For a channel of the unbounded lift, let \(r(q,q',d)\) be its rate and
\(d\in\{-1,0,1\}\) its change of \(w\). Let \(A\) be the backward
generator of the charge quotient and write
\[
 b(q)=\sum_{q',d}r(q,q',d)d,\qquad
 a_2(q)=\sum_{q',d}r(q,q',d)d^2.
\]
Charge conjugation gives \(p(b)=0\). On this finite irreducible chain solve
\[
 A\chi=-b,\quad p(\chi)=0.
\]
The corrected increment
\(M_t=w(t)-w(0)+\chi(q(t))-\chi(q(0))\) is a martingale.
When \(q(0)\) has law \(p\), its mean quadratic variation is
\(\mathbb E_p\langle M\rangle_t=t\sigma^2\), where
\begin{equation}\label{eq:proof2}
 \sigma^2=\sum_qp(q)\sum_{q',d}r(q,q',d)
       [d+\chi(q')-\chi(q)]^2=\theta''(0). \end{equation}
Finite-state ergodicity gives
\(t^{-1}\mathbb E\langle M\rangle_t\to\sigma^2\) from any initial charge state.
The last equality follows from Eq.~(S5), since the corrector and the endpoint
charge term are bounded. The variance is strictly positive: otherwise
each channel would have \(d=\chi(q)-\chi(q')\), forcing zero displacement
on every closed charge path. Passing one unit from one reservoir to the
other returns the charges to the vacuum with displacement one, a contradiction.
The centered Poisson equation on charge configurations also appears in Hajek's zero-drift
construction \cite[Theorem 3(ii)]{A-ref41}. The general cycle-degeneracy criterion
behind the closed-path test is given in \cite[Lemma 3]{A-ref44}.
For background on the Poisson-equation martingale method, see
\cite[Remark 3.2]{A-ref23}. The finite continuous-time construction is given
directly here. The equality with the reservoir-current variance uses Eq.~(S5):
adding a bounded state-function difference to a current preserves its
asymptotic statistics \cite[Proposition 1]{A-ref24}.

Put \(\mathcal D=\sigma^2/2\) and
\(c(q)=\sum_{q',d}r(q,q',d)d\chi(q')\).
Stationarity, applied to \(\chi^2\), gives
\(\mathcal D=p(a_2/2+c)\). Hence there is a solution
\[
 A\chi_2=\mathcal D-a_2/2-c,\qquad p(\chi_2)=0.
\]
For a smooth function \(F\) on \([-1,1]\) with
\(F'(-1)=F'(1)=0\), set
\[
 u_N(q,w)=F(w/N)+N^{-1}\chi(q)F'(w/N)
                  +N^{-2}\chi_2(q)F''(w/N).
\]
Taylor expansion in \(\mathcal I_N\) gives
\(N^2Q_Nu_N=\mathcal D F''(w/N)+O(N^{-1})\).
On the wall bands \(F'(w/N)=O(N^{-1})\), so \(N^2Q_Nu_N\) is uniformly
bounded. Their total stationary mass is \(O(N^{-1})\) by \eqref{eq:proof1}. With
\((\mathcal V_NF)(q,w)=F(w/N)\), this proves
\begin{equation}\label{eq:proof3}
 \|u_N-\mathcal V_NF\|_{\mu_N}\to0,\qquad
 \|N^2Q_Nu_N-\mathcal V_N(\mathcal D F'')\|_{\mu_N}\to0. \end{equation}
The boundary residual need not vanish at every individual boundary state.

We also need the limiting measure, rather than assuming it.
Use stationarity with tests \(\eta(q)\phi(w/N)\). The leading interior
term is \((A\eta)(q)\phi(w/N)\), with boundary contribution \(O(N^{-1})\).
Every subsequential weak limit consequently has conditional charge law
\(p\), and is of the form \(p(q)\rho(dx)\).
Applying stationarity to \eqref{eq:proof3} yields
\(\int\mathcal D F''\,d\rho=0\) for all such Neumann tests.
Every smooth zero-mean function on the interval is a second derivative of
a Neumann test. Thus \(\rho=dx/2\), and
\begin{equation}\label{eq:proof4}
 \sum_{(q,w)\in\mathcal S_N}\mu_N(q,w)\delta_{(q,w/N)}
       \ \Longrightarrow\ p(q)\,dx/2. \end{equation}
For the layer masses \(m_N(w)=\sum_q\mu_N(q,w)\), the largest atom is
\(O(N^{-1})\) and their cumulative distribution functions converge uniformly
to the continuous uniform distribution on \([-1,1]\).

\subsection{A uniform sector bound for the full generator}\label{sec:proof4}

Choose within each layer a tree from the flattening paths of Section~\ref{sec:proof1}, of
depth at most \(V_L\). Between each two adjacent layers retain the one
central-height edge in the flat-to-flat path as a bridge. These edges form
a spanning tree of the entire strip. Each extra edge joins the same or
adjacent layers; its fundamental cycle uses at most these two layer trees
and their bridge. Its length is at most \(M_L=4V_L+2\).
For an internal tree edge of layer \(w\), contributing extra edges can
have endpoints only in layers \(w-1,w,w+1\), at most \(3n_L\) vertices.
A bridge has at most \(n_L^2\) contributing edges, and an extra edge occurs
only in its own fundamental cycle. Hence at most \(K_L=9n_L^2\) fundamental cycles traverse any given edge.

Orient the undirected edges once, and put
\[
 \begin{aligned}
 c_e&=\frac{\mu_N(x)r_N(x,x')+\mu_N(x')r_N(x',x)}2,\\
 j_e&=\frac{\mu_N(x)r_N(x,x')-\mu_N(x')r_N(x',x)}2.
 \end{aligned}
\]
The stationary flow \(j\) has zero divergence. It is the sum over the
extra edges of their flows times the oriented fundamental cycles: after
subtracting these cycles the remaining flow lies on a tree and has zero
divergence, hence vanishes by leaf elimination. Cycle coefficients may
have either sign. Estimate \eqref{eq:proof1} bounds each coefficient by a fixed
multiple of every symmetric conductance on its cycle.
For any complex \(u\), subtracting its value at one cycle vertex and
applying Cauchy--Schwarz along the cycle gives
\[
 \left|\sum_{(x,x')\text{ on a cycle}}\operatorname{Im}(\overline{u(x)}u(x'))\right|
 \le M_L\sum_{(x,x')\text{ on that cycle}}|u(x')-u(x)|^2.
\]
Together with the load bound this yields a constant \(S_L<\infty\) such that
\begin{equation}\label{eq:proof5}
 |\operatorname{Im}\langle u,-Q_Nu\rangle_{\mu_N}|
 \le S_L\operatorname{Re}\langle u,-Q_Nu\rangle_{\mu_N}. \end{equation}
For positive bounded-cycle decompositions, sector estimates are standard
\cite[Definition 2.1 and Lemma 2.12]{A-ref37}. The signed-flow construction and
load bound above establish the required estimate for this strip, including its walls.
Every eigenvalue \(\lambda\) of \(-Q_N\) consequently satisfies
\(|\operatorname{Im}\lambda|\le S_L\operatorname{Re}\lambda\).

\subsection{Compact resolvents and transfer of the whole slow spectrum}\label{sec:proof5}

Write \(H_N=L^2(\mathcal S_N,\mu_N)\). For fixed real \(z>0\), let
\(R_N=(z-N^2Q_N)^{-1}\). Dissipativity gives \(\|R_N\|\le1/z\).
For \(u=R_Nf\), \(\|f\|\le1\), stationarity gives
\[
 N^2\mathcal E_N(u,u)\le C_z,\qquad
 \mathcal E_N(u,u)=\tfrac12\sum_{x,x'}\mu_N(x)r_N(x,x')|u(x')-u(x)|^2.
\]
Each within-layer flattening path has length at most \(V_L\) and every edge
is used by at most \(n_L\) such paths. Estimate \eqref{eq:proof1} therefore implies
\begin{equation}\label{eq:proof6}
 \sum_{(q,w)}\mu_N(q,w)|u(q,w)-u(\mathfrak f_w)|^2
       \le C_L\mathcal E_N(u,u)=O(N^{-2}). \end{equation}
Every edge belongs to at most two adjacent flat-to-flat paths. The
piecewise linear interpolation of \(u(\mathfrak f_w)\) at positions
\(w/N\) has a uniformly bounded \(H^1[-1,1]\) norm, since
\[
 \int_{-1}^1|F_N'|^2\le C_LN^2\mathcal E_N(u,u).
\]
Its \(L^2\) norm is bounded by \eqref{eq:proof1}. These estimates also hold for
\(R_N^*\): the stationary adjoint has the same real Dirichlet energy.

Let \(G_N=L^2(m_N)\), let \(J_N:G_N\to H_N\) embed a layer function as
a constant over its charge configurations, and let \(P_N=J_N^*\) be conditional averaging
within each layer. Then \(\Pi_N=J_NP_N\) is an orthogonal projection.
Conditional averaging is the best such approximation, so \eqref{eq:proof6}, also
applied to the adjoint, gives
\[
 \|(I-\Pi_N)R_N\|=O(N^{-1}),\qquad
 \|R_N(I-\Pi_N)\|=\|(I-\Pi_N)R_N^*\|=O(N^{-1}).
\]
Using
\(R_N-\Pi_NR_N\Pi_N=(I-\Pi_N)R_N+\Pi_NR_N(I-\Pi_N)\),
we obtain
\begin{equation}\label{eq:proof7}
 \|R_N-\Pi_NR_N\Pi_N\|=O(N^{-1}). \end{equation}
The bound covers all states, including those in the wall layers.

To compare different spaces, partition \([-1,1]\) in layer order into
intervals of lengths \(2m_N(w)\). The map \(K_N:G_N\to H=L^2(dx/2)\)
that assigns each layer value as a constant on its subinterval is an isometry.
By \eqref{eq:proof4}, the maximum distance \(\delta_N\) from an interval point to
its layer position \(w/N\) tends to zero. Put \(a_N(w)=u(\mathfrak f_w)\).
Since \(P_N\) is a contraction and \(P_NJ_N=I\), \eqref{eq:proof6} gives
\(\|K_N(P_Nu-a_N)\|_H\le \|u-J_Na_N\|_{H_N}=O(N^{-1})\).
On each layer interval the \(H^1\) bound gives
\(|K_Na_N(x)-F_N(x)|\le C\delta_N^{1/2}\). Hence \(K_NP_Nu\) and \(F_N\)
differ by \(o(1)\) in \(H\), uniformly over the unit inputs of either resolvent.
Compactness of the bounded \(H^1\) family in \(L^2\) passes to these sequences. Define on the fixed space \(H\)
\[
 T_N=K_NP_NR_NJ_NK_N^*,\qquad
 R=(z-\mathcal D\partial_x^2\vert_{\rm Neu})^{-1},
\]
where the subscript denotes zero derivative at both ends.
The images of the unit ball under \(T_N\) and \(T_N^*\) are collectively
relatively compact. For a finite Neumann-cosine combination \(F\), put
\(G=RF\), and let \(u_N(G)\) be its corrected recovery sequence from \eqref{eq:proof3}.
Since \((z-\mathcal D\partial_x^2)G=F\), \eqref{eq:proof3} and
\(\|R_N\|\le z^{-1}\) give
\[
 (z-N^2Q_N)u_N(G)=\mathcal V_NF+o_{H_N}(1),\qquad
 R_N\mathcal V_NF-u_N(G)\longrightarrow0\quad\hbox{in }H_N.
\]
The shrinking layer intervals and \eqref{eq:proof4} give
\(J_NK_N^*F-\mathcal V_NF\to0\) in \(H_N\) and
\(K_NP_Nu_N(G)\to G\) in \(H\). Hence \(T_NF\to RF\).
Since \(\|T_N\|\le z^{-1}\), density extends this to every \(F\in H\).
For fixed \(F,G\),
\(\langle T_N^*F,G\rangle=\langle F,T_NG\rangle\to\langle F,RG\rangle\).
The adjoint compactness then gives strong convergence \(T_N^*F\to R^*F\).

In fact \(\|T_N-R\|\to0\). Otherwise take unit vectors \(f_N\) witnessing
failure and a weakly convergent subsequence \(f_N\rightharpoonup f\).
Adjoint strong convergence identifies every weak limit of \(T_Nf_N\)
as \(Rf\); collective compactness makes this convergence strong.
Compactness of \(R\) also gives \(Rf_N\to Rf\), a contradiction.
This argument uses the adjoint; strong convergence and collective compactness
of \(T_N\) alone would not suffice.

Norm convergence transfers the nonzero resolvent spectrum and the ranks
of its contour projections to \(R\). The operators \(T_N\) and \(P_NR_NJ_N\) have the same nonzero spectrum. Under the orthogonal decomposition
\[
 H_N=\operatorname{ran}\Pi_N\oplus\ker\Pi_N,
\]
the operator \(\Pi_NR_N\Pi_N\) is unitarily equivalent to \((P_NR_NJ_N)\oplus0\), with \(J_N:G_N\to\operatorname{ran}\Pi_N\) identifying the first block. On any fixed contour avoiding zero and the spectrum of \(R\),
the resolvent bounds are uniform. Equation \eqref{eq:proof7} and a Neumann series
therefore transfer the same spectral counts to the complete \(R_N\).
Under \(\nu=(z+\lambda)^{-1}\), this proves convergence of every bounded
part of the scaled spectrum of \(-N^2Q_N\), with algebraic multiplicity,
to
\begin{equation}\label{eq:proof8}
 \lambda_j=\mathcal D(j\pi/2)^2,\qquad j=0,1,2,\ldots. \end{equation}
Scalar spectral convergence with Dirichlet conditions \cite{A-ref38} and the
reflecting conductance-chain limits in Yang's preprint~\cite{A-refYang} provide related baselines.
Here the argument additionally eliminates the finite charge configurations and handles
nonreversible dynamics with configuration-dependent wall restrictions.

Finally, \eqref{eq:proof5} confines every eigenvalue with bounded scaled real part to
a bounded complex region. Thus no slower eigenvalue can escape to a large
imaginary part outside the spectral comparison above. The zero eigenvalue
in \eqref{eq:proof8} is simple, and its first nonzero value is
\(\mathcal D\pi^2/4=\pi^2\sigma^2/8\).
Contour multiplicities exclude other scaled eigenvalues approaching zero.
This identifies the actual gap and proves Eq.~(S1), together with the
fixed-mode statement of Theorem~S1. \(\square\)

\section{Proof of the static single-wall correction}\label{sec:staticproof}
\subsection{Wall measure and statement}
Use the model and assumptions of Theorem~S1 and the backward generators of Section~\ref{sec:forwardproof}. Write \(\mathcal D=\theta''(0)/2\), and let \(p\) be the unbounded charge-chain stationary row. Retain only the upper wall at \(j=N-w=0\). Its generator \(Q_+\) suppresses the actual outward jumps and excludes some charge configurations in \(0\le j\le k=L/2\). For \(j>k\) all charge configurations follow the bulk rules. Pad its stationary rows \(\pi_{+,j}\) by zeros, write \(\pi_+=(\pi_{+,j})_{j\ge0}\) and normalize by \(\pi_{+,j}\to p\), and set \(s_w=\sum_{j\ge0}(\pi_{+,j}\mathbf1-1)\). We prove existence, uniqueness, and the gap expansion (S2) at fixed chain length and rates.

Write \(K_d\) for the interior backward blocks in the inward coordinate, with the negative exit diagonal included in \(K_0\), and \(M(z)=\sum_{d=-1}^1 K_d z^d\). Set \(A=M(1)\) and \(K^{(r)}=\sum_d d^r K_d\) for \(r=1,2\). For the simple eigenvalue of \(M(e^t)\) issuing from zero, charge conjugation gives an even analytic branch \(\mathcal D t^2+O(t^4)\). Its \(p\)-normalized right eigenvector has expansion \(\mathbf 1+t\chi+t^2\chi_2+O(t^3)\), where
\[
 A\chi=-K^{(1)}\mathbf 1,\qquad
 A\chi_2=\mathcal D\mathbf 1-\tfrac12 K^{(2)}\mathbf 1-K^{(1)}\chi,\qquad
 p\chi=p\chi_2=0.
\]
Multiplying the cubic coefficient equation by \(p\) gives
\(pK^{(1)}\chi_2+\tfrac12 pK^{(2)}\chi=0\), since \(d^3=d\) and \(pK^{(1)}\mathbf 1=0\).

The proof first constructs the normalized wall measure, then solves for a decaying boundary corrector, and finally matches the two walls. The last step projects the resulting approximate eigenfunction onto the isolated slow mode.

\paragraph{Tail modes.}
For \(|z|=1\), the real stationary energy of a kernel vector of \(M(z)\) is a sum of squared channel differences \(|z^d f(q')-f(q)|^2\) with positive weights. If this energy is zero, every channel difference must vanish. The within-layer paths of Section~\ref{sec:proof1} force \(f\) to be constant over charge configurations, and a layer crossing forces \(z=1\) for a nonzero vector. The simple charge eigenvalue and \(\mathcal D>0\) make \(z=1\) a double zero of \(\det M(z)\).

In a homogeneous tail, applying the adjugate of the matrix Laurent polynomial to the recurrence gives a scalar recurrence for each charge component. After clearing shifts and discarding zero roots by shifting the starting index, tail solutions are finite sums of polynomial-exponential modes. This argument applies even with singular \(K_+\) or \(K_-\), where the subscripts \(+\) and \(-\) denote \(d=1\) and \(d=-1\), respectively.

For row measures one uses the reversed shifts. Imposing the row matrix recurrence at the double root gives the modes \(p\) and \(jp+u\), where \(uA=pK^{(1)}\), \(u\mathbf 1=0\). The affine mode carries the cut current
\[
 uK^{(1)}\mathbf 1-pK_-\mathbf 1
 =-pK^{(1)}\chi-pK_-\mathbf 1=-\mathcal D.
\]
The last equality uses \(pK^{(1)}\mathbf 1=0\) and the equation for \(\chi_2\).

\paragraph{The wall measure.}
By \eqref{eq:proof1}, \(N\mu_N(q,N-j)\) is uniformly bounded above and below on allowed wall states. The local stationary equations therefore hold in a pointwise subsequential limit. By the tail-mode description above, the bounded tail is a positive multiple of \(p\) plus an exponentially decaying part. Rescale to obtain \(\pi_{+,j}\to p\) and absolute convergence of \(s_w\).

To prove uniqueness, divide the difference of two normalized measures by \(\pi_+\). The resulting function is decaying and harmonic for the conservative reversed chain. Section~\ref{sec:proof1} gives half-strip irreducibility. A nonzero real component attains an extremum at a finite state, which propagates to all states by harmonicity and contradicts decay.

\subsection{Boundary corrector}
Choose \(\rho<1\) sufficiently close to one to exceed the stable-root moduli and the reciprocals of the unstable-root moduli in both tail equations. It can also absorb polynomial factors of decaying terms.

\paragraph{Weighted range criterion.}
On \(X_\rho=\ell^2(\rho^{-2j})\) for backward functions, \(Q_+\) has closed range with a one-dimensional annihilator spanned by \(\pi_+\). The range criterion is that \(Q_+v=f\) has a unique exponentially decaying solution for every \(f\in X_\rho\) with \(\sum_j\pi_{+,j}f_j=0\).
To apply this criterion, we first establish closed range and identify its annihilator; we then verify the compatibility condition for the boundary defects.

\paragraph{Fredholm property.}
To see closedness, pad the charge configurations absent at the wall with an uncoupled invertible diagonal block. Under the isometry \(f_j\mapsto \rho^{-j}f_j\), the padded operator is a finite-rank perturbation of the half-line convolution with symbol \(M(\rho z)\). The inverse symbol is analytic on an annulus about \(|z|=1\). Compress its two-sided convolution to the half-line to obtain a two-sided parametrix modulo finite rank, since the original symbol has only finitely many diagonals crossing the cut. This proves the Fredholm property.

\paragraph{Kernel and annihilator.}
The decaying direct kernel is zero by the maximum principle. A dual annihilator is a stationary row measure in \(\ell^2(\rho^{2j})\) and has zero entries in the auxiliary block. The choice of \(\rho\) excludes growing roots, leaving only the constant, affine, and decaying modes.

Summing its stationary equations over a finite prefix gives zero net current across the cut. The constant and decaying modes have limiting current zero, so the affine coefficient vanishes by its current \(-\mathcal D\). Consequently, subtracting the constant-tail multiple of \(\pi_+\) leaves a decaying stationary row, which vanishes by the reversed maximum principle.

\paragraph{Boundary defects and compatibility.}
We now use the linear and quadratic bulk correctors to construct a forcing term satisfying the range criterion. Put \(h=j\mathbf 1+\chi\) and \(g=j^2\mathbf 1/2+j\chi+\chi_2\). The defects \(f_h=Q_+h\) and \(f_g=Q_+g-\mathcal D\mathbf 1\) vanish in the bulk. Stationarity gives the cut identity, for \(R\) in the bulk,
\[
 \sum_{j=0}^R\pi_{+,j}(Q_+v)_j=\pi_{+,R} K_+v_{R+1}-\pi_{+,R+1}K_-v_R.
\]
For \(v=h\) the right side tends to \(\mathcal D\). For \(v=g\) it is
\[
  \mathcal D R+\tfrac12 pK_+\mathbf 1+pK_+\chi+pK^{(1)}\chi_2+o(1)
  =\mathcal D R+\tfrac12\mathcal D+o(1).
\]
The second equality uses the cubic identity. Since \(\sum_{j=0}^R\pi_{+,j}\mathbf 1=R+1+s_w+o(1)\), we obtain
\(\sum_j\pi_{+,j}(f_h)_j=\mathcal D\) and
\(\sum_j\pi_{+,j}(f_g)_j=-\mathcal D(1/2+s_w)\).
For \(\eta_{w,0}=-1/2-s_w\), the range criterion therefore supplies a decaying \(\mathcal U_0\) solving \(Q_+\mathcal U_0=f_g-\eta_{w,0}f_h\).

\subsection{From both walls to the gap}
\paragraph{Boundary matching.}
Let \(\xi=\pi/(2N-2\eta_{w,0})\), and let \(\phi_w(\xi)\) be the \(p\)-normalized Bloch eigenvector in the original \(w\) coordinate. The odd function \(\Phi_N(q,w)=\operatorname{Im}[e^{i\xi w}\phi_w(\xi,q)]\) is an exact bulk mode for the decay rate \(\lambda_b(\xi)=\mathcal D\xi^2+O(\xi^4)\). Oddness follows from charge conjugation and complex conjugation of the simple branch. At the right wall, \(\xi(N-\eta_{w,0})=\pi/2\) makes \(\Phi_N\) the real part of the inward Bloch mode shifted by \(\eta_{w,0}\). On the fixed wall band and its neighbors,
\[
 \Phi_N=\mathbf 1-\xi^2(g-\eta_{w,0}h+\eta_{w,0}^2\mathbf 1/2)+O(\xi^4).
\]
Evenness in \(\xi\) gives the stated remainder. Charge conjugation reverses the sign at the left wall. Set
\[
 u_N(q,w)=\Phi_N(q,w)+\xi^2[\mathcal U_0(q,N-w)-\mathcal U_0(-q,N+w)].
\]
\paragraph{Residual estimate.}
The equation for \(\mathcal U_0\) cancels the order-\(\xi^2\) defect locally at each wall. The fixed wall band has mass \(O(N^{-1})\) by \eqref{eq:proof1}, and each translated decaying corrector has norm \(O(N^{-1/2})\) in \(H_N=L^2(\mathcal S_N,\mu_N)\).

After this cancellation, the Taylor remainder and the term \(\lambda_b\xi^2\mathcal U_0\) give residuals of order \(\xi^4 N^{-1/2}\). The opposite wall sees only a tail of order \(\rho^{2N-k-1}\), giving
\[
 \|(Q_N+\lambda_b(\xi))u_N\|_{H_N}
  =O\!\left(\xi^4N^{-1/2}+\xi^2\rho^{2N-k-1}N^{-1/2}\right).
\]
\paragraph{Projection onto the slow mode.}
By the norm-resolvent transfer of Section~\ref{sec:proof5}, the first nonstationary Riesz projection \(\mathcal{P}_N\) has uniformly bounded norm and rank one for large \(N\). Its eigenvalue is real by simplicity and conjugation symmetry of the spectrum, and gives the actual gap by the exclusion of other slower modes in Section~\ref{sec:proof5}.

Let \(F(x)=\sin(\pi x/2)\). With the embeddings of Section~\ref{sec:proof5}, the trial function satisfies
\[
 \|K_NP_Nu_N-F\|_H\to0,\qquad
 \|(I-\Pi_N)u_N\|_{H_N}\to0.
\]
The Riesz-projection convergence established there then gives \(K_NP_N\mathcal P_Nu_N\to F\) in \(H\). Hence \(\|\mathcal{P}_Nu_N\|_{H_N}\) is bounded below. This converts the residual estimate into an error bound for the actual gap. Applying \(\mathcal{P}_N\) to the residual yields
\[
 |\Delta_N-\lambda_b(\xi)|
 \le \frac{\|\mathcal{P}_N\|\,\|(Q_N+\lambda_b(\xi))u_N\|_{H_N}}
           {\|\mathcal{P}_Nu_N\|_{H_N}}
 =O(N^{-9/2}).
\]
Expanding the bulk eigenvalue proves (S2). In particular the coefficients of \(N^{-2}\) and \(N^{-3}\) are \(\beta_{\rm spec}=\mathcal D\pi^2/4\) and \(B_1=-(1+2s_w)\beta_{\rm spec}\).

\begingroup\footnotesize
\raggedright

\endgroup

\clearpage
\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{ehrich}
J. Ehrich, Tightest bound on hidden entropy production from partially observed
dynamics, J. Stat. Mech. \textbf{2021}, 083214 (2021).
\href{https://doi.org/10.1088/1742-5468/ac150e}{doi:10.1088/1742-5468/ac150e}.

\bibitem{bickel} T. Bickel, A note on confined diffusion, Physica A \textbf{377}, 24--32 (2007). \href{https://doi.org/10.1016/j.physa.2006.11.008}{doi:10.1016/j.physa.2006.11.008}.

\bibitem{liu} P. Liu, E. Harder and B. J. Berne, On the calculation of diffusion coefficients in confined fluids and interfaces with an application to the liquid-vapor interface of water, J. Phys. Chem. B \textbf{108}, 6595--6602 (2004). \href{https://doi.org/10.1021/jp0375057}{doi:10.1021/jp0375057}.

\bibitem{alexandre} A. Alexandre, M. Lavaud, N. Fares, E. Millan, Y. Louyer, T. Salez, Y. Amarouchene, T. Gu\'erin and D. S. Dean, Non-Gaussian diffusion near surfaces, Phys. Rev. Lett. \textbf{130}, 077101 (2023). \href{https://doi.org/10.1103/PhysRevLett.130.077101}{doi:10.1103/PhysRevLett.130.077101}.

\bibitem{chubynsky} M. V. Chubynsky and G. W. Slater, Diffusing diffusivity: A model for anomalous, yet Brownian, diffusion, Phys. Rev. Lett. \textbf{113}, 098302 (2014). \href{https://doi.org/10.1103/PhysRevLett.113.098302}{doi:10.1103/PhysRevLett.113.098302}.

\bibitem{gueneau} M. Gu\'eneau, S. N. Majumdar and G. Schehr, Large deviations in switching diffusion: From free cumulants to dynamical transitions, Phys. Rev. Lett. \textbf{135}, 067102 (2025). \href{https://doi.org/10.1103/rqsn-bzr6}{doi:10.1103/rqsn-bzr6}.

\bibitem{bagrets} D. A. Bagrets and Yu. V. Nazarov, Full counting statistics of charge transfer in Coulomb blockade systems, Phys. Rev. B \textbf{67}, 085316 (2003). \href{https://doi.org/10.1103/PhysRevB.67.085316}{doi:10.1103/PhysRevB.67.085316}.

\bibitem{touchette} H. Touchette, The large deviation approach to statistical mechanics, Phys. Rep. \textbf{478}, 1--69 (2009). \href{https://doi.org/10.1016/j.physrep.2009.05.002}{doi:10.1016/j.physrep.2009.05.002}.

\bibitem{wachtel} A. Wachtel, J. Vollmer and B. Altaner, Fluctuating currents in stochastic thermodynamics. I. Gauge invariance of asymptotic statistics, Phys. Rev. E \textbf{92}, 042132 (2015). \href{https://doi.org/10.1103/PhysRevE.92.042132}{doi:10.1103/PhysRevE.92.042132}.

\bibitem{ferre} D. Ferr\'e, L. Herv\'e and J. Ledoux, Limit theorems for stationary Markov processes with $L^2$-spectral gap, Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{48}, 396--423 (2012). \href{https://doi.org/10.1214/11-AIHP413}{doi:10.1214/11-AIHP413}.

\bibitem{keilson} J. Keilson and D. M. G. Wishart, Boundary problems for additive processes defined on a finite Markov chain, Proc. Cambridge Philos. Soc. \textbf{61}, 173--190 (1965). \href{https://doi.org/10.1017/S0305004100038767}{doi:10.1017/S0305004100038767}.

\bibitem{hajek} B. Hajek, Birth-and-death processes on the integers with phases and general boundaries, J. Appl. Probab. \textbf{19}, 488--499 (1982). \href{https://doi.org/10.2307/3213508}{doi:10.2307/3213508}.

\bibitem{kienker}
P. Kienker, Equivalence of aggregated Markov models of ion-channel gating,
Proc. R. Soc. Lond. B \textbf{236}, 269--309 (1989).
\href{https://doi.org/10.1098/rspb.1989.0024}{doi:10.1098/rspb.1989.0024}.

\bibitem{wujia} B. Wu and C. Jia, Parameter Inference and Nonequilibrium Identification for Markov Networks Based on Coarse-Grained Observations, Phys. Rev. Lett. \textbf{134}, 087103 (2025). \href{https://doi.org/10.1103/PhysRevLett.134.087103}{doi:10.1103/PhysRevLett.134.087103}.

\bibitem{wagnertimmer}
M. Wagner and J. Timmer, The effects of non-identifiability on testing for
detailed balance in aggregated Markov models for ion-channel gating,
Biophys. J. \textbf{79}, 2918--2924 (2000).
\href{https://doi.org/10.1016/S0006-3495(00)76529-5}{doi:10.1016/S0006-3495(00)76529-5}.

\bibitem{igoshin} O. A. Igoshin, A. B. Kolomeisky and D. E. Makarov, Uncovering dissipation from coarse observables: A case study of a random walk with unobserved internal states, J. Chem. Phys. \textbf{162}, 034111 (2025). \href{https://doi.org/10.1063/5.0247331}{doi:10.1063/5.0247331}.

\bibitem{dobrynin}
A. V. Dobrynin and A. Stroujkova, When Time-Reversible Sensor Records Require
Hidden Dissipation, \href{https://arxiv.org/abs/2611.24898v1}{arXiv:2611.24898v1}
(18 November 2026).

\bibitem{aznagulov}
M. Aznagulov, Thermodynamic Realizability of Hidden Markov Processes:
Attainment, Observable Certificates, an Architecture-Independent Floor, and
the Price of Architecture,
\href{https://arxiv.org/abs/2609.14623v2}{arXiv:2609.14623v2}
(20 November 2026).

\bibitem{martinez} I. A. Mart\'inez, G. Bisker, J. M. Horowitz and J. M. R. Parrondo, Inferring broken detailed balance in the absence of observable currents, Nat. Commun. \textbf{10}, 3542 (2019). \href{https://doi.org/10.1038/s41467-019-11051-w}{doi:10.1038/s41467-019-11051-w}.

\bibitem{harunari}
P. E. Harunari, A. Dutta, M. Polettini and \'E. Rold\'an,
What to Learn from a Few Visible Transitions' Statistics?,
Phys. Rev. X \textbf{12}, 041026 (2022).
\href{https://doi.org/10.1103/PhysRevX.12.041026}{doi:10.1103/PhysRevX.12.041026}.

\bibitem{biddle2026} J. W. Biddle, A method for calculating entropy production without knowing transition rates or dwell times, Physica A \textbf{700}, 131934 (2026). \href{https://doi.org/10.1016/j.physa.2026.131934}{doi:10.1016/j.physa.2026.131934}.

\bibitem{raux2026} P. Raux, A. M. Maier and U. Seifert, Lower bounds on entropy production from dynamical correlation functions, Phys. Rev. E \textbf{114}, 054139 (2026). \href{https://doi.org/10.1103/h28h-g7g7}{doi:10.1103/h28h-g7g7}.

\bibitem{hartich} D. Hartich and A. Godec, Comment on ``Inferring broken detailed balance in the absence of observable currents'', Nat. Commun. \textbf{15}, 8678 (2024). \href{https://doi.org/10.1038/s41467-024-52602-0}{doi:10.1038/s41467-024-52602-0}.

\bibitem{biskerreply} G. Bisker, I. A. Mart\'inez, J. M. Horowitz and J. M. R. Parrondo, Reply to: Comment on ``Inferring broken detailed balance in the absence of observable currents'', Nat. Commun. \textbf{15}, 8679 (2024). \href{https://doi.org/10.1038/s41467-024-52603-z}{doi:10.1038/s41467-024-52603-z}.

\bibitem{fiusa2026} G. Fiusa, J. van der Meer, T. V. Vu, V. Wadhia, N. Ares, G. T. Landi and P. E. Harunari, Thermodynamic inference from excursions into hidden states: theory and quantum-dot experiment, \href{https://arxiv.org/abs/2611.37763v1}{arXiv:2611.37763v1} (2026).

\bibitem{taye2026} M. A. Taye, Hidden entropy production at mechanical stall: Exact reconstruction in a reciprocal Brownian motor, Physica A \textbf{704}, 132243 (2026). \href{https://doi.org/10.1016/j.physa.2026.132243}{doi:10.1016/j.physa.2026.132243}. See also the author preprint \href{https://arxiv.org/abs/2607.06131v1}{arXiv:2607.06131v1}.

\bibitem{gu2026} J. Gu, Excursion-Resolved Thermodynamic Inference without Observing Reverse Transitions, \href{https://arxiv.org/abs/2609.39205v2}{arXiv:2609.39205v2} (2026).

\bibitem{lucente} D. Lucente, A. Baldassarri, A. Puglisi, A. Vulpiani and M. Viale, Inference of time irreversibility from incomplete information: Linear systems and its pitfalls, Phys. Rev. Research \textbf{4}, 043103 (2022). \href{https://doi.org/10.1103/PhysRevResearch.4.043103}{doi:10.1103/PhysRevResearch.4.043103}.

\bibitem{saha2024} A. Saha and A. Ramdas, Testing exchangeability by pairwise betting, Proc. Mach. Learn. Res. \textbf{238}, 4915--4923 (2024). \href{https://proceedings.mlr.press/v238/saha24b.html}{PMLR 238, 4915--4923}.

\bibitem{neri} I. Neri, Martingale approach for first-passage problems of time-additive observables in Markov processes, J. Phys. A: Math. Theor. \textbf{58}, 145002 (2025). \href{https://doi.org/10.1088/1751-8121/adbfe2}{doi:10.1088/1751-8121/adbfe2}.

\bibitem{maggs} A. C. Maggs and V. Rossetto, Local simulation algorithms for Coulomb interactions, Phys. Rev. Lett. \textbf{88}, 196402 (2002). \href{https://doi.org/10.1103/PhysRevLett.88.196402}{doi:10.1103/PhysRevLett.88.196402}.

\bibitem{levrel} L. Levrel and A. C. Maggs, Monte Carlo algorithms for charged lattice gases, Phys. Rev. E \textbf{72}, 016715 (2005). \href{https://doi.org/10.1103/PhysRevE.72.016715}{doi:10.1103/PhysRevE.72.016715}.

\bibitem{levrelbc} L. Levrel and A. C. Maggs, Boundary conditions in local electrostatics algorithms, J. Chem. Phys. \textbf{128}, 214103 (2008). \href{https://doi.org/10.1063/1.2918365}{doi:10.1063/1.2918365}.


\bibitem{howardville} S. R. Howard, A. Ramdas, J. McAuliffe and J. Sekhon, Time-uniform Chernoff bounds via nonnegative supermartingales, Probab. Surv. \textbf{17}, 257--317 (2020). \href{https://doi.org/10.1214/18-PS321}{doi:10.1214/18-PS321}.

\bibitem{gustavsson} S. Gustavsson, R. Leturcq, B. Simovi\v{c}, R. Schleser, T. Ihn, P. Studerus, K. Ensslin, D. C. Driscoll and A. C. Gossard, Counting statistics of single electron transport in a quantum dot, Phys. Rev. Lett. \textbf{96}, 076605 (2006). \href{https://doi.org/10.1103/PhysRevLett.96.076605}{doi:10.1103/PhysRevLett.96.076605}.

\end{thebibliography}

\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{S-neri} I. Neri, Martingale approach for first-passage problems of time-additive observables in Markov processes, J. Phys. A: Math. Theor. \textbf{58}, 145002 (2025). \href{https://doi.org/10.1088/1751-8121/adbfe2}{doi:10.1088/1751-8121/adbfe2}.

\bibitem{S-bickel} T. Bickel, A note on confined diffusion, Physica A \textbf{377}, 24--32 (2007). \href{https://doi.org/10.1016/j.physa.2006.11.008}{doi:10.1016/j.physa.2006.11.008}.

\bibitem{S-howardville} S. R. Howard, A. Ramdas, J. McAuliffe and J. Sekhon, Time-uniform Chernoff bounds via nonnegative supermartingales, Probab. Surv. \textbf{17}, 257--317 (2020). \href{https://doi.org/10.1214/18-PS321}{doi:10.1214/18-PS321}.

\end{thebibliography}

\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{A-ref43}
  G. Latouche, C. E. M. Pearce and P. G. Taylor, Invariant measures for quasi-birth-and-death processes. Commun. Statist. Stochastic Models \textbf{14}(1--2), 443--460 (1998).. \href{https://doi.org/10.1080/15326349808807481}{doi:10.1080/15326349808807481}.

\bibitem{A-ref41}
  B. Hajek, Birth-and-death processes on the integers with phases and general boundaries. J. Appl. Probab. \textbf{19}(3), 488--499 (1982).. \href{https://doi.org/10.2307/3213508}{doi:10.2307/3213508}.

\bibitem{A-ref44}
  C. O'Cinneide, Markov additive processes and Perron-Frobenius eigenvalue inequalities. Ann. Probab. \textbf{28}(3), 1230--1258 (2000).. \href{https://doi.org/10.1214/aop/1019160333}{doi:10.1214/aop/1019160333}.

\bibitem{A-ref23}
  D. Ferr\'e, L. Herv\'e and J. Ledoux, Limit theorems for stationary Markov processes with $L^2$-spectral gap. Ann. Inst. Henri Poincaré Probab. Stat. \textbf{48}(2), 396--423 (2012).. \href{https://doi.org/10.1214/11-AIHP413}{doi:10.1214/11-AIHP413}.

\bibitem{A-ref24}
  A. Wachtel, J. Vollmer and B. Altaner, Fluctuating currents in stochastic thermodynamics. I. Gauge invariance of asymptotic statistics. Phys. Rev. E \textbf{92}(4), 042132 (2015).. \href{https://doi.org/10.1103/PhysRevE.92.042132}{doi:10.1103/PhysRevE.92.042132}.

\bibitem{A-ref37}
  P. Mathieu, Carne–Varopoulos bounds for centered random walks. Ann. Probab. \textbf{34}(3), 987--1011 (2006).. \href{https://doi.org/10.1214/009117906000000052}{doi:10.1214/009117906000000052}.

\bibitem{A-ref38}
  A. Faggionato, Spectral analysis of 1D nearest-neighbor random walks and applications to subdiffusive trap and barrier models. Electron. J. Probab. \textbf{17}, no. 15, 1--36 (2012).. \href{https://doi.org/10.1214/EJP.v17-1831}{doi:10.1214/EJP.v17-1831}.

\bibitem{A-refYang}
  S. Yang, The spectral gap and principle eigenfunction of the random conductance model in a line segment. arXiv preprint arXiv:2408.07139v3 (2025). \href{https://arxiv.org/abs/2408.07139v3}{arXiv:2408.07139v3}.

\end{thebibliography}
\end{document}